\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,array,enumitem,needspace,amsmath,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.2in,textheight=8.75in,centering]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,62,112}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Routes to effective height bounds for the Beal conjecture},
 pdfauthor={Yiran Yao},pdfsubject={Radicals, rational points and Frey curves}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\code}[1]{\textnormal{\texttt{\small #1}}}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Var}{Var}
\newcommand{\abc}{\ensuremath{abc}}
\newcommand{\M}{\mathrm{M}}
\newcommand{\J}{\mathrm{J}}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{hyp}[theorem]{Hypothesis}
\newtheorem{rem}[theorem]{Remark}

\newcommand{\FF}{\mathcal F}
\newcommand{\hypF}{\mathsf{F}}
\newcommand{\hypW}{\mathsf{W}}
\newcommand{\hypE}{\mathsf{E}}

\newcommand{\Sha}{\mathrm{Sha}}

\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\source}[2]{\href{#1}{#2}}
\newcommand{\plane}{\mathsf{P}}
\newcommand{\quart}{\mathsf{Q}_4}
\newcommand{\model}{\mathsf{S}}

\title[Height bounds for the Beal conjecture]{Routes to effective height bounds\\ for the Beal conjecture}
\author{Yiran Yao}
\date{December 14, 2026}
\begin{document}
\begin{abstract}
We bound the largest term \(c\) of a hypothetical primitive
counterexample to the Beal conjecture. Write \(T_0(t)=t\) and
\(T_{j+1}(t)=2^{T_j(t)}\). A joint count in the effective
\(abc\) argument of OpenAI, combined with classical exclusions,
gives \(c<T_4(995)\). A separate Lean proof from the original
equation gives \(c<T_4(9275)\). For plane Fermat twists of
degree \(n\) we bound the height of a rational point linearly in
the coefficient height, with optimal order \(1/n\) in the degree.
We also reduce the problem to exceptional sets on two fixed
curves of genus two and give a test using their equations and
one further curve. We compare these methods with bounds from
elliptic curves and give eight conditional three-level estimates.
The resulting numerical ranges are too large for exhaustive search.
\end{abstract}
\maketitle
\section{Introduction}
A counterexample to the Beal conjecture would give
\begin{equation}\label{sum}
 A^x+B^y=C^z,\qquad A,B,C\in\Z_{>0},\qquad \gcd(A,B)=1,
 \qquad x,y,z\ge3
\end{equation}
with integer exponents. Our question is how far one can bound the
\emph{same} number \(c=C^z\) by different methods. Set \(a=A^x\)
and \(b=B^y\). For any positive coprime sum \(a+b=c\) write
\[
 R=\rad(abc)=\prod_{p\mid abc,\ p\ {\rm prime}}p,\qquad
 W=\log R,\qquad H=\log c.
\]
Unmarked logarithms are natural. We use the tower convention of
the abstract, so that a bound for \(\log_2 H\) and one for \(c\)
differ by two exponentials, up to the base of the logarithm.

\begin{theorem}\label{main}
Every solution of \eqref{sum} satisfies \(c<U=T_4(995)\). In particular
\[
 2\le A,B,C<U^{1/3},\qquad 3\le x,y,z<T_3(995).
\]
\end{theorem}
Theorem~\ref{main} uses the effective rational \abc\ proof of
OpenAI \cite{oai,formal}, with changes proved here. It uses no
additional conjecture. The proof combines a Lean argument with a
signed reduction using classical theorems and a counting estimate
proved on paper. The separate Lean proof starting with the original
equation gives \(T_4(9275)\). The difference matters when one asks
exactly what can be verified by running a proof checker.

\subsection{Relation to previous work}
In \cite[Theorem~1.1]{yao} the author deduced the Beal conjecture
from the hypothesis \(c\le3300R^{9/7}\) for all positive coprime
sums \(a+b=c\). That argument combined classical exclusions with
a finite search. Here we ask how large a primitive counterexample
could be. The proof of Theorem~\ref{main} shares the radical
estimate \(W<71H/105\) with \cite{yao}. We prove this estimate in
Lemma~\ref{strong} and use neither the numerical hypothesis nor
the finite search of the earlier paper.

\subsection{Three uses of the power condition}
A large power makes its radical small. It can also remove ramification
from the field of a point on a cover. On an elliptic curve it can
remove an entire set of primes from the conductor, at a cost in the
height of the model. These are three uses of the same divisibility
condition. They lead to different demands on constants. For example,
a fixed loss in the radical slope may destroy a direct argument,
while an arbitrarily large effective slope can be used in the
successive cutoffs of Theorem~\ref{prefix}.

\begin{center}
\small\renewcommand{\arraystretch}{1.13}
\textsc{Bounds for the original largest term}\par\smallskip
\begin{tabular}{@{}p{.385\linewidth}p{.375\linewidth}l@{}}
\toprule
Input & Strict upper bound for \(c\) & Section\\
\midrule
Lean proof from \eqref{sum} & \(T_4(9275)\) & \ref{sec:formal}\\
Joint count and signed reduction & \(T_4(995)\) & \ref{sec:apps}--\ref{sec:arith}\\
\midrule
\multicolumn{3}{@{}l}{\emph{Conditional comparisons}}\\[2pt]
Rational estimate \(\mathsf A_2\) \cite{roza} & \(T_3(114)^{315/31}\) & \ref{radicals}\\
Plane points over \(\Q\), \(\plane\) & \(T_3(11\,820\,000\,011\,814\,000\,172)\) & \ref{plane}\\
Fixed quartic, \(\quart\) & \(T_3(477)\) & \ref{fields}\\
Plane and quartic, \(\plane,\quart\) & \(T_3(422)\) & \ref{fields}\\
Model estimate \(\model_8\) & \(T_3(246)^{131}\) & \ref{models}\\
\(\plane\) and \(\model_0,\model_1\) & \(T_3(162)^{35/2+351\cdot2^{-67}}\) & \ref{models}\\
\(\mathsf A_0\) and \(\plane\) & \(T_3(92)\) & \ref{mixed}\\
\(\mathsf A_0,\plane,\mathsf U,\mathsf C\) & \(T_3(90)^{39/7+2^{-1699999994}}\) & \ref{mixed}\\
\bottomrule
\end{tabular}
\end{center}

The lower rows are implications. We state the required inequalities
explicitly, drawing on the proposed statements of Alp\"oge \cite{alp}.
The public statement files used here contain placeholder proofs.
We do not use those proofs, the separate height conjecture in that
archive, any Riemann hypothesis, or inter-universal Teichm\"uller theory.
The hypotheses differ, so the size of the last parameter alone does
not compare their strength.

Theorem~\ref{twist} gives a uniform bound for plane Fermat twists.
Proposition~\ref{twoexception} gives a second geometric approach
using fixed curves. Section~\ref{outlook} compares seven further
criteria. Corollary~\ref{fc} records a Fermat--Catalan consequence.

{\small\tableofcontents}

\subsection{The quantitative input}
For an integer \(s\ge2048\), set
\begin{equation}\label{scales}
 k=2^{2s^{90}},\qquad L_s=\exp(1000k^{10}),\qquad
 g_s=1-\frac{\alpha}{\log s+\beta}.
\end{equation}
We use two estimates for the dimension of an auxiliary space. The
letters \(\M\) and \(\J\) stand for the moment and joint estimates.
All terminating decimals in the proofs denote rational numbers.
\begin{equation}\label{rows}
\begin{array}{c|rrrc}
 &\alpha&\beta&\gamma=\alpha/7.6&s_0\\ \hline
 \M&6.0534&1.28&0.7965&\ceil{\exp(16.243)}\\
 \J&3.116&2&0.41&2048
\end{array}
\end{equation}
\begin{theorem}[Effective radical estimate]\label{abc}
Fix either row of \eqref{rows}. For all positive coprime integers
\(a,b\), with \(c=a+b\), and every integer \(s\ge s_0\), one has
\begin{equation}\label{ineq}
             H\ge L_s\quad\Longrightarrow\quad W>g_sH .
\end{equation}
\end{theorem}

The proof has two parts. The arithmetic implication in
Section~\ref{sec:arith} is a computer-assisted proof by a modification
of the Lean development of OpenAI \cite{formal}. In
Section~\ref{sec:packing} we give the two counting arguments. The proof
of \(\M\) is also formalized. The stronger estimate \(\J\) uses a
paper proof with an integer interval calculation. The two builds of the
formal proof have different hypotheses. Section~\ref{sec:formal} specifies
which statements can be checked from the power sum alone.

\subsection{Comparison with earlier bounds}
For fixed hyperbolic exponents, the finiteness theorem of Darmon and
Granville \cite{dg} applies to generalized Fermat equations. Our
quantitative starting point for varying exponents is the rational
\abc\ argument of OpenAI \cite{oai,formal}. Theorem~A of \cite{oai}
displays a six-level cutoff. A separate Lean proof of qualitative
Fermat--Catalan finiteness based on the same upstream development
appears in \cite{prizmic}. A sharper comparison is available directly
from the formal theorem \code{log\_radical\_bound}. For
\(0<\delta<1/2\), put \(n=\ceil{64000/\delta}\) and \(u=2^n\).
The formal theorem gives
\[
 H\ge H_0=2^{(2^{u^{50}})^3}\quad\Longrightarrow\quad
 W>(1-\delta)H .
\]
Consequently \(W\le(1-\delta)H\) already implies \(c<T_4(50n+2)\),
since \(T_3(50n+2)=2^{2^{4u^{50}}}>2H_0\).
The question here is how small a parameter one can obtain at the
\emph{same} radical saving.

\begin{table}[ht]
\caption{Sufficient values of \(m\) in \(c<T_4(m)\) for the indicated
upper bound on \(W/H\). The last two columns use \(s\) a power of two.}
\label{tab:compare}
\centering
\begin{tabular}{@{}lrrrr@{}}
\toprule
Source of the saving & \(W/H\) at most & From \cite{formal} & \(\M\) & \(\J\)\\
\midrule
Hyperbolic exponents & \(41/42\) & \(134\,400\,002\)& \(32\,855\)& \(16\,745\)\\
Beal, cubic Fermat only & \(11/12\) & \(38\,400\,002\)& \(9\,275\)& \(4\,685\)\\
Beal, classical exclusions & \(71/105\) & \(9\,882\,402\)& \(2\,345\)& \(995\)\\
\bottomrule
\end{tabular}
\end{table}

The tower height in Table~\ref{tab:compare} is the same throughout.
For small \(\delta\), the upper bound on its final parameter changes from
\(3\,200\,000/\delta+O(1)\) to
\((90\alpha/\log 2)/\delta+O(1)\). The gain comes mainly from the
coefficient in the required lower bound for \(\log s\). The larger
power \(90\) in \eqref{scales} is included in this comparison.

The conditional approaches in \cite{roza,yao,younso} use
numerical radical estimates strong enough to address the small-height
range. Our result trades that strength for an explicit bound valid
without those numerical hypotheses. The same \(71/105\) reduction
appears in \cite[Corollary 2.3]{roza}, \cite[(2.1)]{yao} and
\cite[Section 1]{younso}. We spell out the signed reductions because reversing
the side of a fourth power can change the theorem one needs.
Theorem~\ref{main} requires no extra numerical hypothesis on multipliers or on heights of points on curves. Section~\ref{sec:mult} gives
bounds for the multiplier itself. Section~\ref{sec:twists} treats
a family of curves on which the degree can vary.

\section{From a radical saving to a bound for the power sum}\label{sec:apps}

\begin{prop}\label{cut}
Use either row of \eqref{rows}. Suppose that \(W\le(1-\delta)H+B\).
For \(s\ge s_0\) put \(\eta=g_s-(1-\delta)\). If \(\eta>0\), then
\begin{equation}\label{err}
              H<\max\{L_s,B/\eta\}.
\end{equation}
If \(B=0\), the weaker assumption \(\eta\ge0\) suffices for \(H<L_s\).
In particular, when \(B=0\), \(0<\delta\le19/55\) and \(e\ge11\)
is an integer satisfying
\begin{equation}\label{scale}
  \alpha\le\delta(0.6931471803\,e+\beta),
\end{equation}
one has \(c<T_4(90e+5)\).
\end{prop}
\begin{proof}
If \(H\ge L_s\), Theorem~\ref{abc} gives \(\eta H<B\).
For the last claim take \(s=2^e\). Since
\(\log2>0.6931471803\), condition \eqref{scale} gives
\(\log s+\beta\ge\alpha/\delta\ge22\gamma\).
Thus \(s\ge s_0\) for either row, and \(\eta\ge0\).
For any \(m\) satisfying \(2^m\ge20s^{90}+12\) we have
\[
 T_2(m)\ge4096k^{10},\qquad
 \log T_3(m)\ge4096k^{10}\log2>1000k^{10}+\log2.
\]
It follows that \(2L_s<T_3(m)\) and hence
\(L_s<T_3(m)\log 2=\log T_4(m)\).
Taking \(m=90e+5\) suffices.
\end{proof}

An immediate use of \eqref{err} is to allow moving coefficients.
If the three terms of a positive coprime sum are \(d_i u_i^{r_i}\)
with positive integers \(d_i,u_i,r_i\), then
\[
 W\le\Big(\sum_i 1/r_i\Big)H+\log\rad(d_1d_2d_3).
\]
Each \(u_i\) is at most \(c^{1/r_i}\). Thus only the prime support
of the coefficients enters the additive error. More generally, if
this error is at most \(\lambda H+B_0\), one may use
\(\delta=1-\lambda-\sum_i 1/r_i\) and \(B=B_0\).
Section~\ref{sec:twists} gives a geometric source of such errors.

\begin{lemma}\label{weak}
For exponents at least two with reciprocal sum strictly below one, \(W<41H/42\).
For exponents at least three, \(W<11H/12\).
\end{lemma}
\begin{proof}
In any representation of \(a,b,c\) by powers with exponents \(i,j,k\),
the radical is at most the product of the bases. Both summands are
strictly smaller than their sum. Hence
\begin{equation}\label{sigma}
             W/H<\sigma(i,j,k)=1/i+1/j+1/k .
\end{equation}
Sort just the exponents, so that \(i\le j\le k\). For \(i\ge3\)
the hyperbolic condition excludes \((3,3,3)\), giving \(\sigma\le11/12\).
For \(i=2\) we have \(j\ge3\). If \(j=3\) then \(k\ge7\), and if
\(j=4\) then \(k\ge5\). For \(j\ge5\) use \(k\ge j\). The largest
of these bounds is \(41/42\). For the Beal assertion, Fermat's theorem
for cubes excludes \((3,3,3)\) without a hyperbolicity hypothesis.
\end{proof}

\begin{lemma}[Classical exclusions]\label{strong}
For exponents at least three in \eqref{sum}, the reduced labels defined below satisfy \(\sigma(i,j,k)\le71/105\), hence \(W<71H/105\).
\end{lemma}
\begin{proof}
The case of two unit summands is impossible. With exactly one, the
two remaining powers are consecutive. By \cite{mih} they must be
\(8,9\), and \(9\) has no representation of exponent at least three.
All bases therefore exceed one.

Replace each exponent by an odd prime divisor if there is one, or
by four if the exponent is a power of two. Raise the base to the
corresponding quotient. This preserves the three values, their signs
in the equation and primitivity. Write \(i\le j\le k\) for the sorted
labels, remembering their positions. The inequality
\(1/k>71/105-1/i-1/j\) leaves precisely the following possibilities,
with each \(k\) still restricted to four or an odd prime.
\[
 \begin{array}{c|l}
 (i,j)&k\\ \hline
 (3,3)& k<105\\
 (3,4)&4,5,7\\
 (3,5)&5\\
 (4,4)&4,5
 \end{array}
\]
Indeed, for the remaining pairs starting at \((3,7),(4,5),(5,5)\),
even \(k=j\) gives a sum at most \(71/105\).

For the first row, move the cubes to the same side by changing signs
of their bases and, if necessary, negating the equation. Use
Chen and Siksek \cite[Theorem~2]{cs}, with the cubic case also following
from Fermat's theorem. With two fifth powers and a cube use the main
theorem of Darmon and Merel \cite{dm} on the sum of like powers,
together with modularity \cite{bcdt}.

For two fourth powers on the same side, a cube on the other side is
covered by \cite{dm,bcdt}. For a fifth power write
\(u^4+(v^2)^2=w^5\) and apply \cite[Theorem~1]{ben} to the positive coprime
integers \(u,v^2,w\). Fourth powers on
opposite sides give a difference of fourth powers. Apply
\cite[Theorem~2.1(i)]{kl} with \(m=0\) for a cube or a fifth power.
Three fourth powers are excluded by Fermat's theorem in degree four.

Finally the odd powers can absorb the necessary signs in
\((3,4,5)\) and \((3,4,7)\). Apply \cite[Theorem~1.1]{ss} to the
first. For the second, write the fourth power as a square and use
\cite[Theorem~1.1]{pss} on \(u^2+v^3=w^7\). None of the absolute
values of \(u\) in its nontrivial list is a square.
Indeed \(3,71,2213459,15312283\) are 3 or 7 modulo 8
and \(21063928\) has 2-adic order 3. This accounts
for both positions of the even power. Equation~\eqref{sigma} now
gives the claim.
\end{proof}

\begin{cor}[A consequence for Fermat--Catalan]\label{fc}
In \eqref{sum} replace \(x,y,z\ge3\) by \(x,y,z\ge2\) and \(1/x+1/y+1/z<1\). Then \(c<T_4(16745)\). If one base equals one, this bounds the values and allows arbitrary exponents on that base.
\end{cor}
\begin{proof}[Proof of Theorem~\ref{main} and Corollary~\ref{fc} assuming Theorem~\ref{abc}]
The choices in the following table verify \eqref{scale}. Each number
in a margin column is a strict lower bound for
\(g_{2^e}-(1-\delta)\), obtained by using the first seventeen terms
of \(2\sum_{j\ge0}3^{-2j-1}/(2j+1)=\log2\).
\[
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{\M}&\multicolumn{2}{c}{\J}\\
 \delta & e&\text{margin}& e&\text{margin}\\ \hline
 1/42&365&0.00000336&186&0.00000970\\
 1/12&103&0.00003825&52&0.00142742\\
 34/105&26&0.01019153&11&0.000056448
\end{array}
\]
Apply Proposition~\ref{cut} to the same triple as in
Lemmas~\ref{weak} and \ref{strong}. This proves the last two columns of
Table~\ref{tab:compare}. For the Beal assertion all bases are at
least two by Lemma~\ref{strong}. Now \(2^x\le A^x<U\) and \(A^3<U\),
and the two other terms give the remaining inequalities.
\end{proof}

\section{Counting the conditions on Witt coordinates}\label{sec:packing}

The auxiliary polynomial has two blocks of Witt coordinates. Its
coefficients are unknowns at a fixed weighted degree. After a change
of coordinates and a power substitution, each coefficient that must
vanish contributes a linear condition. We describe the two index sets
explicitly. Keeping the exact degree will be important twice, first
for a congruence and then for the restriction imposed by the second
block.

Fix integers \(p\ge1,\ s\ge2048,\ D\ge s^6p^{s-1}\), and a real
\(0<\eps\le1/22\). Primality of \(p\) is unnecessary for the count.
Write
\[
 t=\eps D,\qquad P=D/2-0.992t,\qquad
 Q_n=(n-1)D/2-1.242nt .
\]
For nonnegative integers \(u_j,v_j\) with \(1\le j<s\), put
\[
 X=\sum_{j=1}^{s-1}p^ju_j,\qquad
 Y=\sum_{j=1}^{s-1}p^jv_j,\qquad
 E=\sum_{j=1}^{s-1}jp^j(u_j+v_j).
\]
The remaining exponents \(i,j_0\) are nonnegative integers. An
\emph{input} satisfies \(i+X+j_0+Y=D\). A \emph{violation} includes
a positive integer \(n\) and satisfies
\begin{equation}\label{degrees}
 i+X+n(j_0+Y)=nD,\qquad
 \begin{cases}
 i+X<P & (n=1),\\
 i+X\ge nP,\quad i<Q_n & (n\ge2).
 \end{cases}
\end{equation}
We count exponent vectors with multiplicity one and keep different
orders \(n\) distinct.

\begin{prop}[Common energy cutoff]\label{count}
Fix a row of \eqref{rows} and assume
\(\eps(\log s+\beta)\ge\gamma\).
There exists \(L\) such that the number of inputs with \(E\le L\)
exceeds three times the number of all violations with \(E\le L\).
In particular, the factor three may be replaced by any \(1\le K\le3\).
\end{prop}

\subsection{A weighted comparison}
For a scale \(B>0\), give each vector \((u_j,v_j)_{1\le j<s}\)
probability proportional to \(\exp(-E/B)\). Conditional on the vector,
count all choices of the remaining indices. A positive expectation of
the number of inputs minus three times the number of violations implies
Proposition~\ref{count}. Indeed, all inputs have \(E\le(s-1)D\).
Discarding larger energies can only increase the weighted difference
before normalization. At a fixed vector, \eqref{degrees} for \(n\ge2\)
implies
\begin{equation}\label{high}
                 X>nP-Q_n=D/2+nt/4 ,
\end{equation}
so only finitely many orders remain. Group by integral energy, writing
\(b_j\) for the unweighted difference at energy \(j\) and \(B_j\)
for its partial sums. With \(w_j=\exp(-j/B)\) and \(m=(s-1)D\),
\[
 \sum_{j=0}^{m}w_j b_j=w_m B_m+\sum_{j=0}^{m-1}(w_j-w_{j+1})B_j .
\]
Some \(B_j\) must therefore be positive. This argument produces a
single cutoff for every order and every block.

The coordinates are independent geometric variables. A useful exact
realization is \(u_j=\floor{BZ_j/p^j}\), with independent exponential
variables \(Z_j\) of rates \(j\). Use an independent copy for \(v_j\).
In particular, writing \(N=s-1\), we have
\begin{equation}\label{couple}
 \sum_{j=1}^N Z_j-\Delta\le X/B\le\sum_{j=1}^N Z_j,\qquad
 \Delta=B^{-1}\sum_{j=1}^N p^j\le D/(Bs^5).
\end{equation}

\subsection{The moment estimate}
In row \(\M\), take \(B=(D/2-0.49t)/\mathcal H_N\) where
\(\mathcal H_N=\sum_{j=1}^N1/j\). For \(M=\E X=\E Y\),
\[
 D/2-0.491t\le M\le D/2-0.49t,\qquad \Var X\le1.65B^2 .
\]
Indeed, \(\eps\ge0.7965/(\log s+1.28)\) gives \(D/s^5<0.001t\)
and \(t>1000\). Use \eqref{couple} for the mean. The contribution
of the \(j\)-th variable to the variance is
\(p^{2j}/(4\sinh^2(jp^j/(2B)))\le B^2/j^2\), and
\(\sum_{j\ge1}j^{-2}<1.65\).
Also \(\mathcal H_N\ge\log s+1/2\), by integrating \(1/x\) with the
trapezoidal upper sum from \(1\) to \(s\). Indeed, that sum is
\(\mathcal H_N-1/2+1/(2s)\). Its excess over the integral on the
first interval alone is \(3/4-\log2>1/20>1/(2s)\), and all other
intervals have nonnegative excess. Thus
\[
 \eps\mathcal H_N\ge0.7965-0.78\eps
 >0.7965(1-0.98\eps),\qquad 0.7965B<t/2 .
\]

Fix the positive-index coordinates and write \(x=X-M\).
For \(n=1\), the distinct positive ranks \(r=i+1\) satisfy
\(r+t/2\le-x\), so that \(tr\le x^2/2\).
For \(n\ge2\), \(i\equiv-X\pmod n\) by \eqref{degrees}.
Consequently
\[
 r=1+\floor{(Q_n-i)/n}
\]
gives distinct positive ranks at each \(n\). Since
\(X\ge nP-Q_n+n(r-1)\), we get
\[
 nr+0.249t(n+1)\le x,\qquad
 tr\le\frac{250}{249}\frac{x^2}{n(n+1)} .
\]
The second inequality follows by squaring the first and using
\((u+v)^2\ge4uv\). The two kinds of violation occupy opposite signs
of \(x\). Summing \(1/(n(n+1))\) for \(n\ge2\) gives \(1/2\).
The total number of violations is at most \(125x^2/(249t)\).
The expected input count is at least \(D-2M\ge0.98t\).
The desired comparison now follows from
\[
 3(125/249)\,1.65 < 3.92(0.7965)^2 .
\]
This proves row \(\M\). The formal proof uses finite boxes and bounds
their moments about the untruncated center \(M\).

\subsection{A simultaneous estimate for both coordinate blocks}
For row \(\J\), take
\[
 B=\frac D{2(\log s+2)},\qquad
 \lambda=t/B\ge0.82,\qquad d=10^{-14}.
\]
The error in \eqref{couple} satisfies
\(1/B\le\Delta\le 2(\log s+2)/s^5<d\). The last function decreases
for \(s\ge2048\), and \(\log2048<8\).

By the independent spacings of ordered exponential variables,
\(S=\sum_{j=1}^N Z_j\) has the law of the maximum of \(N\) independent
rate-one exponentials. Indeed, their first minimum has rate \(N\)
and the remaining excesses are independent rate-one exponentials by
memorylessness. It follows that \(Z=-N\log(1-\exp(-S))\) has the
rate-one exponential law. Put \(G=-\log Z\), so that
\(F(u)=\Pr(G\le u)=\exp(-\exp(-u))\). The inequalities
\[
 u\exp(-u/2)\le1-\exp(-u)\le u\qquad(u\ge0)
\]
applied to \(u=Z/N\), together with \(\log(s/N)\le1/N\), give
\begin{equation}\label{gumbel}
 G-1/N-d\ \le\ X/B-\log s\ \le\ G+Z/(2N).
\end{equation}
For \(Y\), denote the independent copy by \(G',Z'\). No limiting
distribution is used in \eqref{gumbel}.

Let \(I,V_1,V_{\ge2}\) be the expected numbers of inputs, violations
of order one and higher-order violations, respectively, each divided
by \(B\). Write \(w_+=\max(w,0)\), and put
\[
             f(u)=F(2-u)F(2+u),\qquad a_0=0.992\cdot0.82.
\]
There are at least \((D-X-Y)_+\) inputs. Applying the upper half of
\eqref{gumbel} to both variables costs at most \(1/N\) in expectation.
The limiting positive part \((4-G-G')_+\) is the length of
\([G,4-G']\), taken as zero for reversed endpoints. Integrating the
probability of membership at \(2-u\) and using independence yields
\begin{equation}\label{input}
                 I\ge 2\int_0^\infty f(u)\,du-1/N.
\end{equation}
For order one there are at most \(1+(\min(P,D-Y)-X)_+\) choices.
Keeping \(D-Y\) is essential. After shifting by \(\log s\), the
comparison interval has endpoints \(G\) and
\(\min(2-0.992\lambda,4-G')\). The lower half of \eqref{gumbel}
costs \(1/N+d\) per endpoint, and counting integers costs at most \(d\).
Consequently
\begin{equation}\label{first}
              V_1\le\int_{a_0}^\infty f(u)\,du+2/N+3d .
\end{equation}

For \(n\ge2\), retain the integrality of \(U=(X+i)/n=D-Y-j_0\).
Write \(U=P+vB\) with \(v\ge0\). Each \(U\) determines at most one
pair \((i,j_0)\). Necessarily
\[
 X/B>\log s+2+n(\lambda/4+v),\qquad
 Y/B\le\log s+2+0.992\lambda-v .
\]
By the maximum law and \eqref{couple}, the first event has probability
at most \(\exp(-2-n(\lambda/4+v))\), by the union bound. Dropping
\(-v\) in the second gives the upper bound
\[
 F_\lambda=\exp\big(-(2047/2048)\exp(-2-0.992\lambda-d)\big),
\]
since \((1-y)^N\le\exp(-Ny)\) for \(0\le y\le1\).
For each prospective integer \(U\) these events are independent.
Sum from \(U=\ceil P\) in steps of one. The decreasing exponential
in \(v\) is bounded in the normalized sum by its integral plus
\(1/B\) times its initial value. Hence
\begin{equation}\label{higher}
 V_{\ge2}\le
 \exp(-2)F_\lambda\sum_{n\ge2}\frac{\exp(-\lambda n/4)}{n}
 +d\exp(-2)\sum_{n\ge2}\exp(-\lambda n/4).
\end{equation}
Each product \(F_\lambda\exp(-\lambda n/4)\) has logarithmic derivative
at most \(0.992\exp(-2)-n/4<0\). We can therefore put
\(\lambda=0.82\) throughout the right-hand side.

\subsection{An integer certificate for the margin}\label{sec:cert}
Here are details sufficient to reproduce the interval calculation in
\code{count.py}. On the positive half-line \(f(u)=\exp(-2\exp(-2)\cosh u)\)
decreases. Take \(M_0=4096,\ b_0=\floor{M_0a_0}\). A lower bound for
\(J=2\int_0^{a_0}f-\int_{a_0}^\infty f\) is
\[
 \frac{2}{M_0}\sum_{j=1}^{b_0}f(j/M_0)
 -\frac1{M_0}\sum_{j=b_0}^{6M_0-1}f(j/M_0)-10^{-20}.
\]
For \(u\ge6\), \(\exp(u-2)>50+(u-6)\), which bounds the omitted
tail by \(\exp(-50)<10^{-20}\). In the first series of \eqref{higher}
put \(z=\exp(-0.205)\) and bound the terms from \(130\) onward by
\(z^{130}/(130(1-z))\). Sum the second series geometrically.

For clarity, the only transcendental operation required in these
rules is exponentiation. For \(0\le u\le100\) enclose \(\exp u\)
between \((1+u/m)^m\) and \((1-u/m)^{-m}\) with \(m=2^{20}\).
Round the two bases outwards to multiples of \(10^{-24}\), square
twenty times with the same directed rounding and use reciprocals for
negative inputs. For an interval argument, use monotonicity.
These integer operations give
\[
 J\ge0.3378437932,\qquad V_{\ge2}\le0.1109966709 .
\]
Combining \eqref{input}--\eqref{higher} with \(N\ge2047\) gives
\[
 I-3(V_1+V_{\ge2})\ge J-3V_{\ge2}-7/2047-9d>1/4000 .
\]
The common cutoff argument proves Proposition~\ref{count} for \(\J\).

\section{The arithmetic implication}\label{sec:arith}

We specify the part of the proof supplied by a formal derivation.
This also identifies where the change in counting affects the final
bound. The arithmetic construction follows the rational single-target
argument in \cite{oai,formal}. Merely substituting a new value of
\(s\) into the theorem of \cite{formal} would leave its original
lower bound for \(\log s\) in force.

\begin{prop}[Formal arithmetic implication]\label{bridge}
Fix one row of \eqref{rows} and assume the assertion of
Proposition~\ref{count} for that row, with all its parameters
universally quantified. Let \(a+b=c\) be a positive coprime sum.
For any \(s\ge2048\) and \(0<\eps\le1/22\) with
\(\eps(\log s+\beta)\ge\gamma\),
\begin{equation}\label{bridgeeq}
       W\le (1-7.6\eps)H\quad\Longrightarrow\quad H<L_s .
\end{equation}
\end{prop}
\begin{proof}[Computer-assisted proof]
In \code{SharpHeight.lean}, apply \code{Beal.smaller\_bound} to
\[
 \code{Rational.no\_case14 (Line.nonvanishing pack) one\_target}
\]
in the effective \abc\ namespace. Here \code{pack} denotes the
assertion of Proposition~\ref{count} as encoded in the corresponding
\code{Count.Encoding} module. Its output permits a subset of the
inputs and requires a finite set containing exactly the violations.
Taking all the inputs and all the violations at the common cutoff
fulfils this specification. The exponent vector is indexed by
\(\{0,1\}\times\{0,\ldots,s-1\}\). Its two entries at index zero
are \(i,j_0\), and its positive-index entries are \(u_j,v_j\).
Thus the two weight equalities and the test on the first base
exponent in that module are precisely \eqref{degrees} and the input
equality of Section~\ref{sec:packing}.

We describe the proof dependencies and numerical estimates below.
The source files identified in Section~\ref{sec:formal} give the
formal derivation of the arithmetic steps, including nonvanishing,
rank and transport.

\smallskip
\noindent\emph{Parameters.}
A violation of \eqref{bridgeeq} would give \(H\ge L_s\). Reorder
only the summands and put
\[
 X_0=H^{1/1000},\qquad b_0=\ceil{H^3},\qquad
 q=s^3b_0,\qquad T=k^6b_0 .
\]
Then \(k\ge\exp(s^{90})\), \(X_0\ge\exp(k^{10})\),
\(H^3\le q\le H^4\), and \(T=k^6q/s^3\). Together with the
radical deficit these data are the structure \code{Case14} of
\code{SharpCase}. This step uses the actual logarithm of the given
integer \(c\).

\smallskip
\noindent\emph{Auxiliary polynomial and divisibility.}
The dimension inequality permits simultaneous vanishing in the
three coordinate systems. In the higher-order conditions the term
subtracted in \(Q_n\) costs \(1.242nt\). Differentiation increases
the coefficient allowed in the vanishing estimate to \(1.25\).
The comparison of jets and the integral exponents use \(1.251\).
The construction groups powers at \(\ceil{80/\eps}\). The rounding
and grouping losses in \code{SharpWeights} give the total coefficient
\[
                 1.251+1/250+1/160=1009/800 .
\]
The resulting three divisibilities belong to three separate blocks
of an integer matrix. Their factors are pairwise coprime. The
estimate compares the size of entries of the first block with the
product of the three factors. Applying all three divisibilities
directly to a single entry would be unjustified.

\smallskip
\noindent\emph{A strict saving at one label.}
In \code{SharpProbe}, write \(u=\log a,\ v=\log b\) with
\(a\le b\), and put \(C_0=1009/800\). After cancellation of
\(u/2\), the required inequality follows from
\[
 C_0(u+v+H)+H-u\le 3C_0 H,
 \qquad v\ge H-\log2\ge H-0.0002\eps H.
\]
The first uses \(C_0>1\) and the second uses the height threshold.
In particular no lower bound for the ratio of the summands is needed. The deficit contributes
\(7.6\eps H/2\). The three block losses and remaining overheads leave
at least
\begin{equation}\label{margin}
 \left(3.8-3\frac{1009}{800}-0.0015-\frac1{80}-0.0001\right)
 \eps H=0.00215\,\eps H>0 .
\end{equation}
The factor \(1/80\) uses \(\eps s\ge80\), which follows from
\(\eps(\log s+\beta)\ge\gamma\) in both rows. The certificate
construction and the nonvanishing statement give the rank conditions
for the matrices in arbitrarily large residual characteristics.
The lemma \code{build} in \code{SharpDeduction} combines the target
and its cheaper congruent replacements into an instance of the
single-target criterion.

\smallskip
\noindent\emph{Simultaneous transport and contradiction.}
The scale choices are used in two places. In the tail estimate the
product of \(4s^9\) and \(20/(81s^8)\), divided by two, is
\(40s/81>1001\). The intermediate scale in \code{Fold.BoxScales}
lies between \(s^{90}/4\) and \(s^{90}/2\).
The inequalities \(s^{89}/256\ge8s^{88}\) and \(k\ge\exp(s^{90})\)
allow all labels to be transported with the same parameters. The
lower bound for \(X_0\) is used in recovering the data needed for
this transport.

For precision, the final contradiction uses a cost associated to an
ordered list of labels. In the notation of \code{Price.RepeatedTarget},
for \(1\le i\le N_*\) take the maximum \(M_i\) of the cost of the
first \(i\) entries over lists of auxiliary prime labels of length
\(N_*\). Repetitions are allowed. The distinguished target is
excluded from these lists. The construction places every \(M_i\) in an
interval of length \(3n_* S_*^{21}\), where \(n_*,S_*,m_*,N_*\)
are given by
\[
 S_*=s,\quad n_*=k^6,\quad
 m_*=\ceil{\exp(100n_*s^{79})},\qquad
 N_*=\ceil{\exp(1000n_*s^{79})}.
\]
In particular \(N_*-1>6m_*n_*S_*^{21}\).
After a maximizing prefix, inserting the target increases the cost
by more than \(1/m_*\). There exists an auxiliary prime label whose
substitution for the target loses at most \(1/(2m_*)\) and restores
an admissible list.
Hence \(M_{i+1}>M_i+1/(2m_*)\) for every \(1\le i<N_*\).
The scale inequality \code{Cost.small\_step} forces at least one
increment to be at most \(1/(2m_*)\). The theorem
\code{one\_target} combines this contradiction with simultaneous
transport, and \code{no\_case14} applies it to the constructed
instance. This discharges the impossibility premise of
\code{smaller\_bound}, proving \eqref{bridgeeq}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{abc}]
For \(s\ge s_0\) take \(\eps=\gamma/(\log s+\beta)\). The choice of
\(s_0\) ensures \(0<\eps\le1/22\). By Proposition~\ref{count} the
hypothesis of Proposition~\ref{bridge} is satisfied. Its contrapositive
gives \(W>(1-7.6\eps)H=g_sH\) whenever \(H\ge L_s\).
\end{proof}

\section{Multipliers for effective \texorpdfstring{\(\boldsymbol{abc}\)}{abc}}\label{sec:mult}

The height threshold and the multiplicative constant in an \abc\
inequality behave differently. Define
\[
 K_*(\theta)=\sup_{\substack{a+b=c\\ a,b>0,\ (a,b)=1}}
 \frac{c}{\rad(abc)^\theta}\qquad(\theta>1),
\]
where the supremum ranges over integers. For a fixed row put
\[
 S(\theta)=\max\left\{s_0,
 \ceil{\exp\left(\frac{\alpha\theta}{\theta-1}-\beta\right)}\right\}.
\]
\begin{prop}\label{lift}
Write \(L=L_{S(\theta)}\). Then \(H\ge L\) implies \(c<R^\theta\),
and for all heights one has
\[
 \log K_*(\theta)\le
 \min\big\{\max(0,L-\theta\log2),\;(\theta-1)L+\theta\log2\big\}.
\]
\end{prop}
\begin{proof}
We have \(\theta g_{S(\theta)}\ge1\). Use Theorem~\ref{abc} above
the threshold and \(R\ge2\) below it to get the first bound.
For the second, interchange summands so that \(a\le b\), and let
\(d=\ceil{L/H}\). Then
\[
 a^d+bQ_d=c^d,\qquad Q_d=\frac{c^d-a^d}{c-a}\in\Z_{>0},
 \qquad Q_d\le2c^{d-1}.
\]
This sum is primitive since \((a,c)=1\). Its radical is at most
\(RQ_d\), and \(dH\ge L\). Applying the high-height inequality to
it gives \(dH<\theta[W+(d-1)H+\log2]\). Now \((d-1)H<L\).
Rearrange and take the supremum.
\end{proof}

\begin{cor}\label{halfline}
Fix \(\theta_0>1\) and write \(S=S(\theta_0)\). Throughout
\(\theta\ge\theta_0\) the function \(\log K_*(\theta)\) is the maximum
of the finitely many affine functions \(H-\theta W\) from triples with
\(H<L_{S+1}\).
\end{cor}
\begin{proof}
Since \(\log(1+1/S)\ge1/(S+1)\), \(\alpha>1\) and
\(\log j+\beta<j\) for \(j\ge S\), we have
\(g_{S+1}-g_S>(S+1)^{-3}\). For \(H\ge L_{S+1}>(S+1)^3\),
\[
 H-\theta_0W<-\theta_0<(1-\theta_0)\log2 .
\]
Because \(W\ge\log2\), the same comparison with \((1-\theta)\log2\)
holds for all larger \(\theta\). The latter value is attained by
\(1+1=2\) below the cutoff.
\end{proof}

This gives one finite set for a continuum of slopes. For a rational
\(\theta=p/q\), comparison within this set only requires comparison of
the rational numbers \(c^q/R^p\). The formal development \cite{formal}
already treats computation of the optimal multiplier at a fixed
rational exponent.

For Beal's conjecture, Lemma~\ref{strong} gives a simple test of the
size that a useful multiplier must have. For \(1<\theta<105/71\),
a bound \(K_*(\theta)\le K\) gives
\begin{equation}\label{target}
           (1-71\theta/105)H<\log K .
\end{equation}
At \(\theta=9/7\), for instance, the coefficient of \(H\) is
\(32/245\). The bound of Proposition~\ref{lift} remains enormous.
For row \(\J\), increasing \(\theta\) past \(1/g_{2048}\) cannot
lower the starting length below \(2048\). Thus changing the slope
alone has limited value for this estimate.

\subsection{What can be deduced by taking powers?}
The lift in Proposition~\ref{lift} improves a multiplicative constant.
We now show why it need not lower the height cutoff for a prescribed
radical ratio. Write \(\delta_s=1-g_s\).
Before each lift order the current summands so that \(a\le b\).
For any integer \(d\ge2\), applying \eqref{ineq} to the lifted
sum when \(dH\ge L_s\) gives
\begin{equation}\label{raised}
              W>(1-d\delta_s)H-\log2 .
\end{equation}
Here we used only \(\rad(Q_d)\le Q_d\le2c^{d-1}\).
Repeating this argument with successive degrees \(d_1,\ldots,d_r\)
gives the same right-hand side with \(d=\prod_j d_j\) and
\(-r\log2\) in place of \(-\log2\). Indeed the increments
\((d_j-1)d_1\cdots d_{j-1}H\) telescope.

\begin{prop}\label{barrier}
Fix either row of \eqref{rows} and \(1-2\delta_{s_0}<\rho<1\). Put
\(S=\min\{s\ge s_0:g_s\ge\rho\}\). Among real pairs
\(H,W\ge\log2\) with \(W<\rho H\), impose \eqref{ineq} for every
\(s\ge s_0\) and \eqref{raised} for every \(s\ge s_0,\ d\ge2\)
with \(dH\ge L_s\). The supremum of \(H\) is exactly \(L_S\).
The same supremum holds if the term \(-\log2\) is omitted from
\eqref{raised}.
\end{prop}
\begin{proof}
The inequality at \(S\) gives \(H<L_S\). For the reverse direction
choose \(r<\rho\) such that \(r>1-2\delta_S\) and, if \(S>s_0\),
also \(r>g_{S-1}\). This is possible for \(S=s_0\) by hypothesis.
Otherwise
\[
 \log S+\beta<2(\log(S-1)+\beta),\qquad
 1-2\delta_S<g_{S-1}<\rho .
\]
Let \(H\) tend to \(L_S\) from below and put \(W=rH\).
For \(s<S\) we have \(r>g_s\), which also covers every powered
constraint at that \(s\). At \(s=S\) only powered constraints
can apply and \(r>1-2\delta_S\) suffices. For \(s>S\) with
\(dH\ge L_s\),
\[
       d\delta_s\ge\frac{L_s}{H}\delta_s
          >\frac{L_s}{L_{s-1}}\frac1s>1.
\]
Here \(\log s+\beta<s\), and \eqref{scales} gives
\(L_s/L_{s-1}>2^s\). Thus the stronger inequalities without the
constant term all hold.
\end{proof}

In particular this obstruction applies to row \(\J\) with
\(\rho=71/105\) and \(S=2048\). It concerns real pairs satisfying
the stated estimates. It says nothing about the existence of
integer triples realizing those pairs.

There is a precise arithmetic quantity missing from this argument.
Let \(R_d\) denote the radical of the product of the three terms
after lifting, and set \(G_d=(d-1)H-\log(R_d/R)\). If \(W\le\rho H\)
and \(dH\ge L_s\), then \eqref{ineq} implies
\[
             G_d<\big(d\delta_s-(1-\rho)\big)H .
\]
At \(s=2048,\ d=2\) in row \(\J\) and \(\rho=71/105\), the coefficient
lies between \(0.32369\) and \(0.32370\). Thus, for example, a
uniform saving \(G_2\ge0.32370H\) would exclude the upper half of
the interval \(H<L_{2048}\). This would require new information on
the primes introduced by \(Q_2=c+a\). The size bound on \(Q_2\)
alone supplies no such saving.

\section{Rational points on plane Fermat twists}\label{sec:twists}

Here we use the additive error in Proposition~\ref{cut}. Theorem~C
of \cite{oai} gives a height inequality with an unspecified constant
for curves of bounded complexity.
For the following class we keep the constants uniform as the degree
varies. We use the absolute logarithmic projective height \(h\) with
maximum norms at all places. For a matrix or a form, \(h\) refers to
the single vector of its entries or coefficients.

\begin{theorem}\label{twist}
Let \(n\ge4\) and let \(G\in\Z[X_1,X_2,X_3]\) be a primitive
homogeneous form of degree \(n\). Assume that over \(\overline{\Q}\)
\[
  G=\ell_1^n+\ell_2^n+\ell_3^n,\qquad
  T=(\ell_1,\ell_2,\ell_3)^{\mathsf t}\in\mathrm{GL}_3(\overline{\Q}),
\]
where the linear forms are the rows of \(T\). For every
\(P\in\PP^2(\Q)\) with \(G(P)=0\),
\[
        n\,h(P)\le \frac{L_{2^{106}}}{6}+10^6(1+h(G)).
\]
Using only the moment estimate in Theorem~\ref{abc}, one may replace
\(106\) by \(208\). If \(G\) is not diagonal in the given coordinates, then
\begin{equation}\label{rigid}
 h(G)\ge(n-3)\log 2-\log\left(n\binom{n+2}{2}\right).
\end{equation}
With the joint estimate, a diagonal form of degree
\(n\ge5\) satisfies the stronger inequality
\begin{equation}\label{diagh}
 n h(P)\le\max\{L_{2048}+3h(G),\tfrac{339}8 h(G)\}.
\end{equation}
The leading coefficient of \(n\) in \eqref{rigid} is best possible.
The order \(1/n\) of the coefficient of \(h(G)\) in the bound for
\(h(P)\) is also best possible as \(n\) varies.
\end{theorem}

\begin{proof}
Fix a finite Galois field containing the entries of \(T\) and the
\(n\)-th roots of unity. Use absolute values extending the usual
ones on \(\Q\), with \(|p|_v=p^{-1}\) at \(v\mid p\), and the
usual local degree weights divided by the field degree.

\smallskip
\noindent\emph{Descent to a rational sum.}
The Hessian determinant is
\[
 \mathcal D=[n(n-1)]^3(\det T)^2(\ell_1\ell_2\ell_3)^{n-2}.
\]
Unique factorization implies that Galois permutes the three projective
rows. Their \(n\)-th powers are linearly independent by the change
of variables \(T\). Thus every row multiplier is an \(n\)-th root
of unity. Choose primitive integral coordinates for \(P\) and put
\(x_i=\ell_i(P)^n\). Since \(\sum x_i=0\), the quantities
\[
 S=\sum_{i<j}x_ix_j,\qquad Q=x_1x_2x_3,\qquad
 \Delta=-4S^3-27Q^2=\prod_{i<j}(x_i-x_j)^2
\]
are rational. Consider \(Z=(-4S^3:27Q^2)\).

At each place divide all \(x_i\) by a coordinate of largest absolute
value and relabel to make \(x_1=1\) locally. Then \(S=Q-1\) for
the normalized coordinates. At a finite place
\(\max(|S|_v,|Q|_v)=1\), and the maximum norm defining \(Z\) is
at least \(|108|_v\). At infinity, either \(|Q|_v\ge1/4\) or
\(|S|_v>3/4\). In both cases the norm is at least one.
Restoring the scaling of degree six and using the adjugate matrix
for the second inequality gives
\begin{equation}\label{zheight}
 h(Z)\ge6n\,h(TP)-\log108,\qquad
 h(P)\le h(TP)+2h(T)+\log6 .
\end{equation}
If \(SQ\Delta=0\), then \(Z\) is one of \(0,1,\infty\), and
\(h(Z)=0\). In this case we skip the local radical estimate. For the local argument assume \(SQ\Delta\ne0\).

\smallskip
\noindent\emph{A height for a change of basis.}
At a finite place let \(M_v\) be the largest absolute value of an
entry of \(T\). At infinity take the largest sum of absolute values
in any row. Write \(h_M=\sum_v n_v\log M_v\), where \(n_v\) are the
normalized local weights. Thus \(h(T)\le h_M\).
We claim that, for \(N=\binom{n+2}2\),
\begin{equation}\label{directional}
 (n-3)h_M\le h(G)+\log(nN).
\end{equation}
At each place take a row \(i\) attaining \(M_v\), and let \(w_i\)
be column \(i\) of the adjugate of \(T\). Then
\[
 \partial_{w_i}G=n\det(T)\ell_i^{n-1}.
\]
At finite places take Gauss norms, using multiplicativity and
\(\|w_i\|_v\le M_v^2\). At an infinite place the same bound holds
for the largest entry of \(w_i\), by expanding the two-row minors.
Evaluate at a point of the complex unit polydisc at which
\(|\ell_i|=M_v\). Differentiating each monomial costs at most
\(nM_v^2\). Hence
\[
 |n\det T|_v M_v^{n-1}
 \le \|G\|_v M_v^2 (nN)^{\mathbf1_{v\mid\infty}} .
\]
The product formula proves \eqref{directional} even though \(i\)
can depend on the place. If a row has two nonzero entries \(u,v'\),
then \(M_v\ge |uv'|_v^{1/2}\) at finite places and
\(M_v\ge2|uv'|_v^{1/2}\) at infinity. It follows that \(h_M\ge\log2\).
If no such row exists, invertibility makes \(G\) diagonal.
This proves \eqref{rigid}.

\smallskip
\noindent\emph{Cost of the exceptional primes.}
Put \(d_v=3\log M_v-\log|\det T|_v\), nonnegative by the
ultrametric inequality or Hadamard's inequality. At the finite
places over \(p\) these numbers coincide, since Galois permutes
the rows up to roots of unity. Denote the common value by \(d_p\).
The \(n\)-th power of a nonzero entry of maximal size has at most
three conjugates. Its valuation normalized by
\(\operatorname{ord}_v(p)=1\) has denominator \(1,2\) or \(3\).
As \((\det T)^{2n}\in\Q\), the factor three in \(3\log M_v\) gives
\(2n d_p/\log p\in\Z\). The product formula now gives
\begin{equation}\label{bad}
 B_{\rm bad}=\sum_{p\mid6n\ \mathrm{or}\ d_p>0}\log p
       \le\log(6n)+6n h_M .
\end{equation}

At any remaining prime divide \(T\) by an entry of largest absolute
value. The resulting matrix and its inverse are integral, hence
substitution preserves the Gauss norm of a form. Applying this to the
Fermat form and using the primitivity of \(G\) shows that the dividing
entry has absolute value one. Therefore \(T\) itself is integral
and invertible over the local integers. Inertia cannot permute the
rows, since their reductions are linearly independent. A row
multiplier reducing to one is trivial because \(p\nmid n\).
Thus inertia fixes every entry. In particular, all \(x_i\) have
orders divisible by \(n\), at least one is a unit, and each
\(x_i-x_j\) has integral order. The order of \(\Delta\) is even.

Clear denominators and divide out the
common content of \((-4S^3,27Q^2,\Delta)\). Reorder absolute values
to obtain a primitive positive sum, with logarithmic height \(H'\)
and log radical \(W'\). At a good prime at least one of the first
two entries was a unit, so their normalization has changed no
valuation there. The three orders are multiples of \(3,2n,2\),
respectively. Hence \(h(Z)\le H'\) and
\[
 W'\le\left(\frac13+\frac1{2n}+\frac12\right)H'+B_{\rm bad}
     \le\frac{23}{24}H'+B_{\rm bad}.
\]
For row \(\J\) with \(e=106\), or \(\M\) with \(e=208\),
\(\alpha<(1/24-1/25000)(0.6931471803\,e+\beta)\).
Proposition~\ref{cut} gives \(H'<\max(L_{2^e},25000B_{\rm bad})\).

\smallskip
\noindent\emph{Forms which are not diagonal.}
By \eqref{rigid}, \(n\le16(1+h(G))\). Indeed
\((n-3)\log2-3\log n\ge n/16-1\) for \(n\ge16\), by comparison
at 16 and differentiation. As \(N\le n^2\), \eqref{directional}
therefore gives \(nh_M\le4(h(G)+3\log n)\le34(1+h(G))\).
From \eqref{zheight} and \eqref{bad}, including the case \(h(Z)=0\),
\[
 n h(P)\le
 \frac{L_{2^e}+\log108}{6}
   +25000\left(\frac{\log(6n)}6+n h_M\right)
   +2n h_M+n\log6.
\]
Use \(\log(6n)\le5+h(G)\) to obtain the stated bound.

\smallskip
\noindent\emph{Diagonal forms.}
Write \(G=\sum a_iX_i^n\). If a coordinate of \(P\) vanishes,
the ratio of the other two has \(n\)-th power of height at most
\(h(G)\), which suffices. Otherwise use primitive integral
coordinates \(P_i\) and divide the summands by their common factor
\(b\). As \(\gcd(P_i)=1\), each prime has valuation in \(b\) at
most its largest valuation in the three coefficients. Hence
\(b\mid a_1a_2a_3\). The resulting positive coprime sum, after
taking signs into account, has height \(H'\) and log radical \(W'\)
satisfying
\[
 n h(P)\le H'+3h(G),\qquad
 W'\le3H'/n+3h(G).
\]
Indeed, at every prime outside \(a_1a_2a_3\) the valuations of
the three primitive terms are multiples of \(n\). The other
primes contribute at most \(\log|a_1a_2a_3|\).
For \(n\ge5\), row \(\J\) at \(s=2048\) gives
\(g_s-3/n>71/105-3/5=8/105\).
Thus \(H'\le\max\{L_s,(315/8)h(G)\}\), proving \eqref{diagh}.
For the general bound, in either row at \(s=2^{52}\) we have
\(g_s>4/5\). For all \(n\ge4\) this gives
\(H'\le\max(L_s,60h(G))\). Since \(6L_s<L_{2^{106}}\),
this suffices in both rows.

\smallskip
\noindent\emph{Sharpness in the degree.}
The forms \((X+Y)^n+Y^n+Z^n\) have height at most \(n\log 2\),
so the leading constant in \eqref{rigid} cannot be increased.
For the point bound put \(d=\lfloor n/2\rfloor\). There are
homogeneous binary forms \(A,B,C\) of degree \(d\) over \(\Q\),
not all zero, such that
\[
 A(S,T)S^n+B(S,T)T^n+C(S,T)(S+T)^n=0.
\]
There are \(3(d+1)>n+d+1\) unknown coefficients. All three forms
are nonzero since \(d<n\) and the three linear forms are pairwise
coprime. Clear denominators and specialize at \((m,1)\), omitting
finitely many \(m\) where a coefficient vanishes. The associated
primitive diagonal form has height at most \(d\log m+O_n(1)\)
and its point \([m:1:m+1]\) has height at least \(\log m\).
Consequently any uniform inequality \(h(P)\le A_n+B_nh(G)\)
on this family requires \(B_n\ge1/\lfloor n/2\rfloor\).
\end{proof}

The use of inertia in this proof avoids a factor equal to the degree
of a field splitting the twist. The conclusion concerns rational
points on plane forms geometrically linearly equivalent to the
Fermat form. It gives no uniform bound of this shape for arbitrary
smooth plane curves.

For instance, let \(i\ge4\) be the smallest label of a signed
power sum as in Section~\ref{setup}. Divide the larger labels by
\(i\) with remainders and take out the resulting \(i\)-th powers.
On this diagonal model
\(h(G)\le(i-1)H/j\) and \(i h(P)\ge H-(i-1)H/j\).
Thus for \(i\ge5\), \eqref{diagh} gives
\[
 (1-347(i-1)/(8j))H\le L_{2048}.
\]
When \(i=j\), the coefficient from the second term is a unit,
so its loss vanishes and one may replace \(j\) by \(k\) in the
denominator. For \(i\ge5\) the direct comparison in
Theorem~\ref{abc} already gives \(H<L_{2048}\) since \(W<3H/5\).
The point estimate has wider scope because it also covers
coefficient forms unrelated to the original powers.

\section{Reducing the problem to height estimates over number fields}\label{setup}

Return to the Beal equation \eqref{sum} with \(x,y,z\ge3\) and \(H,W,R\) as in the introduction. Put \(\ell=\log 2\).
By Lemma~\ref{strong} all bases are at least two. Retain one odd prime divisor of each exponent if possible and retain 4 otherwise. Absorb the quotient into the base. Write \(i\le j\le k\) for these labels (here \(k\) no longer denotes the scale of \eqref{scales}), \(D_i,D_j,D_k\) for the corresponding \emph{terms}, counting slots separately in case of ties. We keep the original signs when permuting the three slots. Fermat's last theorem \cite{wiles,tw} disposes of three equal labels. Thus
\begin{equation}\label{budget}
 W\le SH,\qquad S=\frac1i+\frac1j+\frac1k\le \sigma_0=\frac{11}{12}.
\end{equation}
Indeed \(\rad(D_e)\le D_e^{1/e}\), and at least one label is at least 4. The reductions in this section use only this elementary estimate. Write \(\sigma_1=71/105\) for the further bound on \(S\) in Lemma~\ref{strong}. For the quotient \(t=a/c\), the contacts with \(0,1,\infty\) are supported on \(a,b,c\) respectively. Any permutation gives another coordinate \(t'\) with \(H\le h(t')+\ell\), since a pair of the three terms includes at least one of size \(c/2\). This includes both possible positions of the even term.

\subsection{Four height statements}

Let \(h\) be the absolute logarithmic Weil height. For \(L/\Q\) of degree \(n\), set
\[
 \delta(L)=\frac{\log|\Delta_L|}{n},\qquad
 r_L(u)=\frac1n\sum_{\mathfrak p:\ v_{\mathfrak p}(u)\ne0\
                       \text{or } v_{\mathfrak p}(1-u)\ne0}\log N\mathfrak p.
\]
Valuations are integral and \(u\ne0,1\). A computable upper constant may always be replaced by a larger rational one. All asserted implications to effective bounds require such constants.
\begin{description}[style=multiline,leftmargin=2.8em,labelwidth=2.4em]
\item[\(\hypW\)] For every degree bound \(n\), effectively give \(M_n,A_n\ge1\) such that
\(h(u)\le M_n(\delta(L)+r_L(u))+A_n\) whenever \([L:\Q]\le n\).
\item[\(\hypE\)] Given a number field \(L\), effectively bound \(h(q)\) for all \(L\)-points of
\(\FF\colon q^4+r^4=1\). Arbitrary effective dependence on the field is allowed.
\item[\(\hypF\)] For every \(n\), effectively give \(C_n\ge1\) such that
\(h(q)\le C_n(1+\delta(L))\) on \(\FF(L)\) for every \([L:\Q]\le n\).
\item[\(\mathsf{J}_\beta\)] On the Frey curves of Section~\ref{frey}, effectively bound
\(h(j_E)\le\beta\log N_E+B_J\) with \(N_E\) the conductor and \(\beta\ge0\).
\end{description}
In particular \(\hypW\) permits a slope much larger than one. The quantification over fields of the same degree is essential. Finiteness of a set of rational points on a fixed curve \cite{falt} supplies no algorithm for \(\hypE\) here.

\begin{theorem}[Global reductions]\label{reductions}
Each of the following alternatives gives an algorithm returning one bound \(H_*\) for \(H\) for all primitive sums above.
\begin{enumerate}[label=\textup{(\roman*)}]
\item An effective estimate \(H\le \alpha W+B\) with \(0\le\alpha<1/\sigma_0\).
\item The two statements \(\hypW\) and \(\hypE\). In particular \(\hypF\) alone suffices.
\item The estimate \(\mathsf{J}_\beta\) with \(\beta<6/\sigma_0\).
\end{enumerate}
In (ii) it suffices to use the initial rational points \(a/c\)
and the families of lifted points specified in Sections~\ref{pencil}--\ref{terminal}. The constants for different degrees need satisfy no common growth condition.
\end{theorem}

\begin{proof}
Part (i) gives \(H\le B/(1-\alpha \sigma_0)\) by \eqref{budget}. For (ii), Theorem~\ref{prefix} reduces to finitely many label triples. Proposition~\ref{terminalprop} gives an effective bound for each such triple. Take the maximum of these bounds and the three early exits in Theorem~\ref{prefix}. Proposition~\ref{implications} proves the assertion about \(\hypF\). Part (iii) follows from Proposition~\ref{jbound}. In all cases
\begin{equation}\label{bases}
 x,y,z\le H_*/\ell,\qquad A,B,C\le\exp(H_*/3).
\end{equation}
This last step bounds the original exponents, including any factors discarded during reduction.
\end{proof}

\subsection{Relation to earlier methods}

Darmon and Granville \cite{dg} use covers and rational points to prove finiteness for fixed hyperbolic signatures. The issue here is the order of the quantifiers. The degrees and fields in a fixed-signature argument can grow with the largest exponent one is trying to bound. Our intermediate covers depend only on labels already bounded. Their three poles have a second use, providing coordinates for a weak radical estimate. We give the construction explicitly, including primes of bad reduction.

The fixed-curve argument uses the idea of using an elliptic double cover branched at four of the
values and a fifth marked value at which that cover is \'etale \cite{bt}. The quartic estimate is closely related to the radical inequality of Elkies \cite{elkies} and its quantitative elaboration \cite{ald}. For comparison, the direct radical and Frey estimates are numerically different presentations of closely related height information. We do not infer logical independence from the number of routes. Sections~\ref{radicals} and~\ref{frey} quantify this overlap.

\begin{lemma}[Two local estimates]\label{different}
If \(M/L\) has relative degree at most \(b\) and is unramified away from rational primes in a finite set \(T\), then
\[
 \delta(M)\le\delta(L)+\sum_{p\in T}\log p+\log(b!).
\]
If \(u,1-u\) are units off \(T\), then \(r_L(u)\le\sum_{p\in T}\log p\).
\end{lemma}
\begin{proof}
For a local extension of ramification index \(e\), the different exponent is at most \(e-1+v_M(e)\) \cite[Ch.~III]{serre}. After normalization the first part costs at most \(\log p\) at a ramified rational prime. The second costs at most \(v_p(b!)\log p\), since \(e\le b\). Sum using the discriminant tower formula. For the second assertion, the sum of residue degrees above \(p\) is at most \([L:\Q]\).
\end{proof}

\section{Two power conditions and three poles}\label{pencil}

The normalized single-cycle covers and good reduction for
\(d\ge4\) belong to the theory developed by Anderson et al.\
\cite[Propositions 2.3, 4.1 and 4.5]{anderson}. We give the
construction here to track the two finite poles, their field of
definition and the cost of using them to bound the exponents. The two weights in this section may be \emph{any} integers at least 3. This permits us to use an auxiliary weight before the corresponding exponent is known.

\begin{theorem}[A rational three-pole cover]\label{rationalcover}
Let \(u,v\ge3\) and \(d=u+v-3\). There is an effectively constructible rational function \(f\in\Q(T)\) of degree \(d\) with the following fibres. Exponents on partitions denote numbers of parts.
\[
\begin{array}{c|c|l}
\text{value}&\text{partition}&\text{specified point}\\ \hline
0&(u,1^{v-3})&0\text{ of order }u\\
1&(v,1^{u-3})&1\text{ of order }v\\
\infty&(d-2,1,1)&\infty\text{ of order }d-2
\end{array}
\]
All other fibres are unramified. The same description holds geometrically after reduction at every \(p>d\). The two finite poles are the roots of
\begin{equation}\label{poly}
 Q(T)=T^2-\frac{2(u-2)}{d-1}T+
              \frac{(u-1)(u-2)}{d(d-1)} .
\end{equation}
\end{theorem}
\begin{proof}
Take homogeneous forms \(A,B\) of degree \(d\) in \(X,Z\) divisible respectively by \(X^u,(X-Z)^v\). Require \(A-B\) to be divisible by \(Z^{d-2}\). There are \(v-2+u-2=d-1\) unknown coefficients and at most \(d-2\) linear equations. Take a nonzero rational solution and clear denominators so that the pair \(A,B\) is primitive integral.

Work either in characteristic zero or after reduction at \(p>d\). The pair remains nonzero. None of \(A,B,A-B\) vanishes identically, since each pair of the three prescribed orders has sum greater than \(d\). The same degree argument excludes proportionality. Let \(r\) be the degree of the common factor of \(A,B\). The map \(f=A/(A-B)\) after cancellation has degree \(d-r\) and is separable. At \(0,1,\infty\) its total ramification contribution is at least
\[
 (u-1)+(v-1)+(d-3)-r=2d-2-r.
\]
Indeed, at each prescribed point one loses at most the multiplicity of the common factor there, even if the whole prescribed zero cancels. Riemann--Hurwitz bounds this by \(2(d-r)-2\). Thus \(r=0\), and equality forces the exact three orders and no other ramification. In particular all three poles are distinct.

Write the finite denominator as a monic quadratic \(Q\). Up to a nonzero constant,
\(f'=T^{u-1}(T-1)^{v-1}/Q^2\).
At each root of \(Q\) the residue of this derivative vanishes. Consequently the polynomial
\[
 T(T-1)Q''-\big((d+1)T-u+1\big)Q'+2dQ
\]
vanishes at both roots and has degree at most one. Comparing coefficients gives \eqref{poly}. Its discriminant is \(-4(u-2)(v-2)/(d(d-1)^2)\).
\end{proof}

\begin{rem}
Within this prescription the degree is minimal. Two ramification contributions \(u-1,v-1\) and a fibre with three distinct poles contribute at least \(u+v-2+d-3\), bounded by \(2d-2\). The argument also explains why three poles are useful. They can be sent to \(0,1,\infty\) while retaining a projective coordinate.
\end{rem}

\subsection{A uniform inequality with two divisibility tests}

For a positive integer \(U\), put
\[
 L_m(U)=\prod_{p:\ m\nmid v_p(U)}p .
\]
In particular \(L_m(U)=1\) if \(U\) is an \(m\)-th power. Assign the three terms to the slots \(U,V,D\) corresponding to \(0,1,\infty\) in a permuted quotient \(t'\) as above. Define
\[
 P_d=\sum_{p\le d}\log p,\qquad
 Z=\log L_u(U)+\log L_v(V)+\log\rad(D).
\]
The convention counts rational primes without multiplicity, once per slot.

\begin{prop}[A point of low degree]\label{smallfield}
There are a field \(L\) of degree at most \(2d\), an element \(w\in L\setminus\{0,1\}\), and a computable \(b_{uv}\) depending only on the two weights such that
\begin{align}
 H&\le d\,h(w)+b_{uv},\label{hw}\\
 \delta(L)&\le P_d+Z+\log((2d)!),\qquad r_L(w)\le P_d+Z .\label{dw}
\end{align}
These assertions are unconditional and require no power conditions on \(U,V,D\).
\end{prop}

\begin{proof}
Let \(\alpha,\beta\) be the finite poles. Choose \(x\) with \(f(x)=t'\) and put \(L=\Q(\alpha,\beta,x)\), \(w=(x-\alpha)/(\beta-\alpha)\). This gives the degree bound. For \(g(T)=f(\alpha+(\beta-\alpha)T)\), the elementary height inequality
\(h(g(w))\le d\,h(w)+h(g)+\log(d+1)\) uses the joint projective coefficient height of a pair of degree-\(d\) forms for \(g\). Hence we may take \(b_{uv}\) to be any effective upper bound for \(h(g)+\log(d+1)+\ell\).

Fix \(p>d\) outside the support counted in \(Z\). The pole field is unramified with distinct reduced poles by Theorem~\ref{rationalcover}. If \(t'\) reduces away from \(0,1,\infty\), its entire fibre is unramified by good reduction. If it reduces to 0 or 1, its contact order is a multiple of \(u\) or \(v\) respectively. Locally, after an unramified extension, the map at the corresponding point has the form \(z\mapsto z^e\) times a unit, with \(e\) equal to 1 or the prescribed weight. Taking a root of the unit is étale because \(p>d\). Since \(e\) divides the contact order, the lift is unramified. This local argument also applies to the later covers after excluding their fixed bad primes.

Finally the reduction cannot lie at a pole since \(p\nmid D\). The affine change defining \(w\) has good reduction, so \(w\) and \(1-w\) are units there. Apply Lemma~\ref{different} with base field \(\Q\).
\end{proof}

\subsection{An exact local accounting}

The two occurrences of \(Z\) in \eqref{dw} need not be added. There is a cancellation at the third slot. Moreover, one can average over all sheets without any irreducibility assumption on the specialized polynomial.

\begin{prop}[Combined discriminant and radical]\label{averaged}
Let \(F=\Q(\alpha,\beta)\), and use the finite étale \(F\)-algebra of the fibre \(f^{-1}(t')\), with factors \(L_j\) and weights \([L_j:F]/d\). Denote the weighted average by a bar. At each \(p>d\) the coefficient of \(\log p\) in \(\overline{\delta(L_j)+r_{L_j}(w_j)}\) is
\[
 \begin{cases}
 (u-\gcd(u,m))/d & p^m\parallel U,\\
 (v-\gcd(v,m))/d & p^m\parallel V,\\
 1 & p\mid D,\\
 0 & p\nmid UVD .
 \end{cases}
\]
In particular the \(D\)-term is exactly one even when \(d-2\) does not divide the contact order.
\end{prop}
\begin{proof}
The pole field is unramified here. Over the maximal unramified local extension, a branch of order \(e\) at contact \(m\) splits into \(\gcd(e,m)\) branches of index \(e/\gcd(e,m)\) by the tame root calculation. The total different contribution on its \(e\) sheets is \(e-\gcd(e,m)\). Summing over the geometric fibre and dividing by \(d\) is exactly the degree-weighted normalized local discriminant, including residue degrees. Above \(U,V\) no point is a pole and there is no radical contribution. Above \(D\) every point reduces to one of the three poles, hence \emph{every} prime above \(p\) enters the radical. The normalized radical contributes \(\gcd(e,m)/d\) on the same sheets. The sum is \(e/d\) and the orders of the three poles sum to \(d\). This proves the formula.
\end{proof}

Average \eqref{hw} and apply \(\hypW\) to the factors with the common constant \(M_{2d}\). Put
\[
\begin{aligned}
 Z^\sharp&=\log\rad(D)+\frac{u-1}{d}\log L_u(U)
                     +\frac{v-1}{d}\log L_v(V),\\
 b^\sharp_{uv}&=b_{uv}+d A_{2d}+d M_{2d}\big(2P_d+\log((2d)!)\big).
\end{aligned}
\]
At \(p\le d\) use Lemma~\ref{different}. The result is
\begin{equation}\label{trunc}
 H\le b^\sharp_{uv}+d M_{2d} Z^\sharp
\le B_{uv}(1+Z),\qquad B_{uv}=b^\sharp_{uv}+d M_{2d}.
\end{equation}
We can round up all constants to integers. When the first two terms have the indicated powers only \(\log\rad(D)\) remains in \(Z\). In particular, the radical coefficient is allowed to be arbitrarily large for each pair of weights. This is the principal difference from the slope requirement in Theorem~\ref{reductions}(i).

\begin{cor}[A single marked power]\label{single}
Let \(D=X^e\) be any slot, and impose no power condition on the other two slots \(U,V\). In degree at most six assume only on the three-pole fibres of weights \(3,3\) that
\[
 h(w)\le A+M_\delta\delta(L)+M_r r_L(w)
\]
with nonnegative effective constants. For \(e\ge6M_r\) one has
\[
 H\le 2b+4M_\delta\log\big(L_3(U)L_3(V)\big),
\quad b=b_{33}+3A+3M_\delta(P_3+\log(6!))+3M_rP_3 .
\]
\end{cor}
\begin{proof}
Here \(d=3\) and all three poles have order one. Outside \(2,3\) the discriminant contribution is exactly two thirds of the cube defects on average, and the entire radical contribution comes from \(D\). Multiply by \(d\) in \eqref{hw} and absorb \(3M_r H/e\). The discriminant slope thus need not satisfy a bound in terms of the marked exponent.
\end{proof}

\subsection{Stopping all three exponents}

\begin{theorem}[Successive cutoffs]\label{prefix}
Assume \(\hypW\). Define
\[
I=\lceil 6M_1\rceil,\qquad
 J=\max\left(I,\max_{3\le u\le I}\lceil 2(u+2)M_{2u}\rceil\right).
\]
For \(d=u+v-3\) put
\[
 K=\max\left(J,\max_{\substack{3\le u\le I\\u\le v\le J}}
               \lceil 2d M_{2d}\rceil\right),\qquad
 B_*=\max_{\substack{3\le u\le I\\3\le v\le J}}B_{uv}.
\]
Every candidate satisfies
\[
H\le 2\max(A_1,B_*)
 \quad\text{or}\quad i<I,\quad j<J,\quad k<K .
\]
All maxima use data determined before the corresponding cutoff.
The rectangular range for \(B_*\) includes \((i,3)\) even when
\(i>3\). We impose no symmetry on \(b_{uv}\).
\end{theorem}
\begin{proof}
Over \(\Q\), \(h(a/c)=H\) and \(r_\Q(a/c)=W\le3H/i\). Thus \(i\ge I\) implies \(H\le2A_1\). Otherwise take \(u=i,v=3\) in \eqref{trunc}, with \(D_i,D_j,D_k\) in that order. Here \(d=i\) and \(d Z^\sharp\le2H/j+iH/k\le(i+2)H/j\). For \(j\ge J\) this leaves at least \(H/2\) on the left. Otherwise set \(u=i,v=j\) and keep the slot order. Now \(Z^\sharp\le H/k\), so \(k\ge K\) gives \(H\le2B_*\). The alternative is exactly the asserted finite range of labels. The auxiliary weight 3 never imposes a cube assumption on the second term.
\end{proof}

The first step can use \emph{any} polynomial weak \abc\ estimate over \(\Q\). After that step the sole demand on moving fields is \eqref{hw}--\eqref{dw} combined with a linear height estimate on the displayed points. For the next two steps the requisite degrees are bounded respectively by \(2I\) and \(2(I+J-3)\). Section~\ref{terminal} handles the remaining bases independently.

\subsection{A bounded-degree alternative}

\begin{cor}[Only degrees at most ten for the moving fields]\label{ten}
Suppose \(H\le2W+B_0\) over \(\Q\), and assume \(\hypW\) at degree bound 10 with any effective slope \(M\ge1\) and additive constant \(A\). Then every candidate satisfies
\[
 H\le\max(903B_0,2B^\sharp)
 \quad\text{or}\quad k\le \max(42,\lceil10M\rceil),
\]
where \(B^\sharp\) is the maximum of \(b^\sharp_{uv}\) with \(u,v\ge3,\ u+v\le8\), using \(M,A\). If \(M=2\), one can take \(k\le42\) in the second alternative. Only \(\hypE\) is required beyond these two inputs.
\end{cor}
\begin{proof}
It suffices to treat \(k>42\). If \(1/i+1/j<1/2\), this sum is at most \(10/21\). Indeed for \(i=3\) one has \(j\ge7\), for \(i=4\) one has \(j\ge5\), and otherwise both are at least 5. Thus
\[
 1-2S\ \ge\ 1-2(10/21+1/43)=1/903 .
\]
In the complementary range \(i+j\le8\). Indeed \(i=3\) forces \(j\le6\), with 6 excluded, and \(i=4\) forces \(j=4\). Apply \eqref{trunc} with \(u=i,v=j\). Then \(d=i+j-3\le5\) and \(H\le B^\sharp+5MH/k\). For \(k\ge10M\) absorb half. For \(M=2\) and \(k\ge43\) the margin is already at least \(33/43\).
\end{proof}

This separates the additive constants from the label cutoff. There is no degree-ten restriction on the terminal fixed fields. The corollary bounds \emph{reduced labels} on the second alternative only.

\begin{cor}[A trade between degree and label range]\label{fourteen}
Under the slope-two estimates through degree 14, let \(B^{\sharp\sharp}\) be the analogous maximum with \(u+v\le10\). Then
\[
 H\le\max(55B_0,15B^{\sharp\sharp})\qquad\text{or}\qquad k\le14 .
\]
\end{cor}
\begin{proof}
Suppose \(k\ge15\). If \(i+j\le10\), then \(d\le7\) and \eqref{trunc} leaves a margin of at least \(1-14/15=1/15\). Otherwise \(1/i+1/j\le14/33\). For \(i=3\), \(j\ge8\) implies \(j\ge11\) by the label rule. For \(i=4\) we have \(j\ge7\), and for \(i\ge5\) the sum is at most \(2/5\). Hence \(1-2S\ge1-2(14/33+1/15)=1/55\).
\end{proof}
The larger field degree may increase the overall height bound. These alternatives optimize different parts of the calculation.

\section{What one fixed curve would supply}\label{quartic}

\begin{prop}[Three forms of the height input]\label{implications}
The estimate \(\hypF\) implies both \(\hypE\) and \(\hypW\). In the opposite direction it suffices to prove, only at \(w=q^4\) on \(\FF\), that
\begin{equation}\label{slopefour}
 h(w)\le \lambda_n r_L(w)+D_n(1+\delta(L)),\qquad 0\le\lambda_n<4/3,
\end{equation}
with effective constants for each degree bound \(n\).
\end{prop}
\begin{proof}
The assertion for \(\hypE\) follows by computing the field discriminant. Given \(w\ne0,1\) in \(L\), adjoin \(q^4=w,r^4=1-w\). The resulting field \(M\) has relative degree at most 16 and is unramified off 2 and the support of \(r_L(w)\). Using the local argument in Lemma~\ref{different} place by place gives
\[
 \delta(M)\le\delta(L)+\ell+r_L(w)+\log(16!).
\]
Here the contribution 1 in the normalized different bound is summed over the exceptional \emph{prime ideals of \(L\)}, with weights \(\log N\mathfrak p/[L:\Q]\). Consequently \(h(w)=4h(q)\) gives \(\hypW\) with
\(M_n=4C_{16n}\) and \(A_n=4C_{16n}(1+\ell+\log(16!))\).

Conversely, on \(\FF(L)\) each finite zero of \(w\), zero of \(1-w\) or common pole has multiplicity divisible by 4. Count the poles once. The three weighted sums of multiplicities are bounded by \(h(w),h(1-w),h(w)\), respectively. Therefore
\begin{equation}\label{quarter}
 r_L(w)\le \frac34 h(w)+\frac{\ell}{4}.
\end{equation}
Substitution in \eqref{slopefour} leaves \(1-3\lambda_n/4>0\), and \(w=0,1\) costs nothing.
\end{proof}

The coefficient \(3/4\) agrees with the ratio of twelve distinct points to degree sixteen in the map \(q^4\) on the smooth projective quartic, as suggested by \cite{elkies,ald}. Here no auxiliary \(\varepsilon\) or curve-dependent error is needed. In particular \(\hypF\), even just in degree at most 16, would imply polynomial weak \abc\ over \(\Q\). This gives a lower bound on the difficulty of the proposed arithmetic input.

\subsection{A change to a hyperelliptic curve}

For a fixed smooth hyperelliptic curve \(C\) of genus at least two over a specified number field, let \(\mathcal L(C)\) denote the analogue of \(\hypF\) for the height of a degree-two coordinate. Fields contain the field of definition. The constants may depend effectively on the curve and the degree bound. We use the analogous notation \(\mathcal E(C)\) for a bound over a specified field as in \(\hypE\). We can make a fixed, effectively specified extension of the
constant field. In any compositum the extra ramification is
supported on the fixed primes of its discriminant, so
Lemma~\ref{different} applies. A degree bound alone would not
give this assertion for varying extensions.

\begin{theorem}[One curve and all hyperelliptic curves]\label{equiv}
The following requirements are equivalent, with effective conversion of constants.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(\hypF\).
\item \(\mathcal L(C_8)\) for the single curve \(C_8\colon Y^2=1-X^8\).
\item \(\mathcal L(C)\) for every fixed hyperelliptic curve of genus at least two, effectively in its equation.
\end{enumerate}
The equivalence also holds with \(\hypE,\mathcal E\) in place of \(\hypF,\mathcal L\).
\end{theorem}
\begin{proof}
We first give a direct correspondence between (a) and (b). On \(\FF\) with \(r\ne0\), put
\[
 X=\frac{\sqrt{1-q^2}}r,\qquad X^4=\frac{1-q^2}{1+q^2},
 \qquad Y=q(1+X^4).
\]
Then \(Y^2=1-X^8\). At an odd prime where \(q\) is integral, \(1-q^2\) and \(1+q^2\) cannot both vanish in the residue field. Their product is \(r^4\). At a pole their valuations are both \(2v(q)\). Thus the required quadratic extension is unramified away from 2. Since \(q^2=(1-X^4)/(1+X^4)\), we have \(h(q)\le 2h(X)+\ell/2\).

Conversely, on \(C_8\) take
\[
 q=\frac{Y}{1+X^4},\qquad
 r=X\sqrt{\frac{2}{1+X^4}} .
\]
Then \(q^4+r^4=1\). The factorization \(Y^2=(1-X^4)(1+X^4)\) gives the same unramifiedness assertion. The inverse height bound is \(h(X)\le h(q)/2+\ell/4\). Points where a formula is undefined project to infinity or roots of unity, of height zero. This proves the first equivalence using Lemma~\ref{different}. In the fixed-field version enumerate the finitely many quadratic extensions unramified away from 2, using the effective Hermite--Minkowski theorem \cite{cohen}.

Clearly (c) includes (b). To obtain (c) from (a), enlarge the fixed field so that all branch points of the degree-two map are rational. Exclude a computable finite set \(S\) of rational primes, including 2, outside which the branch sections are disjoint and the double cover has good reduction. For a point with coordinate \(x\) outside the branch set, every contact of \(x\) with a branch section outside \(S\) is even. This follows from the local equation of a double cover, with a simple branch divisor. Apply Lemma~\ref{five} below to five branch points, available since there are at least six. Its degree, bad primes and height constants depend only on the curve. The branch coordinates themselves are fixed. This proves the linear version. For the fixed-field version again enumerate the finitely many extensions of the bounded degree and ramification given by the lemma.
\end{proof}

\begin{lemma}[Five even contacts]\label{five}
Fix five distinct points \(a_0,b_0,c_0,d_0,f_0\) of \(\PP^1\) over a number field, with pairwise distinct reductions away from a finite rational set \(S\) containing 2. Suppose \(x\) is different from them and has even contact with each outside \(S\) over a field \(K\) containing the constants. There is a point \((q,r)\) on \(\FF\) over an extension \(M/K\) of degree at most 256, unramified outside \(S\), with
\[
 h(x)\le c_1h(q)+c_2
\]
for effective constants depending only on the five points.
\end{lemma}

\begin{proof}
Contact at a nonarchimedean place means the valuation of the determinant of two primitive local coordinate columns. Send \(a_0,b_0,c_0\) to \(\infty,0,1\) by \(s\), and put \(\lambda=s(d_0),\,y_0=s(f_0)\). The transformation has good reduction outside \(S\). On
\(E\colon V^2=U(U-1)(U-\lambda)\)
take \(P,A\) of coordinates \(U(P)=s(x),U(A)=y_0\), and choose
\[
 [2]T=P-A,\qquad q^4=U(T),\qquad r^4=1-U(T).
\]
As \(P\ne A\), the point \(T\) is outside \(E[2]\). The degrees cost at most \(2\cdot2\cdot4\cdot4\cdot4=256\). The first two square roots are unramified outside \(S\) by parity, also at a pole. Halving is étale at every good odd prime.

At any such place where \(U(T)\) or \(1-U(T)\) has nonzero valuation, \(T\) reduces to a point \(B\) of \(E[2]\). It follows that \(P\) reduces to \(A\). In the completed smooth local rings, translation and doubling at odd residue characteristic preserve contacts, and \(U\) is étale at \(A\). Thus
\[
 I(T,B)=I([2]T,O)=I(P,A)=I(x,f_0).
\]
The coordinate \(U\) has order two relative to the relevant branch value at \(B\), including its pole at \(O\). Each nonzero valuation in the two extractions is therefore divisible by 4. This proves the ramification assertion.

Finally \(P=[2]T+A\) is given by a fixed morphism. For explicit effectivity, the duplication formula gives
\[
 U([2]T)=\frac{(U(T)^2-\lambda)^2}{4U(T)(U(T)-1)(U(T)-\lambda)} .
\]
For \(X_0=U([2]T)\), the two addition coordinates satisfy
\[
 (X_0-y_0)^2 Z^2-2\big[(X_0+y_0)(X_0y_0+\lambda)
      -2(1+\lambda)X_0y_0\big]Z+(X_0y_0-\lambda)^2=0.
\]
The middle coefficient at \(X_0=y_0\) is nonzero since \(A\) is not a branch point. The root height is bounded by the coefficient height plus \(\ell\), by the local root bound. These formulas and the fixed inverse \(s^{-1}\) give the claimed estimate since \(h(U(T))=4h(q)\).
\end{proof}

\subsection{Effective inputs and the size of their constants}
\label{vjinputs}
The three-mark corollary to Theorem A of OpenAI's preprint
\cite{vojta} supplies a computable \(C(b,\eta)\) such that
\[
 h(w)\le (1+\eta)\big(r_L(w)+\delta(L)\big)+C(b,\eta)
\]
for \(w\ne0,1\) of degree at most \(b\), for any number field \(L\)
containing \(w\) and any positive rational \(\eta\). Thus it
supplies \(\hypW\), in particular both slope-two comparisons in
Section~\ref{pencil}. With \(\eta=1/5\), \eqref{quarter} gives
\[
 h(q)\le 3\delta(L)+\tfrac34\ell+\tfrac52 C(b,1/5)
\]
for \(q^4+r^4=1\) over fields of degree at most \(b\)
(the omitted \(q^4=0,1\) have height zero), proving
\(\hypF\) and \(\hypE\) from that input. Theorem~\ref{equiv}
therefore has an effective application. This use of \cite{vojta}
does not give the specific numerical constants of
Sections~\ref{plane} and~\ref{fields}. It is separate from the
formal argument for Theorem~\ref{main}.

\subsection{Two curves of genus two suffice}\label{twofixed}

How little of the height inequality on curves would suffice?
We give an alternative using only two fixed curves, with no
marked points. In particular there is no radical term in the
required inequalities. Put
\[
 C_m\colon Y^2=1-4X^m,\qquad m=5,6,9,
\]
taking smooth projective models. In the following proposition
an effective finite set is given by equations over \(\Q\).
Write \(F=\Q(P)\) for the field of a point \(P=(X,Y)\).

\begin{prop}[Fixed curves and bounded point degrees]\label{twoexception}
Either of the following inputs suffices for a computable upper bound
on all solutions of \eqref{sum}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On each of \(C_5,C_6\), for \([F:\Q]\le m\) outside an
effective finite set \(Z_m\), one has
\[
                \tfrac{63}{64}h(X)\le\delta(F)-2.
\]
\item On \(C_9\), for \([F:\Q]\le9\) outside an effective
finite set \(Z_9\), one has
\[
                 \tfrac{89}{30}h(X)\le\delta(F).
\]
\end{enumerate}
Both inputs follow from Theorem A of \cite{vojta}.
A complete fibre here means all \(2m\) geometric points over
a value of \(X^m\) different from \(0,1/4,\infty\).
In (i) every candidate gives a complete exceptional fibre on
one of the two curves. In (ii) every candidate with \(c\ge2^{30}\)
gives three such fibres on a single curve.
\end{prop}

\begin{proof}
On a hyperelliptic curve \(C_m\) of genus \(g=\lfloor(m-1)/2\rfloor\),
the differentials \(X^j\,dX/Y\), \(0\le j<g\), generate the
canonical bundle. Indeed, \(dX/Y\) has neither zeros nor poles
on the affine curve, and its zero divisor at infinity is
\((g-1)(X)_\infty\). This follows on setting \(z=1/X\) and
\(w=Yz^{g+1}\). The associated height is exactly \((g-1)h(X)\).
Use \(X^*\mathcal O(1)\) as the big line bundle, with height \(h(X)\).
Theorem A of \cite{vojta} over \(\Q\) with empty boundary permits
any prescribed integer additive constant in positive dimension.
Take tolerance \(1/64\) and constant \(-2\) for (i), or tolerance
\(1/30\) and constant zero for (ii). The proper closed subsets
are finite, and we can add the points at infinity.

\smallskip
\noindent\emph{The discriminant of a fibre.}
For \(X^m=z_0\in\Q^\times\) we use the bound
\begin{equation}\label{radicalextension}
 \delta(\Q(X))\le \log m+
 \sum_p\left(1-\frac{\gcd(m,v_p(z_0))}{m}\right)\log p.
\end{equation}
Here \(\gcd(m,0)=m\). To check wild primes as well, work in
each local field generated by \(X\), normalizing \(v_p(p)=1\).
Write \(b=v_p(z_0)\), \(d=\gcd(m,b)\), \(a'=b/d\) and \(n=m/d\).
The unit \(U=X^n/p^{a'}\) satisfies \(U^d=z_0/p^b\).
The different of the extension generated by \(U\) has valuation
at most \(v_p(d)\). Indeed, the different divides the ideal
generated by the derivative of any monic integral separable
polynomial annihilating the generator \cite[Ch.~III]{serre}.
Choose \(r,s\) with \(ra'+sn=1\) and put \(V=p^sX^r\).
Then \(V^n=pU^r\), \(X=V^{a'}U^s\), and \(v_p(V)=1/n\).
The same argument over the intermediate field bounds the
relative different by \(v_p(n)+(n-1)/n\) in this normalization.
Transitivity and averaging with the local degree weights give
\eqref{radicalextension}.

\smallskip
\noindent\emph{Assigning the three powers.}
Take a signed ratio \(t=u/v\), \(v>0\), such that
\((|u|,|v-u|,v)\) is a permutation of \((a,b,c)\). Set
\(z_0=t(1-t)\) and \(Y=1-2t\). Each of the \(m\) choices
of \(X\) gives a point of degree at most \(m\), with
\(F=\Q(X)\). The equality \(t=1/2\) is impossible since
two entries would agree and exceed one, contrary to coprimality.
Since \(u(v-u)\) is prime to \(v\),
\begin{equation}\label{fiberheight}
 mh(X)=\log\max\{|u(v-u)|,v^2\}\ge 2(H-\ell).
\end{equation}
If \(v<c/2\), both other terms have size at least \(c/2\).
Otherwise the denominator suffices.

For (i), when \(i=3\), put the cube in the denominator and take
\(m=6\). Its prime divisors have orders in \(z_0\) divisible by
six. Thus \eqref{radicalextension} and Lemma~\ref{strong} give
\[
 \delta(F)\le\log6+\tfrac56(1/j+1/k)H\le\log6+\tfrac27H.
\]
On the other hand \((63/64)h(X)\ge(21/64)(H-\ell)\).
The difference \(\delta(F)-(63/64)h(X)\) is less than two, since
\(21/64>2/7\), \(H\ge\ell\) and \(\log6+(2/7)\ell<2\).

When \(i\ge4\) take \(m=5\) and any permutation. Omit every
label 5 from the sum of reciprocals used in \eqref{radicalextension}.
Two labels 4 are excluded by the classical argument in the proof
of Theorem~\ref{f8}, which uses no model estimate. Thus if a 5
occurs, the remaining sum is at most \(1/4+1/7\). Without a 5
it is at most \(1/4+1/7+1/11=149/308\). Indeed if all labels
are at least 7 the assertion is immediate, and two seventh powers
with a fourth power would give a sum of two signed seventh powers
equal to a square, excluded by \cite{dm,bcdt}. Consequently
\[
 \delta(F)\le\log5+\tfrac45\cdot\tfrac{149}{308}H,\qquad
 \tfrac{63}{64}h(X)\ge\tfrac{63}{160}(H-\ell).
\]
The second slope is strictly greater and
\(\log5+(63/160)\ell<2\). In both cases every point constructed
lies in \(Z_m\). Replacing \(t\) by \(1-t\) gives the other
sign of \(Y\).

For (ii), use all permutations. A cube in any slot gives
valuations in \(z_0\) divisible by three, including at the
denominator. In \eqref{radicalextension} its primes therefore have
weight at most \(2/3\) instead of \(8/9\). If \(i=3\), the cost of the chosen cube is at most \(2H/9\) and the other two slots together
cost at most \((8/9)(12/35)H\). If \(i\ge4\), the classical
exclusions in the proof of Theorem~\ref{f8} give
\(S\le83/140\). Both estimates give
\[
 \delta(F)\le2\log3+\tfrac{166}{315}H .
\]
By \eqref{fiberheight} the difference between the left and right
sides of the required inequality is at least
\[
 \left(\tfrac{89}{135}-\tfrac{166}{315}\right)H
 -\tfrac{89}{135}\ell-2\log3
 =\tfrac{25}{189}H-\tfrac{89}{135}\ell-2\log3 .
\]
Since \(3^5<2^8\), this is positive for \(H\ge30\ell\).
The possible values \(ab/c^2\), \(-ac/b^2\) and \(-bc/a^2\)
of \(z_0\) are distinct since \(a\ne b\). For each value
all \(2m\) points over it belong to \(Z_m\).

\smallskip
\noindent\emph{Extracting an integer bound.}
Choose an integral polynomial vanishing on the affine part of
\(Z_m\), nonzero in the coordinate ring of the curve. Reducing
modulo the equation and grouping exponents modulo \(m\) gives
the unique expression
\[
     \sum_{j=0}^{m-1} X^j\bigl(A_j(X^m)+YB_j(X^m)\bigr).
\]
Take the primitive gcd of the nonzero \(A_j,B_j\) over \(\Q\)
and remove all factors \(Z-1\), obtaining \(G_m(Z)\in\Z[Z]\).
For a complete exceptional fibre both signs of the nonzero \(Y\)
occur. A polynomial of degree less than \(m\) vanishing on the
\(m\) distinct roots of \(X^m=z_0\) is zero. Thus \(G_m(z_0)=0\),
since none of the values above equals 1. We give the resulting
bound explicitly in the next paragraph.
\end{proof}

\begin{cor}[An integer test and the Frey invariant]\label{freynorm}
Put \(\kappa=a^2+ab+b^2\), and let \(G_m\) be as above. Under (i),
\[
 \begin{cases}
 \kappa\mid G_6(1),&i=3,\\
 \kappa^3\mid G_5(1),&i\ge4.
 \end{cases}
\]
Under (ii), \(\kappa^3\mid G_9(1)\) if \(c\ge2^{30}\). Each of
these divisibilities holds simultaneously for the product over
distinct unordered triples of power values in the indicated set.
In particular (i) gives
\[
 c\le\frac2{\sqrt3}\max\{|G_6(1)|^{1/2},|G_5(1)|^{1/6}\},
\]
and (ii) gives \(c<2^{30}\) or \(c\le(2/\sqrt3)|G_9(1)|^{1/6}\).
\end{cor}
\begin{proof}
The primitive linear factors of the three possible rational roots are
\(c^2Z-ab,\ b^2Z+ac,\ a^2Z+bc\). Each has value \(\kappa\)
at 1. Distinct triples cannot share a root, since \(z_0\) determines
\(t\) up to \(1-t\) and hence determines the primitive triple.
Gauss's lemma proves the product assertion, applied first to any
finite collection. Now \(\kappa\ge3c^2/4\) and \(G_m(1)\ne0\).

There is a direct link to the curve of Section~\ref{frey}.
Multiplying the three linear factors and dividing by \((abc)^2\)
gives
\[
           (Z-1)^3+\frac{j_E}{256}Z^2,
       \qquad j_E=256\kappa^3/(abc)^2.
\]
Thus in the two cases with all three fibres, the remainder of
\(G_m(Z)\) modulo \((Z-1)^3+JZ^2\) has all its coefficients
vanishing at the same rational value \(J=j_E/256\). These
polynomials in \(J\) are not all identically zero since \(G_m(1)\ne0\).
\end{proof}

For (ii) one could instead prescribe \(-3\) in place of zero,
as \(3-2\log 3-(89/135)\ell>0\). The resulting polynomial,
which can differ from \(G_9\), would then need to account for
all heights.

The reduction only requires the indicated fixed-curve inequalities,
which could also be approached directly. The proof-search algorithm
of \cite{vojta} gives no practical estimate here for the size of the
exceptional equations. Prescribing a negative constant may change the
exceptional set. We have not computed any \(G_m\). In particular,
the small cutoff in (ii) applies only outside the specified fibres
and is not a global numerical bound on \(c\).

\begin{cor}[A joint test over finite fields]\label{jointfibres}
Assume both inputs of Proposition~\ref{twoexception}.
For each \(m=5,6,9\), take one or more integral equations as in
the proof of Proposition~\ref{twoexception}. For every nonzero
coefficient polynomial \(A_j,B_j\) in that proof, homogenize
to its own degree over \(\Z\), then reduce modulo \(p\).
For \(m=5,6\) let \(d_{m,p}\) be the degree of the homogeneous
gcd over \(\mathbf F_p\) of all the nonzero reductions from
the two curves \(C_m,C_9\), with value \(+\infty\) for an
empty list. Let \(N_3,N_{\ge4}\) count distinct unordered
primitive triples of power values with \(c\ge 2^{30}\) admitting
the respective choices \(i=3\) and \(i\ge4\). Then for any
primes \(p,q\),
\[
                  N_3\le d_{6,p},\qquad
               3N_{\ge4}\le d_{5,q}.
\]
In particular \(d_{6,p}=0\) and \(d_{5,q}<3\) together would
exclude every solution above or at that cutoff.
\end{cor}
\begin{proof}
For \(i=3\), the parameter obtained with the chosen cube in
the denominator occurs for both \(C_6\) and \(C_9\). For \(i\ge4\)
all three parameters occur for both \(C_5\) and \(C_9\).
In each comparison take any finite collection of distinct triples
and the product of the corresponding primitive linear factors
from Corollary~\ref{freynorm}, homogenized in two variables.
It divides every coefficient form in that comparison over \(\Z\)
by Gauss's lemma. Its reduction remains nonzero of the same
homogeneous degree at every prime, even when roots coincide or
move to infinity. The product still divides each surviving reduction.
This proves the inequalities.
\end{proof}

Before homogenizing, one may strip factors \(Z,4Z-1,Z-1\)
over \(\Q\) and take primitive parts, since none of these factors
vanishes at a parameter under consideration. Extra fibres in a
chosen exceptional set can prevent the test from succeeding.
In fact the degree over \(\Q\) is a lower bound at every prime
and is attained outside a finite set. To see this, divide the
forms by their primitive common factor. On each affine chart
the remaining forms generate the unit ideal over \(\Q\).
Clearing denominators in the two identities gives two nonzero
integers. At primes dividing neither, the remaining forms have
no common projective zero. Thus passing to a finite field can
simplify verification but cannot remove a genuine common factor.

This test requires no coefficient bound for the equations.
It does require equations certified to contain the exceptional
sets in characteristic zero, or certified reductions of such
equations. Equations valid only for points of a curve over
\(\mathbf F_p\) would not suffice. No such degree test has been
run here.

\section{After the labels have stopped}\label{terminal}

When the last label is small, the preceding inequality need not
absorb the radical contribution of that slot. Finiteness for the
remaining fixed hyperbolic signatures follows from \cite{dg}.
To make the point-height reduction effective we change the cover,
using all three labels. The equal-index and four-leaf constructions
follow the method of Poonen \cite[Sections 3.1--3.3]{poonen}.
Compare also his Remark 4.1 on distinct prime orders. We include
the branch and field calculations needed for the present estimates.

\begin{prop}[Effective terminal step]\label{terminalprop}
Given a triple of labels in \(\{4\}\cup\{\text{odd primes}\}\), other than a diagonal triple, one can compute a finite list of number fields and constants \(a_1,a_2\) such that every solution gives a point on \(\FF\) over a listed field with
\(H\le a_1 h(q)+a_2\), or already has explicitly bounded \(H\).
Consequently \(\hypE\) suffices for this step.
\end{prop}

\begin{proof}
We construct a cover of the line, branched only at the three slots, each ramification index dividing its assigned label. Its source is hyperelliptic of genus at least two, or the quartic itself. Reorder the slots as needed. A useful last operation on a rational line with four distinct points \(a_1',a_2',a_3',a_4'\) is to take
\begin{equation}\label{fourleaves}
 W_0^e=\frac{(z-a_1')(z-a_2')}{(z-a_3')(z-a_4')}\qquad(e\ge3)
\end{equation}
in a coordinate where all four points are finite. This connected cyclic cover has genus \(e-1\) by Riemann--Hurwitz and a degree-two map to the \(W_0\)-line. We use it at four points of index one over the same slot of label \(e\).

\smallskip
\noindent\textbf{Two equal labels.}
Place the equal weights \(p,p\) at \(0,\infty\), and write \(s\) for the other label. First use \(t=z^p\). If \(p\ge4\), apply \eqref{fourleaves} to four roots of unity above 1 with \(e=s\). If \(p=3\), send the three roots to \(0,1,\infty\) by a coordinate \(T\). For odd \(s\ge5\) take
\(W_0^s=T(1-T)\), equivalently \((2T-1)^2=1-4W_0^s\), of genus \((s-1)/2\). For \(s=4\) use \(q^4=T,\ r^4=1-T\), directly on \(\FF\). All added indices divide \(s\).

\smallskip
\noindent\textbf{Three distinct odd labels.}
Write \(p<q_0<k\), and use a connected plane bipartite graph with black, white and face labels \(p,q_0,k\), respectively. Vertex degrees and face half-perimeters are the three sets of indices of its map to the line \cite{dessins}. Write
\[
 k=q_0+L(p+q_0-2)+\rho,\qquad
 0\le\rho\le p+q_0-4,\qquad 2\mid\rho .
\]
Start with a chain of \(L+1\) white and \(L\) alternating black vertices, both ends white. Attach leaves to bring the original black and white vertices to degrees \(p,q_0\). This tree has \(q_0+L(p+q_0-2)\) edges. Put
\[
 h_0=\lceil\rho/(p-1)\rceil,\qquad
 j_0=(h_0(p-1)-\rho)/2,\qquad 0\le j_0\le(p-3)/2.
\]
At an end white vertex promote \(h_0\) black leaves to degree \(p\) by adding white leaves. If \(j_0>0\), draw \(j_0\) further parallel edges along one promoted edge. Delete \(j_0\) leaves at each of its endpoints, keeping their degrees. This cuts off \(j_0\) faces of half-perimeter one. The large face gains \(h_0(p-1)-2j_0=\rho\), as required.

Here are the leaf counts. The end vertex starts with at least \(q_0-1\) leaves. At \(q_0=p+2\) the upper bound
\(\lceil(p+q_0-4)/(p-1)\rceil+(p-3)/2\) for \(h_0+j_0\) is at most \(q_0-1\), and it grows by at most one per unit increase in \(q_0\). The promoted vertex has enough white leaves. The count of black leaves left is
\(q_0+L(q_0-2)-h_0-j_0\).
For \(p\ge5\) it is at least \((p+3)/2\) by the same bound. For \(p=3\) it is at least \((q_0+1)/2\). If this leaves fewer than four, necessarily \(q_0=5,L=0,h_0=2,j_0=0\) and there are four white leaves. Thus four leaves of one colour are always available. Use \eqref{fourleaves} with the corresponding label.

\smallskip
\noindent\textbf{One 4 and two distinct odd labels.}
Take black label 4, white label \(q_0\) and face label \(k>q_0\). Write \(k=q_0+Lq_0+\rho\), \(0\le\rho<q_0\). Form the same chain with black degree two and white degree \(q_0\). Promote \(\rho\) black leaves at an end by adding one white leaf to each. The tree now has \(k\) edges and \(B=q_0+L(q_0-1)\) black vertices, all of index one or two.

If \(B\ge5\), take a double cover of the line branched at two black vertices. Its source is rational. The remaining black vertices have at least six distinct preimages. Branch a second double cover at six of them. If \(B<5\), then \(q_0=3,L=0\) and \(\rho\ge2\). Instead first take a cyclic triple cover branched at two new white leaves. It is rational and there are at least nine black preimages. Branch a double cover at six of them. In both constructions the last curve has genus two. At black points the accumulated indices divide 4, and at white points they divide \(q_0\).

\smallskip
\noindent\textbf{Effectivity and specialization.}
The plane graphs give genus-zero three-point maps over algebraic numbers by the Riemann existence theorem and the algebraicity of three-point covers \cite{dessins}. A terminating construction enumerates algebraic coefficients and checks the degree and three geometric partitions by polynomial arithmetic. Only the partitions and numbers of available points are used. Enlarge the fixed field to split the chosen fibres and write the displayed radical covers. All field extensions and coefficients in this construction depend on the labels alone.

Remove a computable finite set of rational primes so the covers extend with disjoint branch sections and the stated tame indices. Concretely one can exclude primes dividing the degrees, denominators, resultants separating the marked points, leading coefficients in local factorizations and discriminants of the fixed fields. For the cyclic layers the same tests are applied to their branch divisors. The original quotient meets each slot with order divisible by its label. The local argument of Proposition~\ref{smallfield} therefore gives a point over an extension of bounded degree, unramified outside the excluded set. Equivalently, the permutation of inertia at a slot raised to the contact order is trivial.

Lemma~\ref{different} now bounds the absolute discriminant. Effective Hermite--Minkowski gives a finite list of possible fields, including their relevant embeddings. Theorem~\ref{equiv} and Lemma~\ref{five} transfer the hyperelliptic points to the quartic over another such list. Finally the original parameter is a fixed rational function on the constructed curve. Its height is bounded effectively above by an affine function of the degree-two coordinate height. For instance, eliminate the second coordinate to get a primitive polynomial relation between the parameter and the coordinate, then apply the polynomial root bound to its specialization. The finitely many exceptional fibres can be computed by normalization or direct substitution. This proves the assertion including the stated small-height alternative.
\end{proof}

\begin{cor}[A discriminant bound with defects]\label{defects}
Assume \(\hypF\). For every non-diagonal label triple \(\sigma=(u_1,u_2,u_3)\) as in Proposition~\ref{terminalprop}, one can effectively compute \(C_\sigma\) such that for \emph{arbitrary} coprime positive sums with slots \(U_1,U_2,U_3\),
\[
 H\le C_\sigma\left(1+\sum_{\nu=1}^3\log L_{u_\nu}(U_\nu)\right).
\]
\end{cor}
\begin{proof}
Add the indicated primes to the fixed exceptional set in the proof above. The degrees are unchanged. Apply Lemma~\ref{different} and the linear version of Theorem~\ref{equiv} in place of field enumeration. The branch-point exceptions have fixed height.
\end{proof}

This corollary gives a second way to run the cutoffs, using the templates \((i,4,4)\) and \((i,j,4)\) whenever non-diagonal. A diagonal template of 4's is handled directly by adjoining fourth roots of \(a/c,b/c\), ignoring primes of contact order divisible by 4. The three-pole method has the advantage that its intermediate degrees and bad primes are explicit and it allows \(\hypW\) in place of a full moving-field quartic estimate.

\section{Varying curves with rational points}\label{plane}

There is another way to keep field dependence under control. We let
the curve vary and insist that the point be rational. We describe
the arithmetic of the three cutoffs first, then construct a rational
model for the labels that remain. In Sections~\ref{plane}--\ref{models}
we return to \(H=\log c\) throughout.

\begin{hyp}[Rational plane estimate \(\plane\)]\label{plhyp}
Let \(G\in\Q[X,Y]\) be absolutely irreducible of total degree at
most \(d\), of geometric genus at least two, with each coefficient
of absolute logarithmic height at most \(B\). For any rational
affine point suppose each coordinate has height at most
\[
 A_d(1+B)+B_d,\qquad
 A_d=(15d)^{2\cdot10^9},\qquad B_d=(15d)^{4\cdot10^{16}}.
\]
\end{hyp}
This is the rational case of the proposed plane estimate in \cite{alp}.
It applies to singular plane models through the genus of their
normalizations. Theorem~\ref{twist} supplies a linear inequality on a
restricted class, with a different constant term.

\subsection{Three successive cutoffs over the rationals}
Write the signed equation as \(\pm X^i\pm Y^j\pm Z^k=0\), where
\(X,Y,Z>1\) and \(i\le j\le k\) are the reduced labels. Every pair
of terms has maximum at least \(c/2\). In particular each height
comparison below applies with either sign of the largest term.

\begin{prop}\label{pexits}
Set
\[
 a_0=11\,814\,000\,010,\quad b_0=1182\cdot10^{16},\quad
 c_0=25\cdot10^{27}.
\]
Under \(\plane\), either \(\log_2 H<2^{121}\) or
\(\log_2 i<a_0,\ \log_2 j<b_0,\ \log_2 k<c_0\).
\end{prop}
\begin{proof}
Read the cutoffs in order and stop at the first failure of a strict
inequality.

\smallskip\noindent\emph{First label.}
Divide each exponent by four with remainder. The fourth powers give
a rational point on a smooth diagonal quartic with coefficient
heights at most \(3H/i\). Dehomogenize using a coordinate other than
the one belonging to \(c\). Coprimality gives a coordinate of height
at least \((1-3/i)H/4\). Thus \(i\ge2(3+12A_4)\) gives
\(H\le8(A_4+B_4)\). In particular \(i\ge2^{a_0}\) suffices.
The same construction with projective height gives an unconditional
first cutoff by Theorem~\ref{twist}, with \(A_4\) replaced by \(250000\)
and \(B_4\) by \(L_{2^{106}}/24\). It gives no control of the next
curve in general.

\smallskip\noindent\emph{Second label.}
If \(i=3,4\), take \(s=j\bmod4,\ r=k\bmod(4i)\). Put
\(u=X/Z^{(k-r)/i}\), \(v=Y^{(j-s)/4}/Z^{(k-r)/4}\). Then
\(\pm u^i\pm Y^s v^4\pm Z^r=0\). A simple zero gives geometric
irreducibility by Eisenstein. The genus is
\((3i-2-\gcd(i,4))/2\ge2\). We have
\(4h(v)\ge H-\ell-4iH/j\) and \(B\le4iH/j\).
For \(j\ge8i(1+4A_4)\) this gives \(H\le8(A_4+B_4)+2\ell\).

For an odd prime \(i\ge5\), set
\[
 v=\floor{\sqrt i},\quad u=\floor{i/v},\quad w=i-uv,\quad
 s=j\bmod i,\qquad t=k\bmod i .
\]
Here \(1\le w<v\) and \(u\le v+2\). The two rational \(i\)-th powers
\(L=X^i/Z^{k-t}\), \(M=Y^{j-s}/Z^{k-t}\) give rational coordinates
\(p=(L^v/M)^{1/i}\) and \(q=(L^wM^u)^{1/i}\). Inverting the
monomials gives \(L=p^u q,\ M=p^{-w}q^v\). Hence
\[
 \pm p^{u+w}q\pm Y^s q^v\pm Z^t p^w=0 .
\]
On the torus this is the cover \(p^i=L^v/M\), with \(M\) a linear
polynomial in \(L\) having nonzero slope and intercept. A simple
pole gives degree \(i\) even over the algebraic closure. The three
orders \(v,-1,1-v\) are prime to \(i\), so the genus is \((i-1)/2\).
There is no coordinate factor. This reduces the degree to at most
\(2\sqrt i+2\), while \(H-\ell-iH/k\le h(L)\le uh(p)+h(q)\).
Take \(d=2^{a_0/2+2}\). Since \(B\le iH/j\), the result is
\[
 \left(1-\frac{i(1+(u+1)A_d)}{j}\right)H
 \le (u+1)(A_d+B_d)+\ell.
\]
The coefficient is at least \(1/2\) for \(j\ge2^{b_0}\), since
\(2+2a_0+2\cdot10^9(a_0/2+6)<b_0\).
The determinant of the monomial substitution is \(i\).
A triangle of this normalized area contained in the standard
degree-\(d\) triangle needs \(d^2\ge i\), which explains the scale
achieved by this substitution.

\smallskip\noindent\emph{Third label.}
Let \(m,n\) be the two smaller labels in either order. Write
\(k=lq+r\) with \(l=\lcm(m,n)\) and \(0\le r<l\). Divide the
corresponding bases by \(Z^{lq/m}, Z^{lq/n}\) to obtain \(u,v\)
on \(v^n=\pm u^m\pm Z^r\). Its genus is
\((mn-m-n-\gcd(m,n)+2)/2\) by Riemann--Hurwitz, and a simple
zero gives irreducibility. If the genus is at least two, an estimate
\(h(u)\le A(1+rH/k)+B'\) gives
\begin{equation}\label{binomial}
 (1-r(1+mA)/k)H\le m(A+B')+\ell.
\end{equation}
Indeed \(mh(u)\ge H-\ell-rH/k\). For \(m=i,n=j\) we use
\(A_j,B_j\). If \(k\ge2j^3 A_j\), then
\(r(1+iA_j)\le j^3 A_j\), since \(r<ij\) and \(A_j\ge j\).

The exceptional pair \(i=j=3\) admits another model. Absorb signs
in \(X,Y\) so \(X^3+Y^3=Z^k\). Put \(U=X+Y\) and
\(Q=X^2-XY+Y^2\). The gcd of \(U,Q\) divides three. If \(3\mid U\)
then \(v_3(Q)=1\), hence \(U=3^{k-1}u_0^k,\ Q=3v_0^k\).
Otherwise both are \(k\)-th powers. Consequently
\[
 w=Q/U^2=\alpha\beta^k,\quad
 \alpha\in\{1,27\},\qquad H\le\tfrac32 h(w)+4\ell,\qquad
 h(w)\le\tfrac23H+\log4 .
\]
For the height inequalities use \(\gcd(Q,U^2)\le3\),
\(3\max(X^2,Y^2)/4\le Q\le3\max(X^2,Y^2)\), and
\(c\le 2\max(|X|,|Y|)^3\). For \(k=5q+r\), \(0\le r<5\),
\[
 3((X-Y)/U)^2=4\alpha\beta^r(\beta^q)^5-1.
\]
This genus-two curve has coefficient heights at most
\(\log108+4h(\beta)\). Using \(kh(\beta)\le h(w)+\log27\)
and \(h(w)\le\log27+4h(\beta)+5h(\beta^q)\), an estimate
\(h(\beta^q)\le A(1+\log108+4h(\beta))+B'\) gives
\begin{equation}\label{cubic}
 H<(23A+5)H/k+90A+8B'+15\qquad(k\ge5,\ A\ge1).
\end{equation}
Use \(A_5,B_5\) here. The last cutoff dominates \(100A_5\) and
\(2j^3 A_j\), since \(1+3b_0+2\cdot10^9(b_0+4)<c_0\).
In all three exits the upper bound for \(\log_2 H\) is less than
\(10+2b_0+4\cdot10^{16}(b_0+4)<2^{121}\).
\end{proof}

\subsection{An equation retaining a specified parameter}
We give details of the model estimate used both here and in
Section~\ref{fields}. The size of the coefficients must be controlled
on the particular twist carrying the point.

\begin{lemma}[Differentials on a three-point cover]\label{modellemma}
Let \(t:X\to\PP^1\) have degree \(d\) and branch values in
\(\{0,1,\infty\}\) over a number field \(K\) of degree \(n\), with
\(X\) smooth, projective, geometrically connected of genus \(g\ge2\).
Let \(s\) be the sum of \(\log p\) over a set of rational primes
outside which the Jacobian has good reduction. There is a geometrically
irreducible monic equation in \(t,y\) of total degree \(d\), with
\(K(X)=K(t,y)\) and individual coefficient heights at most
\begin{equation}\label{modelheight}
 B_*=10^4 d^4(1+\delta(K)+s).
\end{equation}
At every \(K\)-point with \(t\) finite the coordinate \(y\) is finite.
\end{lemma}
\begin{proof}
Riemann--Hurwitz gives \(2g-2\le d-3\). Put \(J=\operatorname{Jac}(X)\),
\(L=K(J[20])\), \(m=[L:K]\le20^{4g^2}\). By the torsion criterion
for semistability \cite[Theorem 3.5]{sz} and the stable reduction
criterion \cite[Theorem 2.4]{dmstable}, \(X\) is semistable over
\(L\). Use 4-torsion away from 2 and 5-torsion at 2. The extension
is Galois and unramified outside the indicated primes and \(2,5\).
The normalized relative different costs at most \(s+\log10+\log m\)
by the local bound in Lemma~\ref{different}, since now \(e\mid m\).

Let \(\Lambda\) be the lattice of regular differentials on the stable
model over \(L\), using the relative dualizing sheaf and the norm
\(\|\omega\|^2=(\sqrt{-1}/2)\int\omega\wedge\bar\omega\).
The normalized Arakelov degree of its determinant is at least
\(-g\log(2\pi)\) by \cite[Section 2.3 and Theorem 1.1.1]{jav}.
The lattice is unchanged on resolving semistable nodes, as is seen
from the generator \(dx/x=-dy/y\) at \(xy=\pi^a\). It commutes with
extension of the base by stability and cohomology and base change.
Set \(E=\Lambda^{\mathrm{Gal}(L/K)}\). Locally,
\(\mathfrak D_{L/K}\Lambda\subset E\otimes\mathcal O_L\subset\Lambda\).
Indeed, expand any section in a differential basis over \(K\) and
use the trace-dual basis formula
\(x=\sum b_i^*\operatorname{Tr}_{L/K}(b_i x)\) for an integral local
basis \(b_i\) and its dual \(b_i^*\). The traces of the sections are
in \(E\). Taking determinants gives
\[
 \widehat{\deg}(\det E)/n
 \ge-g(\log(2\pi)+s+\log10+12g^2).
\]

For \(0\ne\omega\in E\) put \(y_\omega=t(t-1)\omega/dt\).
It has no poles over the finite line and poles bounded by \(t^*(\infty)\)
over infinity, by computing the orders of \(dt\). In the norm
\(\operatorname{Norm}(Y-y_\omega)=Y^d+\sum f_j(t)Y^{d-j}\),
we therefore have \(\deg f_j\le j\).
Writing \(M=d!\), at all finite and infinite places respectively,
\begin{equation}\label{normcontrol}
 M^j[t^a]f_j\in\mathcal O_K,\qquad
 |[t^a]f_j|_\sigma\le \binom{d}{j}(12\|\omega\|_\sigma)^j .
\end{equation}
Here is the local justification. To test the Gauss valuation, extend
the ground field once more so that the normalization over the line
has semistable desingularization \cite[Theorem 4.3.2]{jav}.
At the generic points of the vertical components the ramification
index over the base is one. The stable differential is integral
there. At a smooth centre this is regular pullback, and at a nodal
centre write \(x=\pi^r u\) with \(u\) a unit and use \(dx/x=du/u\).
Relative duality for the finite map places \(\omega/dt\) in the
inverse different at the Gauss valuation. Its different exponent
is at most \(v(p^{\floor{\log_p d}})\) by
\cite[Proposition 4.1.3]{jav}, which gives the asserted denominator.
At infinity use the unramified sheets over the disc of radius \(1/2\)
at any \(z\) of modulus two. The area mean value inequality bounds
\(|\omega/dt|\) there at the centre by \(2\|\omega\|/\sqrt\pi\).
Cauchy's coefficient estimate gives the other assertion.

Apply the product formula to a nonzero coefficient of \(f_d\).
It gives \(\max_\sigma\|\omega\|_\sigma\ge1/(12M)\). On the product
of the unit balls, let \(\lambda_r\) be the \(r\)-th successive minimum
of \(E\), \(r=(g-1)n+1\). The covolume is
\(2^{-gr_2}|\Delta_K|^{g/2}\exp(-\widehat{\deg}\det E)\), with \(r_2\)
the number of complex places. Each real or complex ball contains the
coordinate cube of side \(2/\sqrt{2g}\). Minkowski's second theorem
and the lower bound for the first \(r-1\) minima give
\begin{equation}\label{shortdiff}
 \log\lambda_r\le g\left(\delta(K)/2+\log(2\pi)+s+\log10+
 12g^2+\tfrac12\log(2g)+\log(12M)\right).
\end{equation}
Indeed there are \(n\) minima left, each at least \(\lambda_r\).
The first \(r\) independent vectors contain a \(K\)-basis since a
proper subspace has rational dimension at most \((g-1)n\).

The resulting functions together with \(t\) generate the geometric
function field. Otherwise all the differentials descend to a proper
quotient curve. Poles persist on pullback in characteristic zero,
so the descended differentials are regular, contradicting
Riemann--Hurwitz. The \(d\) geometric sheets can thus be separated
by one combination with coefficients in \(\{0,\ldots,d^2\}\), since
fewer than \(d^2\) proper hyperplanes cannot cover that grid.
It has norm at most \(gd^2\lambda_r\) at each embedding. By
\eqref{normcontrol} the coefficient heights are at most
\(d\log M+d\log2+d\log^+(12gd^2\lambda_r)\le B_*\).
This also proves the assertion at finite points.
\end{proof}
\subsection{Descent with the actual point}
A geometric cover is called regular if its function field is Galois
over the geometric parameter line. We fix the three target marks
throughout. Take \(t_0=a/c\). Contact orders at the marks are the
positive valuations of \(a,b,c\), respectively.

\begin{lemma}\label{descent}
Suppose a regular three-point cover has degree \(d\), genus at least
two and \(b\) geometric conjugate isomorphism classes. Assume the
ramification indices at the marks divide the corresponding labels.
There is a regular cover of degree \(D\le d^b\) defined over \(\Q\)
with a rational point over \(t_0\). Its Jacobian has good reduction
at all primes \(p\nmid D\). Under \(\plane\),
\begin{equation}\label{composite}
 \log_2 H<1+4\cdot10^{16}\big(4+b\log_2 d\big).
\end{equation}
\end{lemma}
\begin{proof}
Intersect the open normal subgroups of the geometric fundamental
group belonging to all conjugates. The intersection defines a
connected cover, invariant up to isomorphism under Galois. Its group
embeds in the product of the \(b\) groups and projects onto each.
The inertia orders are the least common multiples of the projected
orders, unchanged because the marks are fixed. Choose a point over
\(t_0\) on this cover. Each conjugate has a unique isomorphism back
sending the conjugate point to that point, by simple transitivity
on an ordinary fibre. Uniqueness gives the cocycle identity. Weil
descent gives the required rational pointed cover \cite{desc}.

For \(p\nmid D\) the three sections are disjoint and prime-to-\(p\)
specialization \cite[Expos\'e XIII, 2.9--2.11]{sga} extends the
geometric torsor over their complement on the strictly henselian
base. Normalizing along the sections gives the tame local form
\(z^e=s\), where \(s\) is the target parameter \cite{tame}.
This gives a smooth model. The chosen point is defined over the
unramified base, since units admit \(e\)-th roots there and the
contact order is divisible by \(e\). The pointed isomorphism is
unique, so the descended twist also acquires good reduction over
the maximal unramified extension. Inertia acts trivially on the
prime-to-\(p\) Tate module. This proves the assertion for the Jacobian.

Now use Lemma~\ref{modellemma} over \(\Q\) with \(s\le\log D\).
We have \(D\ge5\), \(1+B_*<D^{25}\), and \(h(t_0)=H\).
Thus \(\plane\) gives \(H<2(15D)^{4\cdot10^{16}}\), as required.
\end{proof}

\begin{lemma}[The cost of conjugates]\label{tracepairs}
For \(k\ge5\) and \(i\le j\le k\) as above, with \(i<k\), one
can take
\[
 d<k^{3e},\qquad be\le4ij.
\]
If \(i<j<k\) are odd primes, one may take \(be\le(i-1)(j-1)/4\).
\end{lemma}
\begin{proof}
Use characteristic \(k\). For each smaller label \(l\) take the
trace of a primitive \(2l\)-th root and its inverse, that is, their
sum. Choose traces \(x,y\) for the first two labels, changing one
sign in case of equality and taking \(y=2\) if \(j=k\).
Then \(z=x-y\ne0\). Write \(e\) for the common field degree of
the ordered pair. In \(\mathrm{SL}_2(\mathbb F_{k^e})\) take
\[
 A=\begin{pmatrix}0&-1/z\\z&x\end{pmatrix},\qquad
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad B=A^{-1}U.
\]
The triple \(A,B,U^{-1}\) has product one and traces \(x,y,2\).
Its projective orders are \(i,j,k\), including the nontrivial
unipotent when \(j=k\). It has no common eigenline since \(A\)
moves the unique eigenline of \(U\). Take the regular action of
the generated projective group. Riemann existence and algebraicity
of three-point covers give the cover in characteristic zero, with
genus at least two since \(S<1\). Permute the marks to match the
original terms.

All conjugates can be represented by generating triples of the same
abstract group in the chosen embedding. Lift the last generator
with trace two and the first two so the product is one. There are
at most \(2i\cdot2j\) ordered trace pairs. Each pair determines a
simultaneous conjugacy class over the algebraic closure. Indeed
normalize the last matrix to \(U^{-1}\). The lower left entry of
the first is forced to equal \(x-y\ne0\), and a translation commuting
with \(U\) kills the upper left entry. The displayed form follows.
Frobenius-related pairs give isomorphic regular actions by applying
the automorphism to the entries and then conjugating. The full set
of possible trace values is stable under Frobenius, and every pair
has orbit length \(e\), since replacing a primitive root by a
coprime power or changing a sign preserves the field of its trace.
This proves \(be\le4ij\). In the distinct odd case take roots of
exact orders \(i,j\) and the regular action in the special linear
group itself. Exact odd orders fix the signs and give the second
count. No assertion that the generated group is the full group is
needed.
\end{proof}

If one label 4 is replaced by 2 while the triple remains hyperbolic,
take trace zero for it. One may change both lifts without altering this first trace.
For a second label an odd prime \(l<k\), choose its lift of order
\(l\). Negating its trace changes the eigenvalue order to \(2l\)
and cannot be accomplished by Frobenius. There are \((l-1)/2\)
traces of the chosen order with orbit length \(e\), hence
\(be\le(l-1)/2\). For a second label 4 count both traces
\(\pm\sqrt2\), which may be exchanged by Frobenius, giving \(be\le2\). For two 3's the
pair must be \(1,-1\) up to simultaneous sign, so \(be=1\).

\begin{theorem}[Rational point heights alone]\label{ponly}
Under \(\plane\), every solution of \eqref{sum} satisfies
\[
 c<T_3(11\,820\,000\,011\,814\,000\,172).
\]
\end{theorem}
\begin{proof}
The diagonal triples are impossible by Fermat's last theorem.
The labels with \(k\le4\) are excluded by Lemma~\ref{strong}.
Apply Proposition~\ref{pexits}. In its bounded-label alternative,
Lemmas~\ref{descent} and~\ref{tracepairs} give
\[
 \log_2 H <1+4\cdot10^{16}(4+12ij\log_2 k)
 <2^{a_0+b_0+160}.
\]
The early exits give the same inequality. Since \(\log_2 c<2H\),
we can take \(a_0+b_0+162\) for the final parameter of the tower.
\end{proof}
The essential order of operations is to form the composite first
and descend with the actual fibre point second. Its very large
degree enters logarithmically in \eqref{composite}. Listing the
equations of this degree would entail a different cost.

\section{A fixed quartic over varying fields}\label{fields}
The preceding argument pays for the field by increasing the degree
of a plane curve. There is a second choice. Keep the last curve
fixed and measure both the discriminant and the degree of the field
of the point. We retain the normalization \(\delta(M)=\log|\Delta_M|/[M:\Q]\).

\begin{hyp}[Fixed quartic estimate \(\quart\)]\label{qhyp}
Put \(Q_0=2^{420}\), \(m_0=2^{55}\). For the fields \(M\) and points
on \(\FF\) constructed below suppose that, with \(b_M=[M:\Q]\),
\begin{equation}\label{Q}
 h(q)\le 4^{Q_0}\big(\delta(M)+(1+\log b_M)^{m_0}\big),
 \qquad q^4+r^4=1.
\end{equation}
\end{hyp}
This is a specialization of the all-degree plane statement in
\cite{alp} to a single polynomial of coefficient heights zero.
The smooth projective quartic has genus three. The dependence on
the degree in \eqref{Q} is part of the hypothesis. The qualitative
reduction via \(\hypF\) in Section~\ref{setup} has no such requirement.

\subsection{Covers of genus two}
For three ordered weights \(3\le I\le J\le K\), each odd or 4,
we permit index one at any of the three marked fibres.

\begin{lemma}\label{graphs}
If \(K\ge19\), there is a connected genus-two cover with
\(K\le d\le2K\) and partitions
\[
 (I^u,1^{d-Iu}),\quad (J^v,1^{d-Jv}),\quad (K,1^{d-K}),
 \qquad h_*=u+v\le40(K/J+J/I).
\]
The geometric conjugates of its isomorphism class number at most
\(\min((d!)^2,(d+1)^{5(h_*+3)})\).
\end{lemma}
\begin{proof}
We require
\(2d=K-3+u(I-1)+v(J-1)\).
For \(J\ge19\) write \(K=vJ+r\), \(0\le r<J\). Take the least
positive \(u\) with \(u(I-1)\ge r+v+3\), imposing even \(u\) for
\(I=4\). This gives an integer \(d\) with \(0\le d-K<I-1\),
\(vJ\le d\) and \(u\le2J/I+v+4\). To see that \(uI\le d\)
it remains to show \(u(I+1)\le K-3+v(J-1)\).
For odd \(I\), use \(u\le(r+v+I+1)/(I-1)\). It suffices that
\(2r+I^2+5I-2\le2v(IJ-I-J)\), which follows from
\(I^2+7I-4\le(2I-4)J\). The latter holds by checking the endpoints
of \(3\le I\le11\) at \(J=19\), and by \(J\ge I\) thereafter.
For \(I=4\) use \(u\le(r+v+8)/3\) and
\(2r+49\le2v(3J-4)\).

If \(J<19\) put \(l=(K+3)/2\). For \(n=I,J\) take the least
\(r_n\) with \(r_n(n-1)\ge l\), again imposing evenness for \(n=4\).
Use \(u=r_I,\ v=r_J\). Each \(r_n(n-1)\) lies between \(l\)
and \(l+K-2\). For odd \(n\), the bound for \(r_n(n+1)\)
is \(K+1\) when \(r_n=1\), \(K+5\) when \(r_n=2\) or \(n=3\),
and \(9(K+1)/8\) otherwise, using
\((r_n-1)(n-1)\le l-1\). For \(n=4\) use
\(10\ceil{l/6}\le5(K+13)/6\). Each bound is at most \(K-3+l\).
This gives \(r_n n\le d\). Now \(u+v\le2d/3\) suffices.
The total branching is \(2d+2\) and the third partition has just one
nontrivial part. The positive-genus case of \cite[Theorem 1.1]{sxy}
realizes these data, and three-point covers are algebraic \cite{dessins}.

Two permutations give the factorial count. For the other bound,
regard a cover as a bipartite graph embedded in the oriented
surface, with one face of perimeter \(2K\) and all other faces
digons. Collapse digons, recording the multiplicity of each resulting
edge. A digon cannot consist of two traversals of a single edge,
since both ends would be leaves in a connected graph with \(K>1\).
There are \(K\) edges left. Delete just the original leaves, numbering
\(2d-Iu-Jv=K-3-h_*\). None took part in a collapse.
There remain \(E=h_*+3\) edges. Record their cyclic orders by two
permutations, the numbers of deleted leaves in the \(2E\) corners,
and the \(E\) multiplicities. Inserting the leaves and expanding
each parallel bundle recovers the embedded graph. The number of
records is at most \((E!)^2(d+1)^{2E}d^E\le(d+1)^{5E}\).
All geometric conjugates retain the partitions.
\end{proof}

\subsection{A bound with unprotected contacts}
Assign the three weights to the three slots in their original
positions. For any rational \(t_0\ne0,1\), let \(V\) be the product
of the distinct primes \(p>d\) where a contact with a mark has order
not divisible by the assigned weight.

\begin{prop}\label{quartlift}
Let a geometric three-point cover of degree \(d\) and genus two have
all indices dividing the three assigned weights. Let \(b\) bound the
number of its geometric conjugates. Either \(h(t_0)\le d^{20}\)
or there is a point \((q,r)\in\FF(M)\) satisfying
\begin{align}
 b_M&\le256\cdot720d^2 b,\qquad
 \delta(M)\le d^{18}+\log V, \label{qcost}\\
 h(t_0)&\le32d\,h(q)+d^{20}.\label{qreturn}
\end{align}
\end{prop}
\begin{proof}
Here \(d\ge5\). Mark a point over 2 and descend by uniqueness of
marked isomorphisms to its field of moduli \(K_*\), of degree at most
\(db\). We can always use \(b\le(d!)^2\). The Galois closure has
group order dividing \(d!\). For \(p>d\) the specialization argument
in Lemma~\ref{descent} applies to this closure and then to the
stabilizer quotient. The fibre at 2 avoids all three marks, so
\(K_*\) is unramified and the curve has good reduction there.
Adjoin a point over \(t_0\) and the six Weierstrass points, obtaining
\(L\) with \([L:K_*]\le720d\). The former step is tame above \(p>d\)
and unramified off \(V\) there. The latter adds no ramification there,
since the action on the six points is detected on the 15 nonzero
two-torsion classes of their pairwise differences. Those classes are
distinct by uniqueness of the degree-two pencil. Good reduction gives
unramified two-torsion. At \(p\le d\), average the different bound
over the completions to pay at most \(\log p+\log[L:\Q]\) per prime.
It follows that
\[
 [L:\Q]\le720d^2b,\qquad \delta(L)\le d^5+\log V,\qquad
 \delta(K_*)\le d^5.
\]
The two markings play different roles. The model over \(K_*\) bears
no cost proportional to \(\log V\).

Take a short basis of two differentials over \(K_*\) as in
\eqref{shortdiff}. Their norms are at most \(\exp(d^7)\), since
\(s\le d\log d\). The ratio \(w=y_1/y_2\) is the canonical double
cover. The relation \(R(T,W)\) of \(t,w\) is an irreducible factor
of \(\operatorname{Norm}(y_1-Wy_2)\), of bidegrees at most \(2,d\).
The norm has bidegrees at most \(d,d\), and height at most \(d^9\)
by \eqref{normcontrol} applied to the linear combination, using
Cauchy's inequality on \(|W|=1\) at infinity. At a finite place
every conjugate of \((d!)y_\nu\) is integral for any extension of
the Gauss valuation in \(T\), by Lemma~\ref{modellemma}. Extending
it by the Gauss valuation in \(W\) makes each conjugate of
\((d!)(y_1-Wy_2)\) integral. Their product therefore has the same
denominator allowance \((d!)^d\) as in \eqref{normcontrol}.
The factor has projective height
at most \(d^{10}\). Indeed substitute \(T=Z,W=Z^{d+1}\), preserving
all coefficients. Use Gauss multiplicativity at finite places and
Mahler measure at infinity. The factorization costs at most
\((d+1)^2\log2+\log((d+1)^2+1)\) in logarithmic height.
The coefficients in \(T\) have no common zero after homogenizing
to the actual degree in \(W\), by irreducibility and the presence
of a nonzero leading coefficient. Thus at the actual point with \(x=w(P_0)\) we have
\[
 h(t_0)\le d\,h(x)+d^{12}.
\]
If \(x=\infty\) we already have the small-height conclusion.

Over \(L\) write the double cover as \(y^2=\lambda_* f(w)\), with
\(f\) monic separable of degree five or six. Its finite roots have
height at most \(d^{13}\), and one may take \(h(\lambda_*)\le d^{15}\).
Indeed if \(\deg_T R=2\), normalize one coefficient to one and
take the discriminant in \(T\), removing monic square factors.
Its coefficient vector has height at most
\(2d^{10}+\log(5(d+1))\) and the leading coefficient has at most
this height. If \(\deg_T R=1\), then \(t=J(w)\) and all branch
values of \(w\) lie over the three marks of \(J\). Specialize \(R\)
there to bound the roots. Removing \(f\) from the square class
leaves an even divisor on the line, hence only a constant modulo
squares. The ordinary point chosen over 2 has unramified coordinate
\(w_*\) of height at most \(d^{13}\), by \(R(2,W)\). Take
\(\lambda_*=1/f(w_*)\) if it is finite, and \(\lambda_*=1\) otherwise.
These choices give the stated bounds. A branch value \(x\) already
gives the small-height conclusion.

Over \(L\) exclude places above two, nonunits of \(\lambda_*\),
nonintegral roots, and nonunits of differences of roots. The sum of
their normalized logarithmic norms is at most
\[
 \ell+2d^{15}+6d^{13}+30(2d^{13}+\ell)\le d^{17}
\]
by the product formula. We keep these as places of \(L\). Replacing
each by all places over its rational prime could introduce the degree
of the field. Outside this set the square condition on \(\lambda_* f(x)\)
gives even contact with each of five distinct finite roots. Apply
the local proof of Lemma~\ref{five} place by place. It gives degree
at most 256 and increases \(\delta\) by at most \(d^{17}+\log(256!)\).
The cross-ratio and its inverse have matrix height at most \(6d^{13}+4\).
Thus \(\lambda,y_0\) in the notation of that lemma have heights
at most \(8d^{13}+6\). Its duplication and addition formulas give
\[
 \begin{split}
 h(U([2]T))&\le16h(q)+2h(\lambda)+4\ell,\\
 h(U(P))&\le2h(U([2]T))+2h(y_0)+2h(\lambda)+5\ell.
 \end{split}
\]
Inverting the cross-ratio gives \(h(x)\le32h(q)+d^{17}\).
Combining the estimates proves \eqref{qcost}--\eqref{qreturn}.
\end{proof}

\subsection{Small labels and the uniform bound}
The diagonal case and \(k\le4\) have been excluded by
Fermat's theorem and Lemma~\ref{strong}. When \(k<19\), the following construction avoids any extrapolation
of Lemma~\ref{graphs}. At four distinct unramified leaves of the same
weight \(e\) on a rational line, take branch cycles
\(x,x^{-1},y,y^{-1}\) with \(x,y\) cycles of length \(e\) on supports
meeting in three letters, of union size \(2e-3\). The action is
transitive and the total defect is \(4(e-1)\), hence the genus is
two. Use this operation in the distinct odd case of
Proposition~\ref{terminalprop} in place of \eqref{fourleaves}.
For two identical labels \(p\ge4\) use it over four of the \(p\)-th
roots of unity after the map \(z^p\), with \(e\) equal to the other label.
For distinct labels including
4 use the genus-two construction of that proposition unchanged.
If the repeated label is 3, then \(k\ge5\) is odd. In this case use the chain of Proposition~\ref{terminalprop}
with \(p=q_0=3\) and \(k=3+4L+\rho\), \(\rho=0,2\). There are
\(3+2L+\rho/2\ge4\) leaves in total. Leaves of both colours may be
used since their weights coincide. Apply the four-cycle construction
with \(e=3\). In all cases \(d<2^{10}\), \(V=1\), and
Proposition~\ref{quartlift} with \(b\le(d!)^2\) gives the common
bounds, or the corresponding direct small-height conclusion,
\begin{equation}\label{smalldata}
 H\le2^{16}h(q)+2^{210},\qquad
 \delta(M)\le2^{200},\qquad \log_2(1+\log b_M)<20 .
\end{equation}

\begin{theorem}\label{qonly}
Hypothesis \(\quart\) gives \(c<T_3(477)\).
Together \(\plane\) and \(\quart\) give \(c<T_3(422)\).
\end{theorem}
\begin{proof}
Use \eqref{smalldata} for \(k<19\). Otherwise put
\(U=2^{2Q_0+16}\). Read \(i,j,k\) in order. Write \(D\) for the
larger of \(2^{11}\) and the preceding label, initially \(2^{11}\).
At the first label exceeding \(UD\) replace that and every following
weight by \(2D+1\) for constructing the cover only. Then \(d\le5D\)
and the true powers in the replaced slots give
\(\log V\le3H/(UD)\). Consequently the coefficient of \(H\)
arising from \(\log V\) in \eqref{Q} and \eqref{qreturn} is at most
\(480/2^{16}<1/2\). If there is no replacement then \(V=1\).
In either case \(K\le2^{11}U^3\) and adjacent weight ratios are
at most \(2^{11}U\). Hence \(\log_2d\le6Q_0+60\),
\(h_*\le80\cdot2^{11}U\), and Lemma~\ref{graphs} gives
\[
 \log_2(1+\log b_M)\le2Q_0+480 .
\]
For the last inequality insert \(b_M\le256\cdot720d^2(d+1)^{5(h_*+3)}\)
and use \(\log_2(6Q_0+61)<423\). Absorption now yields
\[
 \log_2 H\le 7+8Q_0+60+
  \max\{21(6Q_0+60),m_0(2Q_0+480)\}<2^{477}-2 .
\]
For the second conclusion apply Proposition~\ref{pexits} first.
Unless \(\log_2 H<2^{121}\), we can retain every label and take
\(V=1,\ \log_2d<2^{95}\). Even \(b\le(d!)^2\) now gives
\(\log_2(1+\log b_M)<2^{96}\). Substitution gives
\(\log_2 H\le2Q_0+2^{153}<2^{422}-2\).
Both conclusions follow from \(\log_2 c<2H\).
\end{proof}

\section{Radicals and cubic algebras}\label{radicals}

\subsection{Slopes and numerical envelopes}

Suppose throughout a subfamily \(W\le sH\). If \(H\le\alpha W+B\) with \(\alpha\ge0\) and \(s\alpha<1\), its height bound is \(B/(1-s\alpha)\). More generally, if an independently certified lower estimate is \(c>D R^\gamma\) and the upper estimate is \(c\le A R^\alpha\), \(0\le\alpha<\gamma\), comparison on the same triple gives
\begin{equation}\label{envelope}
 H\le \frac{\gamma\log A-\alpha\log D}{\gamma-\alpha}.
\end{equation}
Strictness holds if \(\alpha>0\). One can take the minimum over eligible lower bounds. At equality of slopes, \(A\le D\) gives an immediate contradiction. This explains the role of piecewise bounds in \cite{yao,younso} and the distinction between a height reduction and a computational exclusion as in \cite{roza}. We do not depend on the finite verifications in those preprints.

For comparison we can use either \(\sigma_0=11/12\) or \(\sigma_1=71/105\) from Lemmas~\ref{weak} and~\ref{strong}. The limiting exponent \(1/\sigma_1\) also appears in \cite[Theorem 1]{younso}.

Write \(\mathsf A_n\) for the following rational estimate proposed in \cite{alp}, for every positive coprime sum and the indicated integer \(n\ge0\),
\[
 c\le K_n R^{1+1/(n+1)},\qquad K_n=2^{\,2^{\,2^{12n+90}}}.
\]
At \(n=11\), \((13/12)\sigma_0=143/144\), so \(H\le144\log K_{11}\). At \(n=2\) with \(\sigma_1\), \(H<(315/31)\log K_2\). The latter deduction, with the same \(K_2\) and exponent, is
already given by R\'o\.za\'nski \cite[p.~12]{roza}. These are
substitutions into an unproved input. With a tower of this form, decreasing \(n\) may matter far more than improving a prefactor.

\subsection{The odd branch and a degree-six map}

Roulleau \cite{roul} transfers the rational \abc\ conjecture to primitive triples \(x^3+y^2=z^2\) with even \(x\), using a single pure cubic field. The odd parametrization and rational root occur in
\cite[Proposition 2]{roul}. Taking the two odd terms of the
original sum gives a lower-degree transfer to a reducible cubic
\'etale algebra. We record the constants on this image.

\begin{prop}[Odd branch]\label{odd}
For any primitive positive sum other than \(1+1=2\), write \(u>v\) for the two odd terms. Then
\[
 x=uv,\quad y=(u^3-v^3)/2,\quad z=(u^3+v^3)/2
\]
are positive and pairwise coprime, \(x^3+y^2=z^2\), and
\begin{equation}\label{lowdegree}
 z^2\ge c^6/256,\qquad \rad(xyz)\le 6Rc^5.
\end{equation}
The algebra of \(P(T)=T^3+3xT+2y\) is \(\Q\times\Q(\sqrt{-3})\). The order \(\Z[T]/(P)\) has index \(6z\) in its integral closure.
\end{prop}
\begin{proof}
The even term is \(u+v\) or \(u-v\), so \(u\ge c/2\). The common divisors of \(z,y\) divide \(u^3,v^3\), and an odd prime of \(uv\) divides neither \(y\) nor \(z\). The identity follows by subtraction of squares. The even term divides \(u^6-v^6\) with quotient at most \(6c^5\), by factoring the difference or replacing \(v\) by \(-v\). This proves the radical bound since \(4yz=u^6-v^6\). The lower bound follows from \(z\ge u^3/2\). Now \(v-u\) is a root of \(P\), and the quadratic factor has discriminant \(-3(u+v)^2\). The order discriminant \(-108z^2\) divided by the maximal discriminant \(-3\) gives \((6z)^2\).
\end{proof}

Consequently, for \(K>0\) and \(\kappa\ge0\), an inequality \(z^2\le K\rad(xyz)^\kappa\) on this image yields
\begin{equation}\label{slopesplit}
 (6-(5+s)\kappa)H\le\log(256K)+\kappa\log 6 .
\end{equation}
On arbitrary primitive sums without any power hypothesis, the same transfer for \(\kappa<6/5\) gives a rational exponent \(\kappa/(6-5\kappa)\). In particular availability for all \(\kappa>1\) arbitrarily close to one would imply \abc. The reverse implication uses the triple \((x^3,y^2,z^2)\). This observation prevents treating the fixed algebra as evidence that the height problem has been solved.

\subsection{The field branch and a degree obstruction}

For comparison take \(n=c\) and an addend \(m\) of opposite parity. Put
\[
 A_0=2(n^3-m^3),\quad B_0=3mn^2,\quad g=\gcd(A_0,B_0),
 \qquad U=A_0/g,\quad V=B_0/g .
\]
Here \(g\mid6\), \(v_2(g)=1\) and \(U\) is odd. The even branch of \cite{roul} uses
\[
 x=2UV,\qquad y=|U^3-2V^3|,\qquad z=U^3+2V^3.
\]
These yield primitive triples by coprimality and oddness of \(U\). The real cubic root is, up to sign, \(U\sqrt[3]2-V\sqrt[3]4\). The largest of \(A_0,B_0\) is at least \(c^3\). Also
\[
 A_0^3+2B_0^3=2(n^3+2m^3)^2(4n^3-m^3).
\]
Removing \(n-m\) from \(n^3-m^3\), and using \(|A_0^3-2B_0^3|\le62c^9\), gives
\[
 z^2\ge c^{18}/6^6,\qquad
 \rad(xyz)\le 6R\,(3c^2)(62c^9)(3c^3)(4c^3)=13392Rc^{17}.
\]
Thus the residual coefficient is \(18-(17+s)\kappa\).

The minimality for \(J_e\) was stated in \cite[Remark 10]{roul}.
We include the proof to contrast it with the odd branch.
\begin{prop}[Restricted minimality]\label{minimal}
Consider \(J_e(w)=8w^3/(w^3+2)^2\). If \(\phi\) is a nonconstant rational map over \(\Q\) such that \(J_e\circ\phi\) is branched only over \(0,1,\infty\) and sends \(0,1,\infty\) into this set, then \(\deg\phi\ge3\). Degree three is attained. The odd map \(J_o(w)=4w^3/(w^3+1)^2\) requires no precomposition.
\end{prop}
\begin{proof}
The reduced inverse image for \(J_e\) consists of \(0,\infty\) and the six roots of \(w^3=\pm2\). Only \(0,\infty\) have degree at most two. A rational automorphism cannot put three rational points into this pair. For \(\deg\phi=2\), both branch values have degree at most two and must lie in that inverse image. They are distinct, so must be \(0,\infty\), each having only one preimage. Again three rational arguments cannot lie above them. The function \(2(1-t^3)/(3t)\) has critical values in this set, by differentiation, and sends the three arguments to \(0,\infty\) in some order with repetition. Both \(J_e,J_o\) have critical values in the required set by direct differentiation, and \(J_o\) already takes the required values on the three rational arguments.
\end{proof}

\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Target & Degree & Critical slope for \(\sigma_0\) & Critical slope for \(\sigma_1\)\\
\midrule
Original rational sum & 1 & \(12/11\) & \(105/71\)\\
Reducible cubic algebra & 6 & \(72/71\) & \(315/298\)\\
Pure cubic field & 18 & \(216/215\) & \(945/928\)\\
\bottomrule
\end{tabular}
\end{center}
The inequalities on the slopes must be strict for absorption without using the constant. This minimality concerns only the stated compositions. It makes no claim about other maps into cubic fields.

\section{The original Frey curve and quadratic twists}\label{frey}

\subsection{Direct comparison}

Use \(E\colon y^2=x(x-a)(x+b)\) with conductor \(N\). Write \(N_{\rm t}\) for the product with exponent zero, one or two according as reduction is good, multiplicative or additive. This omits the wild part. We have
\[
 c_4=16(a^2+ab+b^2),\quad \Delta=16(abc)^2,\quad
 j_E=\frac{2^8(a^2+ab+b^2)^3}{(abc)^2}.
\]
At odd primes of \(abc\) the model is minimal multiplicative, and at all other odd primes it has good reduction. Since \(2\mid abc\) and the conductor exponent at 2 is at most 8 \cite{silveradv},
\begin{equation}\label{N}
 R/2\le N\le 2^7R,\qquad \log N_{\rm t}\le W+\ell .
\end{equation}
The integer \(a^2+ab+b^2=c^2-ab\) is coprime to \(abc\) and lies between \(3c^2/4\) and \(c^2\). At most the displayed factor \(2^8\) can be lost from the numerator on reduction. Hence
\begin{equation}\label{j}
 6H-3\log(4/3)\le h(j_E)\le6H+8\ell .
\end{equation}

\begin{prop}\label{jbound}
If \(W\le sH\) and \(\mathsf{J}_\beta\) holds with \(s\beta<6\), then
\[
 H\le\frac{B_J+7\beta\ell+3\log(4/3)}{6-s\beta}.
\]
For a bound in terms of \(N_{\rm t}\), replace \(7\beta\ell\) by \(\beta\ell\).
\end{prop}
\begin{proof}
Substitute \eqref{N} in the upper estimate and compare with \eqref{j}.
\end{proof}

For example the \(j\)-invariant clause in the announced sharp Szpiro statement \cite{alp} at field degree one and parameter \(m=1\) proposes \(\beta=13/2\) for \(N_{\rm t}\), with
\[
 B_J=7\cdot 2^{\,2^{(4!)^{160}78^2}}+72.
\]
The direct comparison works up to \(\beta<630/71\) with \(\sigma_1\). For \(\beta=13/2\) the margin at \(\sigma_0\) is \(1/24\). Conversely, any rational estimate \(H\le\alpha W+B\) on the same family gives \(\mathsf J_{6\alpha}\) by \eqref{N}--\eqref{j}. The direct height comparison alone thus exchanges formulations at the same critical slope.

\subsection{Charging only the new odd primes}

Li, Liu and Zhai \cite[Theorem 4.1]{llz} derive \abc\ conditionally from a small twist, a central value lower bound, the rank-zero Birch--Swinnerton-Dyer formula and an upper bound for the Tate--Shafarevich group. For sums of powers we can tolerate fixed losses. The odd-part conductor formula and period comparison go back to
de Weger \cite[pp.~113--115]{weger}. See also
\cite[Section 4.2 and Remark 4.2]{llz} for the ramified conductor
calculation and the use of twist averages. We keep separate track
of the primes new to the conductor and give a sufficient condition
on two averages over the same set.

For a nonzero squarefree integer \(D\), write \(E_D\) for the twist with roots \(0,Da,-Db\), \(N_D\) for its conductor and
\[
 D_{\rm new}=\prod_{\substack{p\mid D\\ p\nmid 2N}}p,\qquad
 D_{\rm old}=\prod_{\substack{p\mid D\\ p\mid N,\ p>2}}p.
\]

\begin{lemma}\label{old}
There are absolute effective constants in
\[
 N_D\le 2^8 N D_{\rm old}D_{\rm new}^2,\qquad
 \frac{N_D}{|D|}\le 2^8 N D_{\rm new},\qquad
 \Omega_D\ll\frac{1+H}{\sqrt{|D|c}},
\]
where \(\Omega_D\) is the full real period for a minimal differential.
\end{lemma}
\begin{proof}
At an odd prime dividing \(D\) the ramified quadratic character is tame. In either the good or multiplicative case the inertia invariants after twisting have dimension zero and the Swan conductor is zero. Indeed the original inertia action is trivial or unipotent, and an inertia element acting by the nontrivial sign has no fixed vector after twisting. Thus the conductor exponent becomes two, an increase of only one at old odd primes. Elsewhere at odd primes an unramified twist preserves the conductor. The bound at 2 gives the two inequalities.

For the period, the displayed twisted model is minimal at odd primes. At a prime dividing both \(D\) and \(abc\) this follows from \(v_p(c_4)=2\), and at a new twist prime from \(v_p(\Delta)=6\). At 2 the twisted \(c_4\) has valuation at most 6, so passing to a minimal differential costs at most a factor of two. The three real roots have total span \(|D|c\) and consecutive gaps \(|D|a,|D|b\) in some order. The real integral on the unbounded component, and hence the full period up to an absolute factor, is bounded by
\[
 (|D|c)^{-1/2}\int_0^\infty
       \frac{du}{\sqrt{u(u+\eta)(u+1)}} ,\qquad
 \eta\in\{a/c,b/c\}.
\]
Split at \(\eta,1\). The three contributions to the integral are at most \(2,\log(1/\eta),2\). Since \(\eta\ge1/c\), this proves the claim.
\end{proof}

For twists of nonzero central value set
\[
 \mathcal B_D=
 \frac{\#\Sha(E_D/\Q)\prod_p c_p(E_D)}{\#E_D(\Q)_{\rm tors}^{\,2}} .
\]
Here \(c_p\) are Tamagawa numbers. We use the exact identity \(L(E_D,1)=\Omega_D\mathcal B_D\) only as a hypothesis. This explicitly specifies the normalization required of the arithmetic side.

\begin{theorem}[A twist budget]\label{twists}
Fix \(s\) with \(W\le sH\). Suppose for every Frey curve under consideration there exists a nonzero squarefree \(D\) with the rank-zero formula above and
\[
 D_{\rm new}\ll N^\theta,\qquad
 L(E_D,1)\gg N^{-\lambda},\qquad
 \mathcal B_D\ll_\varepsilon \sqrt{N_D}\,(cN_D)^\varepsilon
\]
for every \(\varepsilon>0\), with effective constants and fixed nonnegative \(\theta,\lambda\). A uniform effective height bound follows if
\begin{equation}\label{twbudget}
             \theta+2\lambda<1/s-1 .
\end{equation}
In particular the budget is \(1/11\) using \eqref{budget}, or \(34/71\) under the sharper signature input.
\end{theorem}
\begin{proof}
By Lemma~\ref{old},
\[
 N^{-\lambda}\ll_\varepsilon (1+H)c^{-1/2}
                 (N D_{\rm new})^{1/2}(cN_D)^\varepsilon .
\]
Since \(D_{\rm old}\le N\), \(N_D\ll N^{2+2\theta}\). Taking twice the logarithm and applying \eqref{N} gives
\[
 \big[1-s(1+\theta+2\lambda)-2\varepsilon(1+(2+2\theta)s)\big]H
 \le 2\log(1+H)+O_\varepsilon(1).
\]
Choose an effective positive \(\varepsilon\) making the bracket positive. The remaining logarithm is absorbed effectively by monotonicity, for instance by doubling beyond the point where the derivative of the right side is smaller than half the bracket.
\end{proof}

A sufficient arithmetic hypothesis in Theorem~\ref{twists} is
\(\#\Sha(E_D/\Q)\ll_\varepsilon N_D^{1/2+\varepsilon}\)
together with the rank-zero formula. Indeed a multiplicative Tamagawa number is bounded by the minimal discriminant valuation and an additive one by four \cite{silveradv}. For any fixed \(\nu>0\) their product is bounded effectively by a constant times \(|\Delta_{\min}|^\nu\). This follows by bounding \(\max(4,m)\) by \(p^{\nu m}\) for all sufficiently large \(p\), and maximizing the ratio for each remaining prime. Use \(|\Delta_{\min}|\le16|D|^6 c^6\) and \(|D|\le2N_D\), since every odd twist prime divides \(N_D\). Decreasing \(\nu\) gives the displayed arithmetic hypothesis.

\begin{cor}[One common averaging set]\label{avg}
For each \(E\), let \(\mathcal D\) be a nonempty finite set of squarefree twists with \(D_{\rm new}\ll N^\theta\). Assume the rank-zero formula on its nonvanishing terms and set \(\mathcal B_D=0\) on its vanishing terms. It suffices that
\[
 \frac1{|\mathcal D|}\sum_{D\in\mathcal D} L(E_D,1)\gg N^{-\lambda},
 \qquad
 \frac1{|\mathcal D|}\sum_{D\in\mathcal D}\frac{\mathcal B_D}{\sqrt{N_D}}
                \ll_\varepsilon (cN)^\varepsilon
\]
with effective constants and \eqref{twbudget}.
\end{cor}
\begin{proof}
Apply the period estimate termwise and factor out
\[
 \max_{D\in\mathcal D}\sqrt{N_D/|D|}\le 16\sqrt{N\max D_{\rm new}}.
\]
Now sum and repeat the absorption in Theorem~\ref{twists}.
\end{proof}

In particular a family supported on the odd primes of \(N\) would spend zero of the budget on twist size. The two average estimates must hold over the same set. We have no proof of them on that restricted family, nor a proof that some member always has nonzero central value. An unrestricted average by itself would not justify this specialization.

\section{Changing the elliptic curve}\label{models}

The direct comparison in Section~\ref{frey} uses the radicals of
all three terms. A different Weierstrass equation can omit one
radical entirely. The height to which the upper estimate applies
also changes. We compute both quantities before choosing the model.

\subsection{Two companion models}
Write \(U+V=w^i\) for \(i=3\) or \(4\), with \(w>0\) and \(U,V\)
signed. If this power is an addend, move the other addend across
the equality. Thus \(c=\max(|U|,|V|,w^i)\). The two equations are the classical Frey models of
Bennett, Vatsal and Yazdani \cite[Section 2, (2)]{bvy} and
Bennett and Skinner \cite[Section 2, \(E_1\)]{bs}, specialized to
these signed terms. The identities are direct computations.
\[
\begin{array}{c|l|ll}
 i&\text{model}&\Delta&c_4\\ \hline
 3&y^2+3wxy+Uy=x^3&27U^3V&9w(U+9V)\\
 4&y^2=x^3+2w^2x^2+Ux&64U^2V&16(U+4V)
\end{array}
\]
In the first row put the multiple of three first if there is one.
In the second put the even term first if possible. We use the
following parameters, writing \(M\) for
\(\max(|c_4|^3,c_6^2,1728|\Delta|)\) on a global minimal model.
\[
\begin{array}{c|ccc}
 &r&s&N_*\\ \hline
 \text{original}&1&S&64R\\
 i=3&2/3&1/j+1/k&64\rad(|UV|)\\
 i=4&1/2&1/j+1/k&64\rad(|UV|)
\end{array}
\]
Here \(N_*\) is an explicit allowance for bad primes. In particular
it is a specified integer, with no need to identify the conductor
defined in a proposed formal statement with a classical invariant.

\begin{lemma}\label{modelcost}
For these choices \(M\ge2^{-40}c^{6r}\) and
\(\log N_*\le sH+\log64\).
\end{lemma}
\begin{proof}
The latter follows by coprimality and the powers of the retained
terms. For the original curve use \(c_4\ge12c^2\), minimality at odd
primes and \(v_2(c_4)=4\), allowing at most one scaling at two.
For the companions, outside 3 or 2 respectively, a bad prime
divides \(UV\) and has \(c_4\) a unit. Such reduction is multiplicative.
For the cubic model with \(3\mid U\) we have \(27\mid U\) and
\(3\nmid w\). Dividing \(x,y\) by \(9,27\) gives integral
coefficients \(a_1=w,a_3=U/27\) with \(c_4\) a 3-unit. When
\(3\nmid UV\), \(v_3(\Delta)=3\). For the fourth-power model with
\(UV\) odd, \(v_2(\Delta)=6\). Otherwise \(8\mid U\) and
\(v_2(c_4)=6\). Scaling once would give \(v_2(c_4)=2\), impossible
since \(b_2=a_1^2+4a_2\) is odd or divisible by four and
\(c_4=b_2^2-24b_4\). Thus the largest possible loss is \(3^{12}\).

If both absolute values are at least \(c/18\), use the displayed
discriminant. Otherwise the larger absolute value and \(w^i\) are
both at least \(17c/18\). The triangle inequality gives
\(|U+9V|,|U+4V|\ge8c/18\). Hence the unscaled maximum is at least
\(c^{6r}/18^4\), and \(18^4\,3^{12}<2^{40}\).
\end{proof}

\begin{hyp}[Model size \(\model_n\)]\label{mhyp}
Write \(J_l=\log T_3(l)\). For \(n\in\Z_{\ge0}\) and each applicable row suppose that
\[
 \frac{n+1}{6}\log M\le
 (n+6)J_{150+12n}+(n+7)\log(36N_*)+2(n+1)\log6 .
\]
\end{hyp}
We formulate just the numerical comparison needed, motivated by the
rational model statement of \cite{alp}. This is a separate assumption
from \(\mathsf J_\beta\) and from the quartic point estimate.
The allowance \(N_*\) is part of this formulation. Lemma~\ref{modelcost}
does not prove the displayed upper bound. For \(n=0,1,8\) substitution
gives
\begin{equation}\label{mtest}
 \big((n+1)r-(n+7)s\big)H\le(n+6)J_{150+12n}+1000,
\end{equation}
since \((n+7)\log(36\cdot64)+(n+1)(2\log6+40\ell/6)<1000\).

\subsection{Using the model comparison alone}
\begin{theorem}\label{f8}
Assuming \(\model_8\), every solution of \eqref{sum} satisfies
\(c<T_3(246)^{131}\).
\end{theorem}
\begin{proof}
If \(i=3\), Lemma~\ref{strong} gives \(1/j+1/k\le12/35\), so the
cubic model leaves coefficient \(6-15(12/35)=6/7\).

For \(i\ge4\) we need two further exclusions. Two fourth powers
on the same side with an odd prime exponent \(p\ge5\) on the other
are excluded by \cite[Theorem 1]{ben}, applied to a positive coprime triple. For opposite sides write
\(X^4-Y^4=Z^p\), \(X>Y\). With opposite parities the three factors
\(X-Y,X+Y,X^2+Y^2\) are pairwise coprime and therefore \(p\)-th
powers. The squares of the first two sum to twice the third, contrary
to the arithmetic progression theorem of \cite{dm}. If both are odd,
the two halves \((X\pm Y)/2\) are coprime and of opposite parities.
Their sum of squares is odd and coprime to both. Since their product
times this sum of squares is \(Z^p/8\), the odd half is \(b_1^p\)
and the sum of squares is \(a_1^p\). The other half \(e\) gives
\(a_1^p+(-b_1^2)^p=e^2\), excluded by \cite{dm,bcdt}. The diagonal
is impossible. Hence \(j\ge5\). If \(k<7\) then \(j=k=5\), and
either all are fifth powers or two signed fifth powers sum to a
square, again excluded by \cite{dm,bcdt}.

Thus \(S\le1/4+1/5+1/7=83/140\). The original model leaves at least
\(9-15(83/140)=3/28\). Both cases give
\(H\le(28/3)(14J_{246}+1000)<131J_{246}\).
\end{proof}

\subsection{Using the rational plane estimate on the complement}
\begin{theorem}\label{f01}
Assume \(\plane,\model_0,\model_1\). Then every solution satisfies
\[
 c<T_3(162)^{35/2+351\cdot2^{-67}} .
\]
\end{theorem}
\begin{proof}
For \(i<33,\ j\le2^{46}\), use \(\plane\). If \(\log_2 k\ge2^{38}\),
then \eqref{binomial} or \eqref{cubic} leaves at least \(H/2\)
and gives \(\log_2 H<2^{62}\), since
\(\log_2 A_{\max(j,5)}<50\cdot2\cdot10^9\). Otherwise
\(be\le4ij\le2^{53}\) in Lemma~\ref{tracepairs}, so
\[
 \log_2 H<1+4\cdot10^{16}(4+3\cdot2^{53+38})<2^{150}-3.
\]
Thus \(H<J_{150}\). As before \(k\le4\) is already excluded.

On the complement, if \(i=3,4\), use \(\model_0\) on the companion
model with \(r\ge1/2,\ s\le2^{-45}\). If \(i\ge11\), use
\(\model_0\) on the original curve with \(s\le1/11+2^{-45}\)
for \(i<33\), or \(s\le3/i\) for \(i\ge33\). These give
\(H<17J_{150}\). For \(i=7\) use \(\model_1\) on the original
curve. The coefficient is at least \(2-8(1/7+2^{-45})>4/5\),
so \(H<9J_{162}\).

It remains to cover \(i=5,\ j>2^{46}\). For \(j\le2^{68}\) and
\(\log_2 k\ge145\cdot10^9\), use \eqref{binomial} since
\(\log_2 A_j<72\cdot2\cdot10^9\), giving \(\log_2 H<2^{62}\).
Below this cutoff, if \(j<k\) the distinct odd estimate yields
\(be\le j-1<2^{68}\), hence
\[
 \log_2 H<1+4\cdot10^{16}(4+3\cdot2^{68}\cdot145\cdot10^9)
 <2^{162}-3 .
\]
If \(j=k\), use \(be\le4ij\le2^{73}\) and \(\log_2 k\le68\)
in \eqref{composite}, giving the same last inequality.

Finally if \(j>2^{68}\) take \(\eta=2^{-67}\). The original model
and \(\model_1\) give \((2/5-8\eta)H\le7J_{162}+1000\).
Since
\[
 (35/2+351\eta)(2/5-8\eta)-7=(2/5-2808\eta)\eta>2^{-69}
\]
and \(2^{-69}J_{162}>1000\), the result follows.
\end{proof}
For \(i=5,7\) and large \(j\) the direct estimate \(1-7S\) in
\(\model_0\) has no positive uniform margin. Extending that model
argument to \(n=0\) would require removing enough conductor while
retaining a quantified fraction of the original height.
\subsection{Trading a rational bad prime for field discriminant}
The range in the last paragraph admits a further change of model.
It illustrates a different way to combine the geometric and elliptic
methods. We give the calculation over a splitting field so that no
descent of an isogeny class is required.

\begin{prop}\label{movingfrey}
Let the smallest label \(i\ge5\) be an odd prime. Write the equation with signs
as \(B-A=X^i\), \(X>0\), and choose \(B\) not an \(i\)-th power.
This is possible since one may exchange \(A,B\) by replacing them
by \(-B,-A\), and Fermat's last theorem excludes two such powers.
Let \(\beta^i=B\), \(L=\Q(\beta,\zeta_i)\) with \(\zeta_i\) a
primitive \(i\)-th root of unity. Choose any three distinct roots
\(\rho\) of \(T^i-B\) and denote their set by \(D\). On the smooth
model of
\[
 E_D\colon y^2=B(T-X)\prod_{\rho\in D}(T-\rho)
\]
use the point above \(X\) as origin. With \(W_A=\log\rad(|A|)\)
and similarly for \(B\), the estimates are
\[
 \begin{split}
 h(j(E_D))/6&\ge H/i-3,\\
 \log N_{{\rm t},L}&\le (3/i)W_A+2\log(2i),\\
 \delta(L)&\le(1-1/i)W_B+2\log i.
 \end{split}
\]
The logarithmic tame conductor sums local weights \(0,1,2\) for
good, multiplicative and additive reduction against
\(\log N\mathfrak p/[L:\Q]\).
\end{prop}
\begin{proof}
The norm to \(\Q\) shows \(B\) remains a nonpower in
\(\Q(\zeta_i)\), since \((i,i-1)=1\). Kummer theory gives
\([L:\Q]=i(i-1)\) and a transitive action on the roots. Write
\(x=X/\beta,\ a_l=\rho_l/\beta\). Then
\(ih(x)=h((B-A)/B)\ge H-\ell\).
The cross-ratio
\(\lambda=(x-a_1)(a_2-a_3)/((x-a_3)(a_2-a_1))\) satisfies
\(h(\lambda)\ge h(x)-\log4\) by the inverse matrix. In
\(j=256(1-\lambda+\lambda^2)^3/(\lambda^2(1-\lambda)^2)\)
the homogeneous pair, after removing the scalar 256 from the
numerator, has no common zero modulo any prime. At infinity scale
the larger coordinate to one, writing \(z\) for the other.
If \(|z(1-z)|\ge1/2\) the denominator has modulus at least
\(1/4\), and otherwise the numerator has modulus at least 32.
This proves \(h(j)\ge6h(\lambda)-\log1024\).

Away from \(2iB\) the roots are separated. When \(X\) meets one
of them, the remaining two differences from \(X\) are units.
Writing \(s_l\) for the elementary symmetric functions of \(X-\rho\),
inversion at \(X\) and scaling give the cubic
\[
 v^2=u^3+Bs_2u^2+B^2s_1s_3u+B^3s_3^2 .
\]
At a collision \(s_2\) is a unit and \(s_3\) vanishes modulo the
prime, so reduction is multiplicative. Otherwise it is good.
For \(p\mid A,\ p\nmid2i\), the extension is unramified and exactly
one of the \(i\) roots reduces to \(X\). Averaging the embeddings,
that root belongs to the chosen triple a fraction \(3/i\) of the time.

For \(p\mid B,\ p\nmid2i\), take \(T=\beta u\). The scalar
\(B\beta^3=\beta^{i+3}\) is a square. The branch sections given by
the three roots of unity and \(X/\beta\) have distinct reductions,
the latter reducing to infinity. The remaining linear factor
\(\beta u-X\) has unit constant term. This gives a smooth double
cover at the odd prime, hence good reduction. Pay at most twice
the logarithm at 2 and \(i\). Finally, away from \(i\) the cyclotomic
part is unramified, and ramification in the radical part is tame of
index at most \(i\) over primes dividing \(B\). At \(i\) the local
different bound with \(e\mid i(i-1)\) costs at most \(2\log i\).
\end{proof}

In particular on \(i=5,7,\ j>2^{46}\) both \(W_A,W_B\le H/j\).
An effective estimate
\[
 h(j(E_D))/6\le\alpha\log N_{{\rm t},L}+\gamma\delta(L)+C
\]
with \(\alpha,\gamma\ge0\) and \(\alpha,\gamma,C\) uniform over all
the candidates and their splitting fields would leave coefficient
\[
 1-\frac{3\alpha+(i-1)\gamma}{j}
\]
after multiplication by \(i\). The degrees are 20 and 42 respectively.
The coefficient is uniformly positive if \(3\alpha+6\gamma<2^{46}\). The other cases in Theorem~\ref{f01}
use only \(\plane,\model_0\). This gives a precise alternative to
\(\model_1\), with a numerical gain only if the additive constants
are also controlled. The rational model estimate by itself cannot
be applied to these curves over \(L\).

\subsection{An effective comparison without a small numerical constant}

The three-mark input of Section~\ref{vjinputs} also applies to
the original and the moving Frey curves. We give the short
specialization since it distinguishes an effective additive
constant from a prescribed one. Compare Goel
\cite[Section 5]{goel}, who uses minimal Weierstrass invariants
to bound Faltings heights in dimension one.

\begin{prop}\label{jcost}
Let \(L\) be a number field and \(b\ge1\) an integer. Set
\[
 D_b=\tfrac65(\log6+\ell/2)+\tfrac76 C(b,1/35)
             +\tfrac16\log1728
\]
with a nonnegative three-mark constant as above. Every elliptic
curve \(E/L\) with \([\Q(j_E):\Q]\le b\) satisfies
\[
 h(j_E)/6\le \tfrac65\big(\log N_{{\rm t},L}+\delta(L)\big)+D_b .
\]
\end{prop}
\begin{proof}
The two cases \(j_E=0,1728\) are immediate. Put \(u=j_E/1728\).
At good primes away from 2 and 3 a minimal equation has unit
discriminant. The identities
\(u=c_4^3/(1728\Delta)\) and \(1-u=-c_6^2/(1728\Delta)\)
show that zeros have multiplicities divisible by three and two,
respectively, and there are no poles there. Hence
\[
 r_L(u)\le \tfrac56 h(u)+\tfrac12\ell+\log6+\log N_{{\rm t},L}.
\]
Indeed the two good-prime sums cost at most \(h(u)/3\) and
\(h(1-u)/2\), and all primes of bad reduction are charged at
least once by the tame conductor. Here \(h(1-u)\le h(u)+\ell\),
and the primes over 2 and 3 cost at most \(\log6\) by the local
degree formula. The coefficient \(36/35\)
of the three-mark inequality leaves \(1/7\) on the left.
Use \(h(j_E)\le h(u)+\log1728\) and divide by six.
\end{proof}

For the original curve we obtain, with Lemma~\ref{strong}
and \eqref{N}--\eqref{j},
\[
   \tfrac{33}{175}H
   \le D_1+\tfrac65\ell+\tfrac12\log(4/3).
\]
For the conjugate-root models with \(i=5,7\), we can take
\(\alpha=\gamma=6/5\) and \(C=D_{42}\) above. For every \(j\ge11\)
the remaining coefficient is at least \(1/55\), so
\[
 H\le55i\big(3+D_{42}+\tfrac{12}5\log(2i^2)\big).
\]
These deductions use \cite{vojta}, independently of
Hypothesis~\ref{mhyp}. Without small values for \(C(b,1/35)\)
they need not improve the numerical table. Indeed for the original
curve a direct application at \(a/c\) with the same nonnegative
constant already gives \(H\le 1225C(1,1/35)/373\), stronger than
the estimate through \(D_1\). Proposition~\ref{jcost} applies more
generally to elliptic curves of bounded \(j\)-degree.

\section{Combining a weak radical slope with point heights}\label{mixed}

The smallest parameter in \(\mathsf A_n\) gives the inequality
\(H\le2W+J_{90}\), where \(J_l=\log T_3(l)\).
Its slope does not suffice for \(S\ge1/2\). We give two ways of
using point heights precisely on the part where a small margin
would remain. This illustrates why the distinction between a
rational point and a point on a fixed curve over an extension
affects even a purely numerical comparison.

\begin{prop}\label{a0p}
Under \(\mathsf A_0\) and \(\plane\) one has \(c<T_3(92)\).
\end{prop}
\begin{proof}
For \(k\le2184\), Lemmas~\ref{descent} and~\ref{tracepairs} give
\(\log_2 H<1+4\cdot10^{16}(4+12\cdot2184^2\cdot12)<2^{90}-3\),
with \(k\le4\) excluded. Suppose \(k>2184\) and put
\(S_0=1/i+1/j\). If \(S_0\le10/21\), then
\(1-2S>1/22\), so \(H<22J_{90}<J_{92}\).
Otherwise \(i=3,\ j\le5\) or \(i=j=4\). For
\(\log_2 k\ge13\cdot10^9\), equations \eqref{binomial}
and \eqref{cubic} with degree at most five leave coefficient at
least \(1/2\) and give \(\log_2 H<2^{62}\).
Below that threshold we can use \(be\le2\), replacing one 4 by 2
in the covering construction if present. The resulting reciprocal
sum is still below one. Equation~\eqref{composite} gives
\[
 \log_2 H <1+4\cdot10^{16}(4+6\cdot13\cdot10^9)<2^{92}-3.
\]
\end{proof}

\begin{hyp}[Two sharper rational estimates]\label{sharp}
Use \(h_\Sigma\) for the sum of the heights of the nonzero coefficients
of the indicated polynomial.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\mathsf U\). For \(v^N=f(u)\) with \(f\in\Q[X]\) squarefree
of degree \(m\), \(N\ge2\), \(m\) or \(m+1\) equal to \(aN\) with
\(a(N-1)\ge3\), assume for rational points
\[
 h(u)\le(15(m+1))^{2\cdot10^8}(1+h_\Sigma(f))
                +(15(m+1))^{4\cdot10^{15}} .
\]
\item \(\mathsf C\). For a smooth homogeneous plane quartic \(G\) over
\(\Q\), assume that the height of every ratio of coordinates of
a rational point with nonzero denominator is bounded by
\(60^{2\cdot10^8}(1+h_\Sigma(G))+60^{4\cdot10^{15}}\).
\end{enumerate}
\end{hyp}
These are rational specializations of two further statements of
\cite{alp}. In particular \(\mathsf C\) is an assertion about
variable smooth quartics over \(\Q\), distinct from \(\quart\).

\begin{lemma}\label{canonical}
Under \(\mathsf C\), if two terms have labels 3 and 7 and
\(\log_2 k\ge155\cdot10^7\) for the third label, then
\(H<2^{4\cdot10^{16}}\).
\end{lemma}
\begin{proof}
Use the regular construction of Lemma~\ref{tracepairs} with orders
\(2,3,7\) and traces \(0,1,2\) in characteristic seven. Assign the
order two to the \(k\)-th power \(Z^k\). The two nontrivial upper
and conjugate unipotent subgroups have distinct fixed points, so
after changing coordinates they generate the two elementary root
groups over the prime field. Thus the projective group has order
\(d=168\). The trace count up to simultaneous sign gives \(b=1\).
Riemann--Hurwitz gives genus three. The curve is nonhyperelliptic.
Otherwise the centre-free simple group
\(\mathrm{PSL}_2(\mathbb F_7)\) acts faithfully on the hyperelliptic
line, contrary to the finite subgroup classification of
\(\mathrm{PGL}_2(\mathbb C)\). Descend by the point as in
Lemma~\ref{descent}. Good reduction is needed only off the primes
of \(168 Z\). Hence \(s\le\log168+H/k\). No square condition on
\(Z^k\) has been used.

Choose the three short differentials in Lemma~\ref{modellemma}.
Put \(B_*=10^4d^4(1+s)\). The canonical embedding is a smooth
plane quartic with coordinates the three \(y_\nu\) away from the
branch fibres. Choose one geometric point over each of
\(t=2,\ldots,18\). By \eqref{normcontrol}--\eqref{shortdiff} and
the monic root bound each coordinate has height at most \(2B_*\).
The matrix of the 15 quartic monomials at these points has rank
14, since a section of degree 16 vanishing at 17 distinct points
vanishes identically. Choose 14 independent rows. The signed
\(14\)-rowed minors, obtained by deleting each column of the
resulting \(14\times15\) matrix in turn, give a nonzero vector
spanning the kernel of the original matrix. Normalize by a nonzero
entry. The equation is rational by uniqueness.
Each minor has height at most \(\log(14!)+14^2\cdot8B_*\), by
bounding the chosen rows place by place. Normalizing at most
doubles this bound for each of the 15 coefficients. Thus
\(h_\Sigma(G)\le6\cdot10^4B_*\).

For a ratio \(r=y_i/y_j=u/v\) at the rational point, \(i\ne j\),
in lowest terms, consider \(v\omega_i-u\omega_j\).
It is nonzero and its associated \(y\) vanishes there. The nonzero
integral polynomial \((d!)^d\operatorname{Norm}(y)\) has \(t_0\)
as a root. By \eqref{normcontrol}, after removing powers of \(t\)
the rational root theorem gives \(H\le d(B_*+h(r))\).
Hypothesis \(\mathsf C\) now gives, with \(A=60^{2\cdot10^8}\),
\[
 H\le10^{24}A(1+H/k)+168\cdot60^{4\cdot10^{15}} .
\]
The coefficient of \(H\) on the right is below \(1/2\), which gives
the assertion.
\end{proof}

\begin{theorem}[A mixed estimate]\label{mixbound}
Under \(\mathsf A_0,\plane,\mathsf U,\mathsf C\) we have
\[
 c<T_3(90)^{39/7+2^{-1699999994}}.
\]
\end{theorem}
\begin{proof}
Set \(\epsilon=2^{-1700000000}\).
On \(S\le16/39+\epsilon\) use
\(H<J_{90}/(7/39-2\epsilon)\), with reciprocal less than
\(39/7+64\epsilon\). For the complement we show \(H<J_{90}\).
The range \(k\le2184\) was treated in Proposition~\ref{a0p}.
For larger \(k\), \(S_0<16/39\) would imply \(S_0\le2/5\) by the
label rule. If \(S_0=16/39\), the smaller labels are 3 and 13. Then
\(be\le6\), \(\log_2 k<170\cdot10^7\), and the right side of
\eqref{composite} is less than \(2^{90}-3\).

When \(S_0>16/39\) the possible pairs and the estimates to use are
as follows. The middle column refers to the curve in
\eqref{binomial}, except where a different equation is named.
\[
\begin{array}{c|l|c}
 (i,j)&\text{large }k&\text{bound for }be\\ \hline
 (3,3)&\eqref{cubic},\ (N,m)=(2,5)&1\\
 (3,4),(4,4)&(N,m)=(4,3),(4,4)&2\\
 (3,j),\ j=5,11 &(N,m)=(3,j)&(j-1)/2\\
 (4,5)&(N,m)=(2,5)&2\\
 (3,7)&\text{Lemma~\ref{canonical}}&3
\end{array}
\]
For the fourth row absorb the square of the fourth-power base in
the variable with exponent two. In the cover for the last column
lower a single 4 to 2 wherever present. In every row the resulting
triple is hyperbolic. If \(\log_2 k<155\cdot10^7\), use the last
column in \eqref{composite}, obtaining
\[
 \log_2 H<1+4\cdot10^{16}(4+15\cdot155\cdot10^7)<2^{90}-3 .
\]
Above this threshold use the middle column. All the pairs in
\(\mathsf U\) satisfy its degree condition. In \eqref{binomial}
we have \(r<44\), \(m\le11\) and \(\log_2 A<15\cdot10^8\).
For the cubic identity the sum of coefficient heights includes
the constant \(1/3\), so in applying \eqref{cubic} one may increase
\(B'\) by \(A\log3\). All absorptions retain at least half, and
\(\log_2 H<4\cdot10^{16}\). This completes the complement.
\end{proof}

\section{Additional tests and the size of the missing input}\label{discuss}

\subsection{What a subexponential estimate could cover}

Pasten's preprint \cite{pasten} gives a rational estimate of shape
\(\log H\ll W/\log W\) for large \(W\). A registered Lean development by Tanaka \cite{tanaka} states over a fixed field \(L\), with \(V=\max(16,r_L(w))\),
\begin{equation}\label{tanaka}
 \log^+ h(w)\le C_L V\frac{\log\log V}{\log V}.
\end{equation}
These estimates are compared here at the level of their stated inequalities. No proof of our main reductions relies on either recent work.

Suppose \(h(w)\ge c_0 H-c_1\) with fixed \(c_0>0\). Put \(t=\log H\). Under \eqref{tanaka}, the additional constraint
\[
 V\le A\,t\frac{\log t}{\log\log t},\qquad AC_L<1
\]
would imply an upper bound. Indeed the right-hand side of \eqref{tanaka} is eventually increasing in \(V\), and its value at the endpoint is \((AC_L+o(1))t\), whereas the left side is at least \(t-O(1)\). The cutoff is effective if the constants are given effectively. For the rational estimate the analogous scale is \(W\le A t\log t\)
with \(AC_{\Q}<1\), where \(C_{\Q}\) is the coefficient in the
large-\(W\) estimate. Below an effective threshold for \(W\)
one can use Proposition~\ref{cut}, since \(W\) itself is then
bounded. In contrast, \eqref{budget} gives only a multiple of \(H\). Substitution of that upper bound leaves the right-hand side much larger than \(\log H\). The degree-six and degree-eighteen transfers still have linear costs in \(H\).

There is also a basic obstacle to abandoning field dependence. For integers \(T\ge2\), the monic cubic
\[
 P_T(X)=X^3-TX^2+(T-1)X+1
\]
has no rational root by evaluation at \(\pm1\). For a root \(w\), both \(w\) and \(1-w\) are units by evaluation at \(0,1\). Its trace is \(T\), so some conjugate has modulus at least \(T/3\), forcing \(h(w)\) to be unbounded. Adjoining fourth roots of \(w,1-w\) produces points on \(\FF\) in degree at most 48 with \(r_L(w)=0\). Thus even in this degree range the field term cannot be discarded on the whole quartic. This family is a test of the proposed input and gives no candidate for Beal's equation.

\subsection{A separate criterion for height comparisons on Jacobians}

We give a criterion allowing non-polynomial dependence on dimensions after the first cutoff. It applies to any auxiliary construction for which \emph{both} sides can be verified on the same abelian variety. It isolates the strength needed of a Faltings-height comparison without asserting that comparison.

\begin{lemma}\label{padic}
There is an absolute effective \(C>0\) such that \(ijk\le C H^2\log(2k)\).
\end{lemma}
\begin{proof}
Let the even term have label \(e\), and the two odd terms be \(X^f,Y^g\). The even term divides the numerator of \((X^f/Y^g)^2-1\), whether it is their sum or difference. This expression is nonzero by coprimality. Apply the two-logarithm estimate of \cite[Proposition 3.12]{bb} at 2 over \(\Q\), with bases \(X,Y\) and exponents \(2f,-2g\). It gives
\(e\le C\log X\log Y\log(2k)\), since both bases exceed one. Now use \(f\log X,g\log Y\le H\).
\end{proof}

\begin{prop}[A sufficient growth condition]\label{jac}
Suppose a family of auxiliary abelian varieties \(B/L\) attached to the sums, with \(g=\dim B\), satisfies effective inequalities
\[
 \delta(L)\le c_2+2H/j,\quad
 H\le c_3\big(h_F(B)/g+\log(2i)\big),\quad
 h_F(B)/g\le a(i)+b(i)\delta(L)
\]
for fixed positive \(c_2,c_3\), where \(h_F\) is the stable Faltings height. The functions are nonnegative and satisfy, with effective rates,
\[
 a(i)=o\big(i^{3/2}/\sqrt{\log(2i)}\big),\qquad b(i)=o(i).
\]
Then \(i\) is effectively bounded. For the next two stages it suffices to have effective functions with no growth restrictions satisfying
\[
 H\le a_1(i)+b_1(i)H/j,\qquad
 H\le a_2(i,j)+b_2(i,j)H/k.
\]
Together with \(\hypE\) these estimates yield a global bound.
\end{prop}
\begin{proof}
For all sufficiently large \(i\) absorb \(2c_3b(i)/j\le1/2\). This gives \(H=o(i^{3/2}/\sqrt{\log(2i)})\). Since \(k\le H/\ell\), we have \(\log(2k)=O(\log(2i))\) in this range. Lemma~\ref{padic} now gives \(i^3\le ijk=o(i^3)\), impossible beyond an effective threshold. For each remaining \(i\), either \(j\ge2b_1(i)\) and \(H\le2a_1(i)\), or \(j\) is bounded. Repeat with \(k\) and then use Proposition~\ref{terminalprop}.
\end{proof}

The first-stage criterion permits a logarithmic saving at the critical dimension growth, for example \(a(i)=O(i^{3/2}/\log(2i))\) and \(b(i)=O(i/\log(2i))\). It also shows why a local calculation of a single degeneration thickness cannot close the argument without a global comparison. The later two inequalities can be supplied by \eqref{trunc} if \(\hypW\) is available in the indicated degrees.

\subsection{A weaker terminal input} For the bounded-degree variants of Section~\ref{pencil} one can restrict the fields in \(\hypE\) to the actual terminal list. Compute the finite list of number fields, cover by cover, using Proposition~\ref{terminalprop}. On each listed \(L\) it would suffice to prove
\[
 h(w)\le \lambda_L r_L(w)+D_L,\qquad
 w=q^4,\quad(q,r)\in\FF(L),\quad w\ne0,1,\quad 0\le\lambda_L<4/3 .
\]
Indeed \eqref{quarter} then gives \(h(q)\le (D_L+\lambda_L\ell/4)/(4-3\lambda_L)\). Here the constants need only be effective for the fields actually listed. A degree-uniform coefficient of the discriminant is unnecessary. On any one field this condition is equivalent to an effective
point bound, since one may take \(\lambda_L=0\) in the reverse
direction. The restriction is in the list of fields. Section~\ref{vjinputs}
supplies effective constants via \cite{vojta}, without numerical
values for this list.

\section{From a height estimate to a decision}\label{decision}
An upper bound \(c<U\) yields a finite algorithm by listing
bases below \(U^{1/3}\) and exponents below \(\log_2 U\) and testing
\eqref{sum} in integers. One may also form the list of distinct
power values first and test the sums of coprime pairs. Neither
algorithm is practical for the bounds of the introduction. We
give precise targets for a different ending to the argument.

\subsection{Five disjoint sets and a numerical threshold}
For a positive integer \(m\) write
\([m]_n=\prod_p p^{v_p(m)\bmod n}\). Over the six permutations
\((U,V,D)\) of the three terms define
\[
 d_*=\min[U^3V^2D]_6=\min[U]_2^3[V]_3^2[D]_6.
\]
This factorization uses pairwise coprimality. Its geometric meaning
is elementary. Write \(U=\varepsilon V+\delta D\) with signs
\(\varepsilon,\delta\), and \(U^3V^2D=d l^6\), \(d=[U^3V^2D]_6\).
Then
\[
 x=\varepsilon UV/l^2,\qquad y=U^2V/l^3,\qquad y^2=x^3+\delta d .
\]
If \(D=[D]_6 z^6\), the reduced denominator of \(x\) is \(z^2\),
by taking valuations. A small coefficient thus leaves a possibly
large denominator. The auxiliary elliptic curve has \(j=0\) for
every input. This says nothing about complex multiplication for
Jacobian factors of other covers of the same sum.

For \(d_*>10^4\) use the two odd terms. For an odd term \(U\)
consider representations \(U=X^p\) with prime \(p\ge5\).
Write \(n=U+\delta V\), choosing \(n=c,\delta=1\) for an addend
and \(n\) an addend, \(\delta=-1\) for \(U=c\). Put
\[
 y^2=\delta V/n,\qquad F=\Q(y),\qquad u=(1+y)/(1-y).
\]
Count the term if some such representation has \(u\in F^{\times p}\).
Changing the square root inverts \(u\). For \(U=c\), interchanging
the addends replaces \(y\) by \(\pm1/y\), which changes \(u\)
up to inversion and sign. Both operations preserve the test.

The following table records the thresholds of earlier computations
as separate targets. The supplement provides historical
run records and a manifest identifying the source files. The small-coefficient computations
also use Mordell point tables associated with \cite{vkm} and a
separate check of their pullbacks. We make no use of these exclusion
claims in any height theorem, and have not repeated the enumerations
for this paper.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Set & Further condition & Reported range\\ \midrule
\(d_*\le10^4\)& no fourth power among the terms & \(c<2^{128}\)\\
\(d_*\le10^4\)& at least one fourth power & \(c<2^{128}\)\\
\(d_*>10^4\)& neither odd term counted & \(c<2^{108}\)\\
\(d_*>10^4\)& exactly one counted & \(c\le2^{512}\)\\
\(d_*>10^4\)& both counted & \(c\le2^{512}\)\\
\bottomrule
\end{tabular}
\end{center}
There is exactly one even term. The partition therefore covers both
its positions and all exponents, independently of the choice of reduced
labels. Every global bound above applies in every row. No row is
closed by comparing its reported endpoint with one of these bounds.

For a common strict cutoff \(c<2^B\), a sufficient condition in
\eqref{target} is
\begin{equation}\label{Kdecision}
 1<\theta<105/71,\qquad \log_2 K\le B(1-71\theta/105).
\end{equation}
For \(B=108,\theta=9/7\) this is \(3456/245\).
In particular the numerical assumption \(c\le3300R^{9/7}\) in
\cite{yao} would meet this target, since \(3300^5<2^{59}\) and
\(59/5<3456/245\). The proof of Theorem~\ref{main} supplies no
such small multiplier.
For the Frey comparison in Proposition~\ref{jbound} it suffices that
\(B_J+7\beta\ell+3\log(4/3)<B\ell(6-71\beta/105)\).
If one of these tests succeeded, excluding the lower range would
still be a separate computational theorem.

There is also a reason to keep the radical in the final test.
Consider the target
\[
 c\le\max\{4096R^{4/3},10^4R^{9/7}\}.
\]
By Lemma~\ref{strong}, the first alternative gives
\(\log_2 c<12\cdot315/31<122\) and the second gives
\(\log_2 c<14\cdot245/32<108\). Even if this target were proved,
using just the five reported ranges would leave the interval
\(2^{108}\le c<2^{122}\) in the third row, subject to the first
inequality. A computation in the two variables \(c,R\) could
retain that restriction. In particular, Theorem 1 of
\cite{younso} reports the stronger pair of coefficients
\(8750\) and \(53000\) at these same exponents. Accepting that
separate computation would already exclude the displayed region.
Our comparison concerns only the five ranges tabulated here.

\subsection{Returning to the three powers}

The six permutations give a way to use a point estimate on just
one of the auxiliary curves attached to a sum. They also show
which coordinate must be bounded. At the image of the given sum
on \(y^2=x^3+\delta d\), write \(x=m/n\) in lowest terms, \(n>0\). Put
\(g=\gcd(|m|^3,d)\). Then
\[
 (U,V,D)=\frac1g\big(m^3+\delta d n^3,\ |m|^3,\ d n^3\big),
 \qquad H\le 3h(x)+\log(1+d).
\]
Indeed \(x^3/y^2=\varepsilon V/U=m^3/(m^3+\delta d n^3)\).
The last denominator is positive and the common divisor removed
from this fraction is exactly \(g\). Coprimality recovers \(U,V\),
and the signed equation gives \(D\). Each entry is at most
\((1+d)\max(|m|,n)^3\). Thus for each sum with \(d_*\le10^4\)
it would suffice to find one permutation with \(d\le10^4\) and
\[
 3h(x)<128\ell-\log(10001).
\]
Here \(h(x)=\log\max(|m|,z^2)\) when \(D=[D]_6 z^6\).
An estimate restricted to integral points would miss \(z>1\).

One can also use the third power directly, without a root test.
Suppose \(X^p+Y^q=Z^r\) with positive integer bases,
\(3\le p<q\), \(q\) odd and \(r\ge3\). For any positive squarefree
\(d_0\mid\gcd(X-1,Y+1)\),
\[
 d_0^3\mid M,\qquad
 0<M=(q-p)(XY+1)+(q+p)(X+Y)\le4qXY .
\]
To see this, put \(u=X-1,\ v=Y+1\). We have \(d_0\mid Z\) and
hence \(d_0^3\mid X^p+Y^q\). Reduction modulo \(d_0^2\) gives
\(d_0^2\mid pu+qv\). Expanding one term further gives
\[
 M-2(X^p+Y^q)\equiv
 (pu+qv)\big((1-p)u+(q-1)v\big)\pmod{d_0^3}.
\]
This proves divisibility, including at two. Positivity and the
upper bound follow from \(p<q\) and \(X,Y\ge1\).
This test excludes every such configuration with \(d_0^3>4qXY\)
at any height. It supplies no lower bound on the common divisor
and requires the indicated positions of the labelled powers.

\subsection{A factorial multiplier}
The explicit numerical hypothesis
\begin{equation}\label{factorial}
 c<\frac65 R\frac{W^w}{w!},\qquad w=\#\{p:p\mid abc\},
\end{equation}
proposed in \cite[Conjecture 4]{baker}, has a different
shape. Younso \cite{youfirst} and R\'o\.za\'nski \cite{roza}
have studied the implication from this conjecture to Beal's.
We give a short argument for effective finiteness only, avoiding
their finite exclusions. From \(w!\ge(w/e)^w\) and Lemma~\ref{strong},
\[
 (34/71)W<\log(6/5)+w\log(eW/w).
\]
Since \(R\ge(w+1)!\), if \(w\ge e^{12}\) then \(W/w\ge11\).
For \(x\ge11\), \(\log(ex)/x\le(1+\log11)/11<1/3\), which
contradicts the last inequality. For each remaining \(w\) the right
side grows logarithmically in \(W\). Beyond \(W=11w\) the same
comparison already contradicts it. Thus \(W<11e^{12}\), and
\eqref{factorial} bounds \(H\) effectively. This deduction does
not use a list of signatures. A radical inequality with an unspecified
multiplier does not give \eqref{factorial}.

\subsection{Exceptional polynomials and additional relations}
The six permutations of the marked line preserve the primitive
triple of absolute values \(a,b,c\) up to permutation and signs.
For \(c\ge2^{108}\) one has
\(H-W-34\ell>(34/35)\ell\) by Lemma~\ref{strong}.
Consequently an exceptional-set theorem controlling this failure
of a radical inequality only off a finite set must still deal with
the entire relevant exceptional set. For example if an integral
polynomial vanishes at \(t=a/c\), its nonzero leading coefficient
has absolute value at least \(c\). A degree bound alone allows the
height of this coefficient to be arbitrary.

Similarly, on the torus with coordinates \(t,1-t\), a multiplicative
relation with exponents \(r,s\in\Z\) gives
\[
 h(t^r(1-t)^s)
 =\tfrac12\big(|r|\log a+|s|\log b+|r+s|\log c+
                 |\log(t^r(1-t)^s)|\big).
\]
This follows by summing the absolute local logarithms. Two terms
have size at least \(c/2\), so the height is at least
\(\max(|r|,|s|)(H-\ell)/2\), by the triangle inequality.
In particular an exact nontrivial relation with value one is
impossible by coprimality. Adjoining roots of these same coordinates
only clears denominators in the exponents. To gain a height bound by
a new relation one would need independent control of the height of
its other side, strictly below this linear scale.

\subsection{Twenty-nine simultaneous quadratic traces}
Order the summands so \(a<b\) and assume \(c\ge2^{108}\).
Define \(\tau_m(N/D)=2-16(N/D)^m(1-(N/D)^m)=r/v\) in lowest
terms, with \(v>0\), using the rows
\[
\begin{array}{c|l|r}
 N/D&m&\sum 2m\\ \hline
 a/c&1,\ldots,12&156\\
 b/c&2,\ldots,12&154\\
 a/b&2,4,6,8,10,12&84
\end{array}
\]
The last row uses even powers so that \(c\mid b^m-a^m\).
Each trace belongs to a conjugate pair given by
\(X^2-\tau X+1=0\).

\begin{prop}\label{traces}
These 29 rational traces are distinct and in \((-2,2)\). Set
\(U=2v-r,\ V=2v+r\), let a prime on a radical or squarefree part
omit \(S_*=\{2,3,5,7\}\), and write \(D_*\) for the \(S_*\)-part of
the absolute discriminant of \(\Q(\sqrt{-UV})\). For every trace,
\begin{equation}\label{traceineq}
 (\rad'(vU)^2\operatorname{sf}'(V)D_*)^{42}<\max(v,U)^{41}.
\end{equation}
Here the squarefree part retains precisely the primes of odd valuation.
If \(P\in\Z[X]\) vanishes at all the traces and
\(P(\sqrt{-1})\ne0\), then
\begin{equation}\label{tracebar}
 |P(\sqrt{-1})|^2>2^{-352}c^{788}\ge2^{84752}.
\end{equation}
\end{prop}
\begin{proof}
Write \(g=\gcd(16,D^{2m})\). Coprimality gives
\[
 v=D^{2m}/g,\qquad U=16N^m(D^m-N^m)/g,\qquad V=4(D^m-2N^m)^2/g .
\]
No indicated power is \(1/2\). For fixed \(D\) the denominators
increase strictly with \(m\), and the denominators from \(b,c\)
are coprime and greater than one. The two powers with the same
\(D=c,m\ge2\) are different and have sum less than one. This proves
distinctness. Since only one denominator base can be even,
\[
 A_*=\prod v\ge2^{-92}c^{310}b^{84}>2^{-176}c^{394}.
\]
The product of the 29 primitive linear factors \(vX-r\) divides
\(P\) in \(\Z[X]\). The remaining factor at \(\sqrt{-1}\) is a
nonzero Gaussian integer. Multiplication of norms proves \eqref{tracebar}.

For \eqref{traceineq} use base-two logarithms and write \(h=\log_2 c\),
\(d=\log_2 D\), \(M=ND(D^m-N^m)\). As \(g\) is a square, \(V\) is
a square. It suffices, using \(v\) on the right, to show
\[
 \log_2\rad M+\xi<(41/42)md,\qquad
 \xi=(41/84)\log_2 g+\tfrac12\log_2 D_*-\log_2\rad_{S_*} M .
\]
Each odd prime of \(S_*\) present saves at least half its logarithm.
Also \(2\mid M\). If \(D\) is odd, the discriminant exponent at
two is at most three and \(\xi\le1/2\). If \(D\) is even,
\(8\mid D\) and \(g=16\). The radicand
\(-N^m(D^m-N^m)\) is one modulo four and \(\xi\le20/21\).
When \(m=12\), \(3\mid M\), saving at least \(3/4\) more.

For \(D=c\), factor out \(c-N\). The geometric sum gives
\(\log_2\rad M\le(71/105)h+(m-1)h+\log_2m\).
For \(m\le11\) the margin is at least
\((34/105-11/42)108-7/2-20/21>0\). For \(m=12\) it is at least
\((34/105-12/42)108-18/5-20/21+3/4=131/420\).
For \(D=b\) the quotient by \(c\) is below \(b^{m-1}\).
Use \(d>h-1\) to obtain a margin greater than
\((1-12/42)107-(71/105)108-20/21>0\).
\end{proof}

Thus a construction covering all 29 traces of each candidate, with
\(0<|P(\sqrt{-1})|^2\le2^{84752}\), would exclude all such high
candidates. The product of the known factors pays the entire lower
bound. An effective finite list would give a height bound by evaluating
the polynomials at \(\sqrt{-1}\), but need not reach \(2^{108}\).

\subsection{Keeping the multiplicity of a rank drop}
A different construction would be to find a matrix whose rank at a
solution drops below its generic rank on the power surface. The
following elimination keeps track of repeated exponents.

\begin{prop}\label{drop}
Write \(a=u_0^{p_0},\ b=u_1^{p_1},\ c=u_2^{p_2}\) and
give \(U_j\) weight \(1/p_j\). In
\[
 \mathcal R=\Z[U_0,U_1,U_2]/(U_0^{p_0}+U_1^{p_1}-U_2^{p_2})
\]
let a matrix of generic rank \(n\) have rank at most \(n-h\) at
\(U_j=u_j\), \(h\ge1\). Suppose a generically nonzero maximal
minor has a weighted homogeneous representative \(P\) of degree
\(D\). Let \(g\) be the order of the subgroup \(K\) generated by
differences of its monomial exponents in \(\prod_j\Z/p_j\Z\).
There is a nonzero homogeneous \(F\in\Z[S,T]\) with
\[
 (cS-aT)^h\mid F,\qquad
 hH\le\log\|F\|_1\le g\big(\log\|P\|_1+(D+1)\ell\big).
\]
Here \(\|\cdot\|_1\) sums absolute coefficients. If
\(F(e^{\pi\sqrt{-1}/3},1)\ne0\), then
\(H\le(g/h)\log\|P\|_1+\log(2/\sqrt3)\).
\end{prop}
\begin{proof}
The sum of the first two powers is squarefree by its partial
derivatives. Eisenstein at any irreducible factor and Gauss's lemma
show that the ring is a domain. Over \(\Z[S,T]\) with
\(S=U_0^{p_0},\ T=U_2^{p_2}\) it has basis \(U^j\), \(0\le j_l<p_l\),
by monic division, using \(U_1^{p_1}=T-S\).
Fix a residue \(\lambda\) of \(P\). Multiplication by \(P\) between
the blocks indexed by \(K\) and \(\lambda+K\) has nonzero determinant
\(F\) by injectivity. Entry degrees are \(D\) plus the column weight
minus the row weight. Thus \(F\) is homogeneous. Only powers of
\(T-S\) increase coefficient norms, with exponent at most \(D+1\).
Expand by columns to obtain the upper bound.

Now take \(S=a+t,\ T=c\), expanding the three roots about their
given values in \(\Q[[t]]\). Multilinearity in the columns gives
\(t^h\mid P(t)\). The row of evaluated monomials of \(\lambda+K\)
times the multiplication matrix equals \(P(t)\) times the evaluated
row of \(K\). The former row contains a unit and extends to an
invertible matrix. Hence \(t^h\mid F(a+t,c)\). Homogeneity and
primitivity give the asserted divisibility in \(\Z[S,T]\).
Compare leading coefficients in \(S\) to get the lower bound.
At \(\zeta=e^{\pi\sqrt{-1}/3}\), \(S,T,T-S\) all have modulus one.
The column sums bound \(|F(\zeta,1)|\le\|P\|_1^g\).
The nonzero quotient by \((c\zeta-a)^h\) is an Eisenstein integer,
and \(|c\zeta-a|^2\ge3c^2/4\).
\end{proof}
Weight homogeneity gives \(g\le\prod p_j/\lcm(p_0,p_1,p_2)\)
by the weight map to \(\Q/\Z\). In particular \(g=1\) for pairwise
coprime labels. A uniform application has to retain the larger
factor for repeated labels. An identity valid on the entire surface
cannot give the required generically nonzero minor.

\section{Limitations of three auxiliary constructions}\label{limits}
We give three tests that apply before invoking a global estimate.
They concern, respectively, the size of a polynomial, the rank
retained when several matrices are identified, and the divisibility
that survives a change of evaluation point. They rule out specific
shortcuts without excluding any power sums.

\subsection{Forcing factors by projection}
Let \(D\in\Z[S,T]\) be primitive homogeneous of degree \(h\),
\(1\le h\le d\), with absolute leading coefficient \(A>0\) in \(S\).
In the coefficient space \(\mathbb R^n\), \(n=d+1\), of binary
forms of degree \(d\), let \(\pi\) project orthogonally off the
multiples of \(D\). Let \(\Lambda\subset\Z^n\) be a full lattice
of covolume \(\exp(np)\).
\begin{prop}
If \(\pi\Lambda\cap\pi([-B,B]^n)=\{0\}\) then
\(np\ge h\log B+(n-h)\log A\).
\end{prop}
\begin{proof}
The intersection of the lattice with the kernel is saturated.
By Gauss's lemma the full integral kernel consists of the integral
multiples of \(D\). Its multiplication matrix has a triangular
minor of absolute value \(A^{n-h}\), so its covolume and that of
every sublattice of the same rank are at least this large.
Thus \(\operatorname{covol}(\pi\Lambda)\le\exp(np)/A^{n-h}\).
The projection of \([0,B]^n\) has volume at least \(B^h\). Indeed
its volume is \(B^h\) times the sum of the absolute maximal minors
of an orthonormal row matrix for the projection, by the volume
formula for a sum of segments. Their squared sum is one by
Cauchy--Binet. The projected box packs modulo the projected lattice
by hypothesis. Comparing volumes proves the result.
\end{proof}
For the homogenized product of the 29 trace factors, \(A=A_*\).
At \(B=\exp(p)\) the test requires \(p\ge\log A_*\), already
paying for the full leading coefficient.

\subsection{Recovering common columns}
The following form isolates the dimension cost of an integral
construction, independently of choices of primes.
Let \(F_i\) be invertible over \(\Q\), integral square matrices of
size \(C\), \(i=0,1,2\). Their determinants are pairwise coprime.
Suppose \(d_i\) divides every entry of \(F_i\) for \(i=1,2\), with
\(d_i\ge e^L>1\). Write \(S_i\) for their columns embedded in
disjoint blocks of \(3C\) rows. Set
\(D=[S_0-S_1,S_0-S_2]\), and let \(W_*\) be a \(3C\) by \(r\)
integer matrix of rank \(r\) and entries bounded by \(B\ge1\) in
absolute value. Write \(t\) for the rank of \(D\) modulo \(W_*\)
and \(u\) for the rank of \(S_0\) modulo \([W_*,D]\) over \(\Q\).

\begin{prop}\label{common}
One has \(u=3C-r-t\) and
\[
 (2u-t)L\le r\log\big(B\sqrt{\max(1,r)}\big).
\]
\end{prop}
\begin{proof}
The combined columns span. The kernel of
\((v_i)\mapsto\sum F_i^{-1}v_i\) is exactly the difference space.
Thus \(Q=\sum F_i^{-1}W_i\) has rank \(b'=C-u\), where \(W_i\)
are the three row blocks. Choose a nonzero maximal minor \(M\)
of \(W_*\) using as many independent rows of \(W_1,W_2\) as possible.
With \(m_i\) chosen in each block, \(m_0\le b'\), since \(Q\)
is injective on the joint kernel of \(W_1,W_2\).
For \(i=1,2\) use
\[
 W_i=F_iQ-\sum_{j\ne i}F_iF_j^{-1}W_j .
\]
Multiply by \(\prod_{j\ne i}\det F_j\), prime to \(d_i\). The first
term becomes integral of rank at most \(b'\), and the remaining
terms are divisible by \(d_i\). Row expansion gives
\(d_i^{(m_i-b')_+}\mid\det M\). Both divisibilities apply to the
same nonzero integer and \(d_1,d_2\) are coprime. Now
\(m_1+m_2-2b'\ge r-3b'=2u-t\). Apply Hadamard's inequality.
\end{proof}
If \(t=0\), preserving half of the common columns thus needs
\(r\log(B\sqrt{\max(1,r)})\ge CL\). A left inverse for each
label separately supplies no such estimate.

\subsection{Replacing the centre of a jet}
For \(z\in\Z^v\) take the integer matrix
\(B(z)_{\alpha,\beta}=[Y^\beta](z+Y)^\alpha\), with
\(|\alpha|\le M,\ |\beta|\le J,\ M\ge2J+1\).
Let \(C=\binom{J+v}{v}\). The low rows give a unimodular minor.
After saturating the columns of this single block in their
rational span, the same lattice is obtained
if one first multiplies by an integral polynomial nonzero at \(z\),
because truncated multiplication is invertible over \(\Q\).
\begin{prop}\label{jets}
For distinct integer centres \(z,y\), the gcd of the maximal minors
of \([B(z),B(y)]\) is
\[
 \gcd_j(y_j-z_j)^{\,C(1+2J/(v+1))}.
\]
\end{prop}
\begin{proof}
Integral translation and an integral unimodular change give centres
zero and \((g,0,\ldots,0)\), with \(g\) the indicated gcd. For each
transverse multi-index \(\gamma\) put \(r=J-|\gamma|+1\).
After using the unit columns at zero, the remaining entries in that
block are \(\binom uj g^{u-j}\), \(u\ge r,\ 0\le j<r\).
Every full minor contains \(g^{r^2}\), attained by the rows
\(r,\ldots,2r-1\) since the consecutive binomial determinant is
one by successive differences. These rows are available by the
degree hypothesis. Multiply the blocks and sum
\(r^2=\sum_{j<r}(2j+1)\) over \(\gamma\). Adding the slack coordinate
makes the \(v+1\) coordinates symmetric, giving the exponent stated.
\end{proof}
Here one saturates the two blocks separately before concatenation.
Saturating the combined lattice would remove the divisibility. A simultaneous replacement argument would have to
preserve a gain under all subsequent maps. For instance, a quantity
confined to an interval of width \(3k^6s^{21}\) cannot gain strictly more
than \(1/(2k^2)\) at every transition along a path of
\(\ceil{6k^8s^{21}}+2\) vertices. Thus a proof seeking that gain
must derive the interval and the net increase on the same objects.
Estimates for isolated blocks do not supply the latter assertion.

\section{Formal proofs and reproducibility}\label{sec:formal}

The proof archive \emph{Routes to effective height bounds, proof sources}
contains two source trees relative to Lean 4.34.1 and the pinned
Mathlib build. The Hexagon manuscript sources exclude this archive.
The SHA-256 digest of the proof archive is
\begin{center}
\texttt{\small 503bc094e359a74cf709f26cbc71b2dc2abed7215918d2b6ddbf870f0d6331df}.
\end{center}
We use the OpenAI revision listed in \cite{formal}. The corresponding
manifest specifies Mathlib revision
\texttt{\small d13f23b723b8a846827a245b89c10fc7d3f11612}.
Each tree has 570 local modules in the import closure of
\code{Applications}. They share most of the arithmetic argument,
so agreement between the two builds does not constitute independent
verification of that argument.
The SHA-256 digests of the two \code{sources.sha256} manifests begin
with \code{0aeffabfaa2ea06d81a0} for \code{full} and
\code{a4e5b74def7d22d6a5ba} for \code{joint}.

The tree \code{full} uses row \(\M\). Its theorem
\code{Count.proved17} proves the counting assertion for that row.
The tree \code{joint} uses row \(\J\) and passes its counting
assertion \code{Count.Packing17} as an explicit argument. The two
assertions differ in their numerical hypotheses. The entries below
are in the namespace \code{Beal}. In the last column, \emph{count}
refers to Proposition~\ref{count} for \(\J\), and \emph{saving}
refers to \(W\le71H/105\).
\begin{center}
\small
\begin{tabular}{@{}llrl@{}}
\toprule
Tree & Theorem & \(m\) & Additional input\\
\midrule
\code{full} & \code{fermat\_catalan} & \(32\,855\)& none\\
\code{joint}& \code{fermat\_catalan} & \(16\,745\)& count\\
\code{full} & \code{cycle17\_full} & \(9\,275\)& none\\
\code{joint}& \code{cycle17\_of\_count} & \(4\,685\)& count\\
\code{full} & \code{radical\_bound\_tower} & \(2\,345\)& saving\\
\code{joint}& \code{radical\_bound\_tower} & \(995\)& saving and count\\
\bottomrule
\end{tabular}
\end{center}
The first four statements start with the original equation and
the corresponding base and exponent hypotheses. The last two
start with a positive coprime sum. The statements
\code{beyond}, \code{with\_error} and \code{gap\_cutoff} supply
the high-height inequality and cutoff comparisons. For the weak
endpoint with zero error and zero margin use \code{beyond}
directly. The pointwise results in Proposition~\ref{lift} use
\code{forward}, \code{abc\_multiplier} and \code{abc\_lift}.
Taking the supremum and combining the bounds is a paper step.
The independent upstream checks documented in \cite{mitabc}
cover the original \code{EffectiveABC} challenge. Our modified
trees and the fixed-curve argument require their own checks.

For each of the six endpoints above, \code{\#print axioms} lists
\code{propext}, \code{Classical.choice} and \code{Quot.sound}.
An explicit argument remains part of the theorem type regardless
of this list. The signed reductions in Lemma~\ref{strong}, the
joint counting proof including the interval calculation,
Corollary~\ref{halfline}, Proposition~\ref{barrier} and the geometric argument of
Theorem~\ref{twist} require separate mathematical verification.
In particular, the bound in Theorem~\ref{main} is a
mixed paper and formal result.

For reproduction, \code{verify.py} checks the two manifests, traverses
the local imports and repeats the integer comparisons. The script
\code{replay.sh} compiles the selected tree from source in a fresh
directory. It then invokes \code{leanchecker} on the application
module with the option \code{--fresh}. This uses Lean's own kernel.
The review logs record source builds with a prebuilt Mathlib cache
lacking Git metadata. The revision above is the manifest pin.
The source checks and the Lean replay are separate operations. The script \code{routes.py}
checks the numerical margins for the geometric, radical and elliptic
comparisons and the trace inequalities. It does not verify the
arithmetic hypotheses, the geometric constructions or the earlier
computational exclusions in Section~\ref{decision}. The supplementary
script \code{fibre\_gcd.py} computes the degrees in
Corollary~\ref{jointfibres} from input coefficient vectors.
It adds the minimum order at infinity to the degree of the affine
gcd, retaining trailing zeros in the input to determine that order.
Its self-test checks polynomial arithmetic only. The origin of the
forms in characteristic zero needs a separate proof.

\section{What a sharper comparison would have to control}\label{outlook}

The numerical table in the introduction measures the final
height. The following comparisons distinguish the input needed for an
algorithm from the estimates needed to make it useful. All
constants must be effective and uniform on the indicated family.
Sections~\ref{vjinputs} and~\ref{models} supply algorithms for
several of the entries. Their numerical size remains at issue.

\begin{center}
\small\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.30\linewidth}>{\raggedright\arraybackslash}p{.42\linewidth}>{\raggedright\arraybackslash}p{.23\linewidth}@{}}
\toprule
Object & Sufficient input & Further requirement\\
\midrule
Three-pole fibres
 & Slope two through degree 14, Corollary~\ref{fourteen}
 & Fixed fields for \(k\le14\)\\
One hyperelliptic curve
 & Linear discriminant estimate on \(C_8\) in each degree, Theorem~\ref{equiv}
 & Compute the resulting constants\\
Cubic algebras
 & Effective slope below \(315/298\) on the odd image or \(945/928\) on the field image
 & Evaluate the multiplier\\
Original Frey curves
 & \(\mathsf J_\beta\) with \(\beta<630/71\)
 & Bound the additive term\\
Three conjugate roots
 & \(3\alpha+6\gamma<2^{46}\) on the fields in Proposition~\ref{movingfrey}
 & \(\plane,\model_0\) elsewhere\\
Quadratic twists
 & Joint averages with \(\theta+2\lambda<34/71\)
 & Rank-zero identity on nonzero terms\\
Auxiliary Jacobians
 & Initial growth estimates in Proposition~\ref{jac}
 & Two cutoffs and \(\hypE\)\\
\bottomrule
\end{tabular}
\end{center}
For the first two rows \cite{vojta} supplies the required
effectivity. Its three-mark corollary at tolerance \(1/100\)
also supplies the two cubic slopes, since \(101/100<945/928<315/298\).
Proposition~\ref{jcost} gives admissible slopes in the two conductor
comparisons. None of these observations
gives a small additive constant. On the Beal candidates alone some
effective intercept, possibly very large, can even be obtained by inserting
Theorem~\ref{main}. A useful improvement requires a smaller
intercept or an estimate on an independently specified family.

The first row restricts the degrees of the moving fields alone.
The second row makes a new choice of fixed curve by a degree-bounded
change of coordinates. The cubic and original Frey rows are
transfers of a radical estimate and can share its difficulty.
The remaining rows change the family of arithmetic objects on which
an estimate is needed.

\subsection{Arithmetic transfer}

Return to the notation of \eqref{scales}. At the shortest length of row \(\J\), the radical slope already
exceeds \(71/105\). The large height hypothesis arises later in
the arithmetic transfer. In particular \(H=X_0^{1000}\) and
\(X_0\ge\exp(k^{10})\) force \(H\ge L_s\) independently of the
counting margin. A more accurate evaluation of the two integrals in
Section~\ref{sec:cert} cannot remove this constraint.

One precise way to measure a further improvement is to ask whether
all positive coprime sums with \(H\ge k^{10^7}\), at \(s=2048\),
satisfy \(W>71H/105\). Such an estimate would imply \(c<T_3(1015)\)
in the Beal problem. Indeed \(k=2^{2^{991}}\), hence
\(10^7\log_2 k+1<2^{1015}\) and \(2k^{10^7}<T_2(1015)\).
This would save one exponential even relative to the formal
comparison in Table~\ref{tab:compare}. The present proof supplies no
transport theorem at this scale. Even this improvement would leave a
substantial gap to a practical finite search.

\subsection{Fields, curves and coefficients}
An improvement in \eqref{Q} matters through two separate terms.
The coefficient of \(\delta(M)\) dictates where a weight can be
replaced, while the term in \(b_M\) controls how many conjugates
can be afforded. Bounding the latter alone would leave the loss
from unprotected primes. Conversely, in \eqref{composite} all these
primes have been removed. The object needed there is a bound on
rational points on the specific monic equations of
Lemma~\ref{modellemma} and on the curves in
Proposition~\ref{pexits}. Diagonal twists suffice for the first cutoff and for some
later comparisons, as illustrated in Section~\ref{sec:twists}.
The later models with smallest label three and the general regular
covers require further estimates. In the three-pole construction a separate option
is a moving-field estimate in degrees at most fourteen and an
effective point bound on the terminal list. This separates the
arithmetic needed at varying fields from that on individual curves.

\subsection{Elliptic and analytic estimates}
With \(i,j,k\) again denoting reduced labels, a model comparison that gives \(r>7s\) with a fixed positive margin
on the whole remaining range \(i=5,7,\ j>2^{46}\), and the same
additive allowance in \eqref{mtest} for \(n=0\), would replace
the \(J_{162}\) term by a computable multiple of \(J_{150}\).
It would still require the low-label argument and the other
\(n=0\) comparisons. Proposition~\ref{movingfrey} gives a sufficient allowance
for the field discriminant when changing fields to remove a term
from the conductor. Independently, Corollary~\ref{avg} reduces
the question to two averages over the very same twists. An estimate
averaged over all curves of bounded conductor would leave open
the required specialization to each initial curve.

\subsection{How the routes could end}
There are two distinct objectives. A smaller global height bound
can be judged by substituting it for \(H\) in \eqref{bases}. To
decide the conjecture, one can instead aim for \eqref{Kdecision}
on each of the five sets, with a separately verified search below
the corresponding cutoff. For example, Corollary~\ref{freynorm} would exclude
\(c\ge2^{108}\) if \(|G_9(1)|<(3\cdot2^{214})^3\).
Corollary~\ref{jointfibres} would allow much larger coefficients
if the two common divisors were small in degree. Both tests
require new information about the exceptional equations.
Alternatively, a construction meeting
the nonzero remainder requirement of Proposition~\ref{traces}, or
a rank drop with \(\log\|F\|_1<108h\ell\) in Proposition~\ref{drop},
would deal directly with \(c\ge2^{108}\). Those constructions are
open. Their numerical targets alone give no independent evidence
of their existence. Even complete verification of every three-level
estimate in the introduction would leave the intervening heights
unresolved.

\section*{Use of artificial intelligence}
The author set the research questions and the scope of this comparison
in dialogue with OpenAI's ChatGPT and Codex. These systems generated
most of the prose and mathematical arguments. Their contributions
included literature searches, the counting and arithmetic arguments
in Sections~\ref{sec:apps}--\ref{sec:mult}, the height comparisons,
cover constructions and descent arguments in
Sections~\ref{sec:twists}--\ref{mixed}, and the auxiliary criteria
and obstruction arguments in Sections~\ref{discuss}--\ref{limits}.
They produced and tested the adaptations to the upstream Lean
development and the numerical verification scripts. Additional
AI review considered the dependency structure and the scope of
the deductions. The author has personally checked and understood
parts of this work. Other parts have yet to receive human verification.
The numerical estimates drawn from the statement archive
\cite{alp} are used only as hypotheses.

\end{document}